\documentclass[12pt]{article}
\usepackage{amsfonts,amsmath, amssymb,latexsym}
\usepackage{booktabs,enumitem,microtype}
\usepackage[hypertexnames=false,hidelinks,bookmarksnumbered=true,pdfauthor={Manjul Bhargava},pdftitle={Galois groups of random integer polynomials and van der Waerden's Conjecture II}]{hyperref}

\def\hts{\operatorname{ht}}
\def\Z{{\mathbb Z}}
\def\Q{{\mathbb Q}}
\def\F{{\mathbb F}}
\def\A{{\mathbb A}}
\def\R{{\mathbb R}}
\def\OO{{\mathcal O}}
\def\eps{\epsilon}
\def\disc{\operatorname{Disc}}
\def\rad{\operatorname{rad}}
\def\Res{\operatorname{Res}}
\def\covol{\operatorname{covol}}
\def\PP{{\mathbb P}}
\def\C{{\mathbb C}}
\def\tr{\operatorname{tr}}
\def\N{{\rm N}}
\def\ind{\operatorname{ind}}
\def\ord{\operatorname{ord}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\aux}{P_{\rm aux}}
\newcommand{\auxp}{P'_{\rm aux}}
\newenvironment{proof}{\noindent {\bf Proof:}}{$\Box$ \vspace{2 ex}}

\title{\vspace{-41pt}Galois groups of random integer polynomials \\ and van der Waerden's Conjecture II}
\author{Manjul Bhargava}
\date{December 31, 2026}

\begin{document}

\maketitle
\vspace{-1.45\baselineskip}
\begin{abstract}
Of the $(2H+1)^n$ monic integer polynomials
$f(x)=x^n+a_1x^{n-1}+\cdots+a_n$ with
$\max\{|a_i|\}\leq H$, where $H$ is a positive
integer, how many have a given Galois group~$G$? In the first
paper in this series, we proved van der
Waerden's Conjecture that, for $n\ge3$, the number having Galois
group different from $S_n$ is $O(H^{n-1})$. The number with
intransitive Galois group is asymptotic to $c_nH^{n-1}$ (due to work of Chela), while
the number with transitive but imprimitive Galois group is $O(H^{n/2+2})$ (due to work of Widmer).
In this paper, we obtain essentially optimal
bounds for the remaining cases, i.e., for proper primitive Galois
groups~$G$; namely, for any $\eps>0$ and $n$ sufficiently large, we prove that this number is $O_{n,\eps}(H^{(1/4+\eps)n})$ for $G=A_n$
and $O_{n,\eps}(H^{1+\eps})$ for $G\ne A_n$.

As a consequence, we prove a very precise form of van der Waerden's Conjecture in
every degree $n\ge3$, showing that the number of {\it irreducible}
polynomials having Galois group different from $S_n$ is
$O_{n,\eps}(H^{n/2+\eps})$; this bound is essentially optimal for even $n\!\geq\! 4$.
\end{abstract}

\section{Introduction}

In the first paper in this series~\cite{B}, we proved van der
Waerden's Conjecture~\cite{vdW} that, for $n\ge3$, the number $E_n(H)$
of monic integer polynomials
\begin{equation}\label{box}
 f(x)=x^n+a_1x^{n-1}+\cdots+a_n,\qquad |a_i|\le H\quad(1\le i\le n)
\end{equation}
having Galois group $G_f\ne S_n$ is $O(H^{n-1})$. The purpose of this paper
is to obtain essentially optimal bounds for the number having a
given proper primitive Galois group.

By the {\it height} of a polynomial we mean its largest absolute
coefficient. Let $N_n(G,H)$ denote the number of monic integer
polynomials of degree $n$ and height at most $H$ whose Galois group
is isomorphic to $G$ as a permutation group. Chela~\cite{Chela} proved that the number with
intransitive group is asymptotic to $c_nH^{n-1}$ for an explicit
$c_n>0$. In~\cite{Widmer}, Widmer proved that the number with transitive
imprimitive group is $O(H^{n/2+2})$.
For the cases that remain, namely, proper primitive groups $G$, we prove the following theorem.

\begin{theorem}\label{main}
Let $\eps>0$. For a proper
primitive subgroup $G\subset S_n$, and $n$ sufficiently large, we~have
\vspace{.05in}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,topsep=4pt,itemsep=3pt]
\item $N_n(G,H)\ll_{n,\eps}H^{(1/4+\eps)n}$ if $G=A_n$,
\item $N_n(G,H)\ll_{n,\eps}H^{1+\eps}$ if $G\ne A_n$.
\end{enumerate}

\end{theorem}

The constants $1/4$ and $1$ in Theorem~\ref{main} are best possible.
For part (a), Bary-Soroker, Ben-Porath, and Matei~\cite[Theorem~1.2]{BBM}
showed that $N_n(A_n,H)\gg_n H^{\frac12\lfloor(n+1)/2\rfloor}$
for every $n\ge4$. Thus the coefficient $1/4$ of $n$ cannot be
decreased.
In Section~\ref{altlower}, we give an independent proof of this bound for odd $n$, overcoming a difficulty in the argument of~\cite{BBM}; we also obtain slightly stronger bounds for three infinite families of degrees.

For other primitive groups, a lower bound of order at least
$H$ follows as soon as we have a single polynomial whose splitting field has the given
Galois group $G$. For some primitive groups $G$, we can do slightly better by allowing the
splitting field to vary.

\begin{theorem}\label{lowerother}
Let $G$ be a proper primitive subgroup of $S_n$ other than $A_n$. \vspace{.05in}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,topsep=4pt,itemsep=3pt]
\item If $G$ occurs as a Galois group over $\Q$, then
$N_n(G,H)\gg_n H(\log H)^{\lceil n/2\rceil-1}$.
\item If $a\ge5$, $n=\binom a2$, and $G$ is $S_a$ acting naturally on
unordered pairs of $a$ letters, then~$N_n(G,H)\gg_a H^{1+2/(a-1)}$. \strut
\end{enumerate}
\end{theorem}
\noindent
In particular, Theorem~\ref{lowerother}(b) shows that we cannot
replace $H^{1+\eps}$ in Theorem~\ref{main}(b) by $H(\log H)^A$
for any fixed $A$.

We may also ask how many polynomials have Galois group
{\it contained} in $A_n$. A separable polynomial has this
property if and only if its discriminant is a square, since
the Vandermonde product of its roots transforms by the sign
character. Let $N_n^\square(H)$ count all monic integer polynomials of degree
$n$ and height at most $H$ having nonzero square discriminant.

\begin{theorem}\label{square}
Let $n\ge4$ and $\eps>0$. Then
\[
\begin{aligned}
 H^{n/2-1/2}&\ll_n N_n^\square(H)\ll_{n,\eps}H^{n/2+\eps}
                                      &&\text{if $n$ is even},\\
 H^{n/2-1}&\ll_n N_n^\square(H)\ll_{n,\eps}H^{n/2-1/10+\eps}
                                      &&\text{if $n$ is odd}.
\end{aligned}
\]
\end{theorem}
For all sufficiently large odd $n$, we improve the upper bound
further to $N_n^\square(H)\ll_{n,\eps}H^{n/2-1/2+\eps}$ in
Section~\ref{squaremore}.

In the case of degree $3$, Wang and
Xiao~\cite[Theorem~1.7]{WX} proved $N_3(A_3,H)\asymp H(\log H)^3$.
The same estimate holds for $N_3^\square(H)$.
A reducible cubic of nonzero square discriminant splits completely,
and there are only $O(H(\log H)^2)$ such cubics, since the product
of the absolute values of their nonzero roots is at most $H$.
An asymptotic formula for $N_3(A_3,H)$ is stated
in~\cite[Proposition~3.3]{EQ}.

Bary-Soroker, Ben-Porath, and Matei~\cite[Conjecture~1.1]{BBM}
conjectured that $N_n(A_n,H)$ should be about $H^{n/2}$, up to
a factor of $H^\eps$. By Theorem~\ref{main}(a) and the corresponding lower bounds above, the true exponent is asymptotic to $n/4$ as
$n\to\infty$.

Bary-Soroker, Ben-Porath, and Matei~\cite[Problem~1.5]{BBM}
also asked the following beautiful question. Does $G_1\subseteq G_2\subseteq S_n$ always imply that
$N_n(G_1,H)\ll_n N_n(G_2,H)$? They wrote that a negative answer
``will be a big surprise.'' The following consequence of
Theorem~\ref{main}(a) and their lower bound gives such a negative answer.

\begin{corollary}\label{bbmcomparison}
Let $m=\lfloor n/2\rfloor$ and let $G=(C_2\wr S_m)\cap A_{2m}$
act on $m$ pairs of letters, fixing one additional letter if $n$
is odd. Then, for all sufficiently large $n$, we have $G\subsetneq A_n$ and
\[
 N_n(A_n,H)=o\bigl(N_n(G,H)\bigr)\qquad\text{as }H\to\infty.
\]
\end{corollary}
Indeed, by~\cite[Theorem~1.3]{BBM}, we have
$N_{2m}((C_2\wr S_m)\cap A_{2m},H)\gg_m H^{m-1/2}$.
Multiplication by $x$ gives the same lower bound in degree
$2m+1$. In either case, for any sufficiently small $\eps>0$, Theorem~\ref{main}(a) gives
$N_n(A_n,H)\ll_n H^{(1/4+\eps)n}=o(H^{m-1/2})$ for sufficiently large $n$.

Since $N_n(G,H)\le N_n^\square(H)$, the proportion of polynomials
of nonzero square discriminant that have Galois group $A_n$ tends to
zero for all sufficiently large $n$. This also answers
Problem~1.4 of~\cite{BBM} in the negative. For even $n$, both groups
are transitive, so both answers remain negative even if we restrict
to irreducible polynomials.

The strong form of van der Waerden's Conjecture
(see~\cite{ACDHKLSS}) asserts that the number $E_n^{\rm irr}(H)$
of irreducible polynomials counted by $E_n(H)$ is $o(H^{n-1})$.
We prove the following theorem that establishes this conjecture for all $n\geq 3$ by making the $o(H^{n-1})$ term very~precise. 

\begin{theorem}\label{strong}
For $n\ge3$, we have $E_n^{\rm irr}(H)\ll_n H^{n/2}\log H$
unless $n=4$, in which case $E_4^{\rm irr}(H)\asymp H^2(\log H)^2$.
Moreover, for all sufficiently large $n$, we have
\[
\begin{aligned}
 E_n^{\rm irr}(H)&\asymp_n H^{n/2}\log H
           &&\text{if $2\mid n$,}\\
 E_n^{\rm irr}(H)&\asymp_n H^{n/3}(\log H)^2
           &&\text{if $2\nmid n$ and $3\mid n$,}\\
 E_n^{\rm irr}(H)&\sim N_n(A_n,H)=H^{n/4+o(n)}
           &&\text{if $(n,6)=1$.}
\end{aligned}
\]
The first line holds for every even $n\ge6$. In the last line,
the equivalence holds as $H\to\infty$ for each sufficiently
large $n$ prime to six. In the exponent, we let $H$ tend to
infinity first and then $n$. More precisely, for every $\eps>0$ and
all sufficiently large $n$ prime to $6$, we have
\[
 H^{(n+1)/4}\ll_n N_n(A_n,H)\le E_n^{\rm irr}(H)
          \ll_{n,\eps} H^{(1/4+\eps)n}.
\]
\end{theorem}

Thus the coefficient of $n$ in the exponent is $1/2$, $1/3$,
or $1/4$ in accordance with whether $n$ is even, an odd multiple of
three, or prime to six. For every even $n\ge4$ and every
sufficiently large odd multiple of three, almost all the polynomials
counted by $E_n^{\rm irr}(H)$ have imprimitive Galois group.
For all sufficiently large $n$ prime to six, almost all have
Galois group $A_n$. It is an interesting question to
determine the optimal exponent for each fixed $n$ in this
last case, including for small $n$. 

For every odd $n\ge5$, we also prove that
$E_n^{\rm irr}(H)\ll_{n,\eps}H^{n/2-1/10+\eps}$, showing that the first estimate in Theorem~\ref{strong} can in fact be improved for all odd degrees $n$. 

For the first two cases of Theorem~\ref{strong}, we sharpen
Widmer's bound for imprimitive groups. If $n>4$ is
composite and $p$ is its least prime divisor, we prove in
Proposition~\ref{impcount} that the number of polynomials
counted by $E_n^{\rm irr}(H)$ having imprimitive group is
$\asymp_n H^{n/p}(\log H)^{p-1}$.

One can also bound $N_n(G,H)$ by first counting the fields
generated by a root. For~$G$ as in Theorem~\ref{main}(b), let
$\ind(G)$ be the minimum, over nonidentity elements of $G$, of
$n$ minus the number of cycles, including fixed points. The weak
form of Malle's Conjecture, as proved by Alp\"oge, Anonymous, and
Claude~\cite{Malle}, gives the upper bound
$O_{n,\eps}(X^{1/\ind(G)+\eps})$ for the number of corresponding
fields of absolute discriminant at most $X$. Substituting this
bound in Theorem~2 of Part~I~\cite{B} gives
\[
 N_n(G,H)\ll_{n,\eps} H^{1-2/n+(2n-2)/\ind(G)+\eps}=H^{O(\sqrt n)}.
\]
Here we have used $\ind(G)\ge\lfloor\sqrt n\rfloor$ from
\cite[Theorem~12]{B}. Thus, for large $n$, the exponents in 
Theorem~\ref{main}(a) and (b) improve upon the bounds obtained
from weak Bombieri--Lang (recalled~below) and the weak form of Malle's Conjecture, respectively.

As in~\cite[p.~7]{B}, the upper bounds in Theorems~\ref{main}
and~\ref{square} hold for non-monic integer polynomials with an
additional factor of $H$ for the leading coefficient. In Remarks~\ref{rm:squarenon},
\ref{rm:altnon}, and~\ref{rm:othernon}, we sketch the changes
needed for such variants.

\subsection*{History}

We briefly recall the history of the problem. Hilbert's Irreducibility
Theorem implied that $E_n(H)=o(H^n)$. In 1936, van der Waerden~\cite{vdW}
posed the question of nontrivially bounding $E_n(H)$, and himself proved that $E_n(H)\ll_n H^{n-1/(6(n-2)\log\log H)}$.  

In 1956, Knobloch~\cite{Kno55,Kno56} obtained the bound $O(H^{n-1/(18n(n!)^3)})$.  
In 1973, Gallagher~\cite{Gallagher} 
introduced the large sieve to the subject, and thereby proved the bound $O_\eps(H^{n-1/2+\eps})$. Zywina~\cite[Proposition~1.5]{Zywina} (2010) improved this to 
$O(H^{n-1/2})$, for sufficiently large $n$, using a ``larger sieve''. 

In 2012, Dietmann~\cite{Dietmann} introduced resolvent polynomials and the determinant method into the area, proving that $E_n(H)\ll_{n,\eps}H^{n-2+\sqrt2+\eps}$.
Chow and Dietmann~\cite{CD} (2020) settled the conjecture
in degrees~$3$ and~$4$. In 2023, Anderson, Gafni, Lemke Oliver,
Lowry-Duda, Shakan, and Zhang~\cite[Theorem~1.1]{AGLLSZ}
obtained the bound $H^{n-2/3+2/(3n+3)+\eps}$ for polynomials
with Galois group contained in $A_n$. Together with the work
of Chow and Dietmann~\cite{CD21}, this gave the same bound for
$E_n(H)$. In Part I \cite{B} (2025), we proved that $E_n(H)=O(H^{n-1})$.  

See~\cite[\S1]{B} for a more complete history.

Following Part~I, in \cite[Theorem~1.2]{ACDHKLSS} (2026), Anderson, Chow, Dietmann, Hokken, Koymans,
Lemke Oliver, Sawin, and Shusterman 
proved the strong form for $n\ge40$, with the bound
$E_n^{\rm irr}(H)=O_n(H^{n-1-1/440})$.
A subsequent preprint guided by Entin~\cite[Theorems~1.1 and~1.2]{E} and written by ChatGPT,
which according to its abstract 
was not reviewed by any human at the time of posting,  
announced an unconditional power saving in every degree and,
assuming weak Bombieri--Lang, the bound
$E_n^{\rm irr}(H)=O_n(H^{n-3/2}\log H)$ for $n\ge5$.

\subsection*{Methods and sketch of proof}
\pdfbookmark[2]{Methods and sketch of proof}{guide1}

In proving the upper bounds in Theorems~\ref{main}, \ref{square}, and~\ref{strong},
we use Vojta's inequality with truncated counting function
\cite[Conjecture~2.3]{Vojta}, as proved by Alp\"oge, Anonymous,
and Claude~\cite{AAC}. We need only the case of rational points
over $\Q$, which we state as Theorem~\ref{thm:RV} below. The lower
bounds in Theorems~\ref{lowerother} and~\ref{square} are independent
of this inequality.

We first explain how to bound the number of polynomials in a
family by counting certain variations of the roots of a single
member of the family. Let $\mathcal F$ be a family of separable
monic integer polynomials of degree $n$ and height at most $H$.
If $f\in\mathcal F$ has roots $\alpha_1,\ldots,\alpha_n$, then
varying the $\alpha_i$ by $su_i$ changes $f$, to first order,
by $sg$, where
\[
 g(X)=-\sum_i u_i\prod_{j\ne i}(X-\alpha_j),\qquad
 u_i=-g(\alpha_i)/f'(\alpha_i).
\]
Thus for irreducible $f$ and rational $g$, the $u_i$ are the
conjugates of a single element of $\Q(\alpha_1)$. \pagebreak 

In Section~\ref{lat}, we define a lattice $L(f)$ of variations
for which $g$ has integral coefficients. To measure the motion
of each root relative to its size, we let $B_i$ be the least
power of two at least $\max(1,|\alpha_i|)$ and put
$\|u\|^2=\sum_i|u_i/B_i|^2$. We call $u\in L(f)$ {\it short}
if $\|u\|\le1$. 

Suppose that each $f\in\mathcal F$ has at most $H^a$ short
variations, where $a\ge1$. We show that
$\#\mathcal F=O_{n,\eps}(H^{a+\eps})$. The lattices may all be different,
and $f+g$ need not belong to the family.

We choose a prime $q$ slightly larger than $H^a$. By averaging, we
find a linear form $A$ modulo $q$ in the nonleading coefficients
such that, for at least half the $f$, we have $A(g)\ne0\bmod q$
for every nonzero variation even in a slightly enlarged ball.
The main step is to show that only boundedly many of these $f$
give the same residue $c$. Taking integral representatives for
$c$ and the coefficients of $A$, we write $A(f_i)=c+qh_i$ for
the polynomials $f_i$ giving this residue. If there are too many,
Vojta's inequality~\eqref{RV} and Minkowski's theorem allow us
to vary the $f_i$ and $h_i$ simultaneously by $sg_i$ and
$s\dot h_i$, respectively, keeping $A,c,q$ fixed. The $\dot h_i$
are integral, the root variations lie in the enlarged ball,
and some $g_i\ne0$. But then $A(g_i)=q\dot h_i$, a contradiction.

The truncation in Vojta's inequality is crucial here.
Each prime $p$ in the counting function contributes only $\log p$,
regardless of its multiplicity.
Correspondingly, in defining $L(f)$ we allow just one additional
generator with denominator $p$ at each ramified prime $p>n$.
For example, if inertia at $p>n$ interchanges two
pairs of roots, the variations at the two pairs may have poles,
but their polar parts are determined by a {\it single} element of
$\F_p$. The same holds for any number of cycles of inertia.

For square discriminants, the covolume of $L(f)$ in our norm
is $\gg_n1/H$ and its successive minima lie between constant
multiples of $1/H$ and $H$. Hence if the short vectors span a
space of dimension $r$, their number is $O_n(\min\{H^r,H^{n+1-r}\})$.
For even $n$ this proves the upper bound in Theorem~\ref{square}.
For odd $n$ only $r=(n+1)/2$ presents a difficulty.

In this case, if the number of short variations exceeds our
target, the next minimum
tends to infinity. We count $f$ together with the plane spanned
by its short variations in coefficient space. The plane contains
all variations of bounded length, in particular $-f'$ and
$nf-Xf'$ from translation and dilation. If the plane stays fixed
to first order as $f$ varies by $sg$, it must therefore contain
$-g'$ and $ng-Xg'$ also. This bounds the number of choices of $g$
for a given variation of the plane. We must then bound the number
of ways the plane itself can vary.

For Theorem~\ref{strong}, we first observe that the same
argument applies to any proper primitive group, since such a
group contains no transposition. In even degree, to save a
further power of $H$, we use short vectors in the dual lattice.
These give differential forms vanishing on the short variations.
The vanishing of their exterior derivatives on pairs of such
variations will be crucial.

For an irreducible $f$ with imprimitive group, the field $K$
generated by a root has
a proper subfield $F\ne\Q$. We write $f$ as the norm of a
polynomial $g$ over $F$. If $F$ is fixed, we need only count the
possible coefficients of $g$ in certain boxes. To allow $F$ to
vary, we show that the more integers of $F$ there are in the
box, the smaller we can take a generator of $F$, provided we
have chosen $F$ minimal. This allows us to bound the number of
possible fields $F$ as well.

We turn next to Theorem~\ref{main}(a). To improve the leading
constant in the exponent from $1/2$ to $1/4$ when $G_f=A_n$,
we use the divisibility of determinants. Applying the $n$ embeddings of
$K=\Q(\alpha_1)$ to $r$ independent variations gives an $n$ by $r$
matrix. Since $A_n$ acts transitively on subsets of $r$ letters,
its maximal minors are all conjugate up to sign.

To see how the constant $1/4$ arises, we consider a model case.
Suppose inertia at each large ramified prime $p$ is generated
by a $3$-cycle, and suppose we have restricted the variations
to have at most a simple pole there, i.e., a denominator of
valuation $1/3$. On averaging
over the minors, each of the three rows occurs with frequency
$r/n$, and each pair occurs with frequency $r(r-1)/(n(n-1))$.
Clearing the poles costs $1/3$ in valuation per row, while
the Vandermonde determinant of the conjugate uniformizers gives
back at least $1/3$ per pair. The net loss at $p$ is thus at most
$r/n-r(r-1)/(n(n-1))$. Each such $p$ divides $\sqrt{|\disc K|}$
exactly once. The product formula now bounds the reciprocal
covolume. Taking the $r$ vectors to realize the successive
minima that are at most one, we thus bound the number of short
variations. Let $d_K$ be the contribution of primes $p>n$ to
$\log\sqrt{|\disc K|}/(n\log H)$, so that $d_K\le1+o(1)$.
We obtain an exponent of $H$ at most
\[
      d_K\left(r-\frac{r(r-1)}{n-1}\right)+o(n)
      =d_K\,\frac{r(n-r)}n+o(n)\le\frac n4+o(n).
\]
Here scaling the rows by the sizes of the roots costs only
$O(1)$ in the exponent, by Mahler's inequality.

In general, we must first determine what poles to allow in
making this estimate. The principal difficulty already occurs
when inertia is generated by a product of two disjoint
transpositions. Estimating the contributions of the two pairs
separately loses the relation between their polar parts.
We therefore take several independent copies of the lattice at
the {\it same} polynomial $f$ and project successively onto
coordinates in exterior powers. Once a projection has accounted
for the common polar part at one pair, the variation at the other
pair must be integral in the kernel. We also construct auxiliary
equations of small degree and height satisfied modulo $p$ by pairs
of double roots. Differentiating these equations further restricts
the variations. We obtain two bounds on each successive quotient,
one from the poles allowed in the field of a root, the other from
the zeros forced in the coefficient variation. It is essential to
compare these bounds at the {\it same} rank.

Finally, in proving Theorem~\ref{main}(b), we fix a small
$\vartheta>0$ and distinguish two cases according to the
discriminant of the field $K$ generated by a root. If
$|\disc K|\le H^{1000/\vartheta}$, the variations lie in at
most $H^{1000/(\vartheta\lfloor\sqrt n\rfloor)}$ cosets of
$\OO_K$, each containing $O_n(H)$ short variations.

For larger discriminants, we order the roots of each polynomial
so that its Galois group acts as $G$. For each choice of
$\lceil(1/2+\vartheta)n\rceil$ positions, we find a single
nonzero polynomial relation of bounded degree among the roots
in those positions. The relation holds throughout this part of
the family for the chosen orderings and all their $G$-translates.
Hence the coefficient vectors lie on
a variety of dimension at most $(1/2+\vartheta)n$.
Consequently, modulo a prime of size $H^{(2+o(1))/n}$, there are
only $O_n(H^{1+2\vartheta+o(1)})$ possibilities for $f$. Within each
residue class, we use Heath-Brown's $p$-adic determinant
method~\cite{HB} to obtain further relations, which may now depend
on the class.

To see how many variables these further relations enable us
to eliminate, we use the action of $G$ on the roots. For example,
if the roots $x_{ij}$ form a square array, the six roots in two rows and
three columns involve only five indices. \pagebreak The relations on these
sextuples are particularly useful when the points $(x_{i1},x_{i2})$
lie on no curve of small degree. When they do, the degree of the
curve enters the determinant estimate. In the remaining case
of bidegree $(1,1)$, we show that, after a fractional
linear change of variable, the roots are sums or products of elements
of two lists. We can then bound the ramification in $K$ and apply the
counting principle directly to the whole family.

\subsection*{Organization of the paper}
\pdfbookmark[2]{Organization of the paper}{guide2}

In Section~\ref{sec:count}, we establish the counting principle
and prove Theorem~\ref{square}. In Section~\ref{strongproof}, we
prove Theorem~\ref{strong} by estimating separately the contributions
of primitive and imprimitive groups. For large odd degrees we
also use Theorem~\ref{main} and, when $(n,6)=1$, the lower bound
of Section~\ref{altlower}.
In Section~\ref{sec:auxiliary},
we construct the auxiliary equations and prove two determinant
estimates. In Section~\ref{sec:local}, we combine these results
to prove Theorem~\ref{main}(a). The proof of
Lemma~\ref{num} involves a finite computation using interval arithmetic.
The complete program is included in the \LaTeX{} source.

In Section~\ref{sec:determinants}, we develop the estimates needed
to apply the $p$-adic determinant method. In Section~\ref{sec:actions},
we apply these estimates to the various primitive groups to
prove Theorem~\ref{main}(b). Finally, in Section~\ref{lowsec},
we prove Theorem~\ref{lowerother} and establish the lower bounds
for $A_n$ mentioned after Theorem~\ref{main}.

\begin{remark}\label{effectivity}\normalfont
Theorem~\ref{square} applies from degree 4 onwards. In
Theorem~\ref{main}, the lower limit on~$n$ depends on $\eps$.
In part (a), we take $M>2/\eps$ in Section~\ref{reduction} and
treat separately the primes dividing the field discriminant to
order greater than $2M$. In part (b), we take $3\vartheta<\eps$ in
Section~\ref{sec:determinants}. We then require $n$ large
enough to absorb the respective error terms. Our limiting
arguments give no explicit value of $n_0(\eps)$, and the use
of the exceptional set in~\eqref{RV} gives no effective
implied constant here.
\end{remark}

\section{Counting polynomials by varying their roots}\label{sec:count}

Let $\mathcal F$ be a nonempty set of separable monic integer
polynomials of degree $n$ and height at most $H$. In
Section~\ref{lat}, we associate to each $f\in\mathcal F$ a lattice
$L(f)$ with norm $\|\cdot\|_f$. We denote by $\mathcal V(f)$
the set of vectors of norm at most one in this lattice.
Our aim is to prove that for every $\eps>0$,
\begin{equation}\label{singlecount}
 \#\mathcal F\ll_{n,\eps} H^\eps
 \max\bigl\{H,\max_{f\in\mathcal F}\#\mathcal V(f)\bigr\}.
\end{equation}
The lattices may all be different. As explained in the
introduction, we relate them by using a single linear form on
the coefficient vectors modulo a prime. In Sections~\ref{count}
and~\ref{countproof}, we state and prove a more general version
of~\eqref{singlecount} allowing us to count a polynomial together
with auxiliary data.

We apply~\eqref{singlecount} first to polynomials of nonzero
square discriminant. In even degree the estimate for
$\#\mathcal V(f)$ in Lemma~\ref{basic} will suffice to give
the upper bound of Theorem~\ref{square}. In odd degree we shall
need the more general version, with the plane spanned by the
short variations as our auxiliary data. Finally, in
Section~\ref{strongproof}, we turn to irreducible polynomials
and prove Theorem~\ref{strong}.

\subsection{The lattice associated to a polynomial}\label{lat}

For $f\in\mathcal F$ with roots $\alpha_1,\ldots,\alpha_n$, we
put $K=\Q[X]/(f)$ and $\alpha=X\bmod f$. Thus $K$ is a product
of number fields if $f$ is reducible. We write $\OO_K$ for
its ring of integers and $D_K=|\disc\OO_K|$ for its absolute
discriminant.

For $u\in K$, let $u_i$ be its image under $\alpha\mapsto\alpha_i$.
As in the introduction, varying the roots by $su_i$ varies the
coefficients to first order by $sC_f(u)$, where
\[
 C_f(u)=-\sum_i u_i f(X)/(X-\alpha_i),\qquad
 C_f^{-1}(g)=-g(\alpha)/f'(\alpha)\quad(\deg g<n).
\]
The coefficients of $C_f(u)$ are traces of $u$ times elements of
$\OO_K$. They are therefore integral for $u$ in the trace dual
$\OO_K^\vee=\{u\in K:\tr_{K/\Q}(u\OO_K)\subseteq\Z\}$.
We shall use a lattice between $\OO_K$ and $\OO_K^\vee$.

To measure the variation of the $i$th root, we let $B_i$ be the
least power of two at least $\max(1,|\alpha_i|)$ and put
\[
             \|u\|^2=\sum_i |u_i/B_i|^2
\]
on $K\otimes_\Q\R$. The product $\prod_i B_i$ is at most $2^n$
times the Mahler measure $\prod_i\max(1,|\alpha_i|)$ of $f$.
Thus $\prod_i B_i\ll H$ by Mahler's inequality. Here and below
$H\ge2$, and implied constants may depend on $n$. Writing
$|g|_\infty$ for the height of a polynomial $g$, we have
\[
 \left|f(X)/(X-\alpha_i)\right|_\infty\ll\prod_{j\ne i} B_j,
 \qquad |C_f(u)|_\infty\ll\|u\|\prod_i B_i\ll H\|u\|.
\]
In particular, a variation of the roots of bounded norm changes
the coefficients by $O(H)$.

We now construct $L(f)$ by adjoining to $\OO_K$ at most one
generator at each ramified prime $p>n$. We write
$\OO_p=\OO_K\otimes\Z_p$. For $p>n$, let $e$ be the order of
inertia, $t^e=p$, and $R$ the ring of integers of a sufficiently
large finite unramified extension of $\Q_p$. By tameness, each
cycle of length $a$ of a generator of inertia gives a factor
$R[\varpi]$ of $\OO_K\otimes R$, where $\varpi=t^{e/a}$.
Ordering the embeddings by $\varpi\mapsto\zeta_a^k\varpi$ for
$0\le k<a$, we obtain from $1,\varpi,\ldots,\varpi^{a-1}$ the basis
\[
 t^{w_i}e_i=t^{ej/a}(1,\zeta_a^j,\ldots,\zeta_a^{(a-1)j}),
 \qquad 0\le j<a,
\]
where $\zeta_a$ is a primitive $a$th root of unity. We number
the vectors over all cycles by $i$, extending each by zero on
the other factors. Thus $\alpha=\sum_i y_i e_i$ with $t^{-w_i}y_i\in R$.

We define $W_p$ by $W_pe_i=w_ie_i$. Modulo $p$ this operator
acts as $t\partial_t$ on expansions in $t$, since the derivation
preserves $(t^e)$. Frobenius permutes the factors and changes
uniformizers by roots of unity. Hence $W_p\alpha\bmod p$
descends to a class $b_p\in\OO_K/p\OO_K$. At unramified primes
all the weights vanish.

We call $p$ {\it active} if $b_p\ne0$. For each such $p$ we choose
a lift $\widetilde b_p\in\OO_K$ of $b_p$ and put
\[
                L(f)=\OO_K+\sum_{p\ {\rm active}}\Z\,\frac{\widetilde b_p}{p}.
\]
This lattice is independent of the lifts. At an active prime $p$,
each $u\in L(f)$ is congruent modulo $\OO_p$ to
$\lambda_p\widetilde b_p/p$ for a single $\lambda_p\in\Z_p$ determined
modulo $p$. For example, suppose inertia interchanges
two pairs of roots and fixes the others. We may write the pairs
as $z_i\pm c_i\sqrt p$ with $z_i,c_i\in R$ for $i=1,2$. On
the two pairs the coordinates of $u$ are then congruent
to $\pm\lambda_p c_i/\sqrt p$ modulo integral elements, with the
{\it same} $\lambda_p$ for both pairs.

On each factor $W_p$ kills the constant term, so
$W_p\alpha/p\in\varpi^{1-a}R[\varpi]$. This last ideal is the
trace dual of $R[\varpi]$, since the derivative of $X^a-p$
at $\varpi$ is $a\varpi^{a-1}$. It follows that
$\OO_K\subseteq L(f)\subseteq\OO_K^\vee$.
We denote by $P_0$ and $R_0$ the products of the active and
the remaining ramified primes $p>n$, respectively. Since
$[L(f):\OO_K]=P_0$, the covolume in our norm is given by
\begin{equation}\label{cov}
 \covol L(f)=\frac{\sqrt{D_K}}{P_0\prod_i B_i},\qquad P_0R_0\le\rad D_K.
\end{equation}
We now bound the successive minima $\lambda_i$ of $L(f)$, $1\le i\le n$.
For $0\ne u\in L(f)$ the nonzero integral polynomial $C_f(u)$
has height at least one, so $\|u\|\gg H^{-1}$. Conversely,
the $n$ elements
\[
 \beta_0=1,\qquad \beta_i=\alpha^i+a_1\alpha^{i-1}+\cdots+a_i
 \quad(1\le i<n)
\]
belong to $\OO_K$ and are independent by triangularity. At
each embedding $|\beta_i|\le nH$, using
$\beta_i=-\sum_{j>i}a_j\alpha^{i-j}$ when $|\alpha|>1$.
Thus
\begin{equation}\label{min}
               H^{-1}\ll\lambda_1\le\cdots\le\lambda_n\ll H.
\end{equation}

\begin{lemma}\label{basic}
Suppose every ramified prime $p>n$ occurs in $D_K$ to exponent
at least two. If $r=\#\{i:\lambda_i\le1\}$, then
\[
 \#\mathcal V(f)
 \asymp\prod_{i\le r}\lambda_i^{-1}
 \ll\min\{H^r,H^{n+1-r}/R_0\}.
\]
\end{lemma}

\begin{proof}
Counting in a reduced basis gives the first comparison, and
\eqref{min} gives the bound $O(H^r)$. Since $P_0R_0\le\sqrt{D_K}$,
Minkowski's second theorem and~\eqref{cov} give
$\prod_i\lambda_i\gg R_0/H$. The second bound follows since
$\prod_{i>r}\lambda_i\ll H^{n-r}$.
\end{proof}

\subsection{From variations to polynomials}\label{count}

We first consider the case $\mathcal X=\mathcal F$ of a family
of polynomials, with no auxiliary data. At $f$ we take as our
tangents the integral coefficient vectors $\dot f=C_f(u)$ with
$u\in L(f)$, and give $\dot f$ the norm $\|u\|$. Thus the
tangents of norm at most one are in bijection with $\mathcal V(f)$.
If all the polynomials satisfy a fixed polynomial equation
$F(f)=0$, we shall be able to count in~\eqref{singlecount}
only those $u$ for which
\[
                   F(f+sC_f(u))\equiv0\bmod s^2.
\]
In particular, an equation satisfied by the polynomials may
help us even when we have no way to count its solutions directly.
We shall also allow the equation to involve parameters common
to the family, as follows.

In odd degree we shall wish to count a polynomial together with
a plane. We therefore allow a list $P$ of auxiliary integers,
which we vary along with $f$. Let $\mathcal X$ be a nonempty
set of integral points $x=(f,P)$, where we identify $f\in\mathcal F$
with its $n$ nonleading coefficients and allow $P$ to be empty.
Suppose the $m$ coordinates of $x$ have positive bounds $B'_i\ll H$
and satisfy a fixed system of polynomial equations and nonvanishing
conditions. These may involve integral parameters of size $H^{O(1)}$
common to all the points.

By a tangent $\dot x=(\dot f,\dot P)$ at $x$ we mean a solution
of the linearized equations, keeping the common parameters fixed.
We write $\dot f=C_f(u)$ and require $\dot x$ to be integral
and $u$ to belong to $L(f)$. We use the norm
\[
             \|\dot x\|_x=\max\{\|u\|,\max_i|\dot x_i|/B'_i\}.
\]
For $f$ alone with coefficient bound $H$, we may use just $\|u\|$,
since $|C_f(u)|_\infty\ll H\|u\|$.

\subsubsection{Additional conditions on the variations}\label{sss:extratan}

The same multiplier that relates the variations of the roots at
a prime $p$ also gives information about functions of the roots.
For example, the mean of two roots is a regular function once
we have ordered the roots. We allow any such function $G$ on
a finite \'etale cover of an open set containing the point, and
write $dG$ for its variation at a chosen lift. The open sets,
covers and functions are taken from fixed finite lists over
$\overline{\Q}$, and may involve the common parameters. The
choice from the list and the lift may vary with the point and
the prime.

For $p>n$, we use $t^e=p$ and the unramified ring $R$ of
Section~\ref{lat}, enlarging $R$ as necessary. In the coordinates
$\alpha=\sum_i y_i e_i$ and $u=\sum_i dy_i e_i$, membership in
$L(f)\otimes\Z_p$ means that for some $\lambda_p\in\Z_p$ we have
\[
        t^{-w_i}(dy_i-\lambda_p w_i y_i/p)\in R
        \qquad(1\le i\le n).
\]
We allow two further conditions at $p$, always using the same
$\lambda_p$ for all the functions at the given point.

If $t^{-v}G\in R$ for an integer $v$, and $t^{-v}dG$ lies in
$\operatorname{Frac}(R)$ on every $\Q_p$-rational tangent with
the common parameters fixed, we may require
\begin{equation}\label{adjust}
                     t^{-v}(dG-\lambda_p vG/p)\in R.
\end{equation}
We call $v$ the weight of $G$. The hypothesis on $dG$ puts the
left side in the unramified field, leaving only integrality to
be proved. For example, if inertia interchanges two roots,
their mean $z$ and its variation $dz$ are unramified. For a
fixed $F\in\Z[X]$ with $F(z)\in pR$, we may take $G=F(z)$ of
weight $e$. Then~\eqref{adjust} gives
\[
             F'(z)\,dz\equiv\lambda_p e\,F(z)/p\pmod p.
\]
Thus if $F'(z)$ is a unit, the multiplier already occurring in
$L(f)$ determines $dz$ modulo $p$.

For a difference of two roots we need a condition that also
applies when inertia acts nontrivially. Whenever $G=t^j U$
with $U$ a unit in $R[t]$ and $j\in\Z$, we may require
\begin{equation}\label{logtest}
 p\,d\log G\equiv\lambda_p\left(j+\frac{t\partial_t U}{U}\right)\pmod p .
\end{equation}
We take this congruence modulo $p\OO_{\overline{\Q}_p}$.
When both sides belong to $R[t]$, this is simply a congruence
modulo $pR[t]$. Here $d\log G=dG/G$ refers to the variation of
the point, whereas $t\partial_t$ acts on the expansion of the value at $p$.
The latter operation is well defined modulo $p$ since it
preserves $(t^e)$.

For $p\le n$ we already require $u\in\OO_p$. We may likewise
require the variation of $Y\in\bigwedge^j\OO_p$ to belong to
this lattice if its embedding coordinates are functions as above
and $dY\in\bigwedge^j(K\otimes\Q_p)$ on rational local tangents.
At infinity, for $|G|\le B'$ with $B'>0$, we may include
$|dG|/B'$ in the maximum defining the norm.

We call a tangent satisfying the chosen conditions {\it admissible}.
We specify the conditions at each point in advance, using only
finitely many additional primes there. The weights may be any
integers satisfying the hypotheses above.

\begin{proposition}\label{countprop}
Let $\mathcal T(x)$ be the set of admissible tangents at $x$
of norm at most one. For any $\eps>0$, we have
\[
       \#\mathcal X\ll_\eps H^\eps
       \max\bigl\{H,\max_{x\in\mathcal X}\#\mathcal T(x)\bigr\},
\]
where the implied constant depends only on the fixed data and
$\eps$, uniformly in the common parameters and the choices of
additional conditions.
\end{proposition}

In particular, taking $\mathcal X=\mathcal F$ with no additional
conditions gives~\eqref{singlecount}.

\subsection{Proof of Proposition~\ref{countprop}}\label{countproof}

We shall sort the points of $\mathcal X$ according to the value
of a linear form modulo a prime. To bound the size of a fiber,
we shall vary several points of the fiber simultaneously. The
advantage of doing so is that we can then afford to fix a
bounded number of common coordinates, including the coefficients
of the linear form. We begin with the geometric facts that give
us sufficiently many such variations.

\subsubsection{Vojta's inequality and the lattice of tangents}\label{sss:covtan}

In 1998, Vojta~\cite[Conjecture~2.3]{Vojta} formulated a
version of his conjecture with a truncated counting function.
We use the following rational-point case of the theorem of
Alp\"oge, Anonymous, and Claude~\cite{AAC} proving this conjecture.
All heights in this subsection are logarithmic.

\begin{theorem}[Alp\"oge, Anonymous, and Claude]\label{thm:RV}
Let $Y$ be a smooth projective geometrically integral variety
over $\Q$, $K_Y$ a canonical divisor, $\Delta_0$ a reduced
divisor with strict normal crossings, and $A'$ a big divisor
on $Y$. For each $\eta>0$ there is a proper closed subset
$Z\subset Y$ containing the supports of the three divisors
such that for every finite set $S$ containing infinity and
the primes of bad reduction of a fixed model of the pair, and
for all $y\in Y(\Q)\setminus Z$, we have
\begin{equation}\label{RV}
 h_{K_Y+\Delta_0}(y)\le
 \sum_{\substack{p\notin S\\y\bmod p\in\Delta_0}}\log p
       +\eta h_{A'}(y)+O(1).
\end{equation}
The constant may depend on $S$, the choice of Weil heights,
the divisors, $Y$ and $\eta$. The exceptional set $Z$ may be
chosen independently of $S$ and of the heights.
\end{theorem}

This is the first assertion of \texttt{VojtaBothDegrees}
in~\cite{AAC} with $k=F=\Q$ and $r=1$. The field discriminant
term vanishes, and $h_{K_Y}+h_{\Delta_0}=h_{K_Y+\Delta_0}+O(1)$.
We take the local heights of $\Delta_0$ outside $S$ to be those
of the fixed integral model. At such a prime $p$ the local height
is the intersection multiplicity of the section $y$ with $\Delta_0$
times $\log p$. Truncating at $\log p$ thus counts the prime
only once, even when $y$ reduces to a crossing.

Suppose we have a sequence of points $y\in Y(\Q)$ of ample
height $O(\log H)$, with $H\to\infty$, eventually avoiding each
proper closed subset of $Y$. We take $A'$ ample. By~\eqref{RV}, for each
fixed $\eta>0$ the difference between the height on the left
and the sum on the right is at most $\eta h_{A'}(y)+O(1)$
sufficiently far along the sequence. Dividing by $\log H$ and
then letting $\eta$ tend to zero, we may thus replace the last
two terms in~\eqref{RV} by $o(\log H)$.

Off $\Delta_0$ the logarithmic tangent bundle
$T_Y(-\log\Delta_0)$ agrees with the ordinary tangent bundle.
In local \'etale coordinates $s_1,\ldots,s_d$ in which
$\Delta_0$ is given by $s_1\cdots s_l=0$, its dual has basis
\[
 d\log s_1,\ldots,d\log s_l,\ ds_{l+1},\ldots,ds_d.
\]
We use the lattice of tangents on which these differentials
are integral at each good prime, fixed integral models at the
remaining finite places and a smooth metric at infinity.
We denote the resulting lattice in $T_yY$ by $\Lambda_0$.

\begin{lemma}\label{lem:covtan}
At each prime in~\eqref{RV} we put $m_i=\ord_p s_i(y)$
for $i\le l$ and define $w_p$ by
\[
 d\log s_i(w_p)=m_i\quad(i\le l),\qquad ds_i(w_p)=0\quad(i>l).
\]
Adjoining $w_p/p$ locally at these primes gives a lattice
$\Lambda$ of covolume at most $H^{o(1)}$.
\end{lemma}

\begin{proof}
Since the crossings are strict, we may take the coordinates
at the reduction of $y$ over $\Z_p$, so $w_p$ is defined over
$\Q_p$. The determinant of the logarithmic cotangent bundle
is $\OO_Y(K_Y+\Delta_0)$, as we see by wedging the displayed
basis. Taking the norm of a generator of the top exterior power
of $\Lambda_0$ thus gives
\[
 \log\covol\Lambda_0=h_{K_Y+\Delta_0}(y)+O(1).
\]
Here we have used the definition of the height of a line
bundle as the negative logarithm of the norm of a primitive
integral generator of its fiber, applied to the dual bundle.

The local index is $p$ unless $p$ divides every $m_i$. In
the latter case $\sum_i m_i\ge p$. With $M=\sqrt{\log H}$,
the total contribution of such primes to~\eqref{RV} is at most
\[
 M\log M+\frac{h_{\Delta_0}(y)+O(1)}M=o(\log H),
\]
since $h_{\Delta_0}(y)=O(\log H)$ and the omitted local heights
of this effective divisor are bounded below. Subtracting the
logarithm of the index from $\log\covol\Lambda_0$ gives the
lemma.
\end{proof}

\subsubsection{Passage to algebraic functions}\label{sss:algpass}

Suppose now that we have finitely many nonzero functions $G$
in a finite Galois extension of $\Q(Y)$. We assume the
normalization of $Y$ in this extension is \'etale off
$\Delta_0$ and the $G$ are units there. We may enlarge $S$
by a fixed finite set before applying Lemma~\ref{lem:covtan},
and we include the primes $p\le n$ in $S$.

\begin{lemma}\label{lem:algpass}
After multiplying $\Lambda$ by a fixed positive integer,
each vector $\xi$ in it satisfies $|dG(\xi)|\ll |G(y)|\,\|\xi\|$
at infinity for all branches of all the functions. At every
finite prime, $d\log G(\xi)$ is integral unless we have adjoined
$w_p/p$. At such a prime, writing
$\xi=\xi_0+c_pw_p$ with $\xi_0\in\Lambda_0\otimes\Z_p$ and
$c_p\in p^{-1}\Z_p$, we have
\[
 d\log G(\xi)-\frac{c_p}{e}
           \left(j+\frac{t\partial_t U}{U}\right)
 \quad\hbox{integral}
\]
whenever $G(y)=t^j U$, $t^e=p$, $e\mid n!$ and $U\in R[t]^\times$.
The coefficient $c_p$ is the same for all the functions.
\end{lemma}

\begin{proof}
We choose a common multiple $N$ of $n!$ and all the ramification
indices over the components of $\Delta_0$. In each of finitely
many charts as above we adjoin $r_i$ with $r_i^N=s_i$ for
$i\le l$. The new chart is smooth, with $r_i$ replacing $s_i$.
The normalized pullback of the cover is now \'etale. In fact,
the base change has ramification index $N$ along each boundary
component, so Abhyankar's lemma removes ramification in
codimension one in characteristic zero. Purity of the branch
locus then gives the assertion everywhere (see the Stacks
Project, Tags \href{https://stacks.math.columbia.edu/tag/0BRM}{0BRM}
and \href{https://stacks.math.columbia.edu/tag/0BJE}{0BJE}).

The divisor of each $G$ on this smooth cover is supported on
the coordinate divisors $r_i=0$. Locally we may therefore write
\[
 G=U_0\prod_{i\le l}r_i^{a_i},\qquad
 d\log G=d\log U_0+\sum_{i\le l}(a_i/N)\,d\log s_i
\]
with $U_0$ a unit and $a_i\in\Z$. Thus $d\log G$ is regular
on the pullback of the logarithmic tangent bundle. We enlarge
$S$ so that $N$ is a unit and these finitely many charts,
\'etale maps and factorizations extend over $\Z[S^{-1}]$.
It follows that $d\log G$ is integral on $\Lambda_0$ outside $S$.

At each fixed place the norms of these linear forms are
bounded by compactness. To see this, we cover the compact set
of local points of $Y$ by finitely many compact subsets of
the charts. The maps above the charts are finite and the
lifts lie in extensions of bounded degree, of which there
are only finitely many at each finite place. This proves the
assertion at infinity and allows us to clear the denominators
at the finite places in $S$ by a fixed integer.

It remains to evaluate $d\log G$ on $w_p$. We take $\pi^N=p$.
After unramified extension each $r_i$ is $\pi^{m_i}$ times
an unramified unit, and the lifts are defined over $R[\pi]$
by \'etaleness, enlarging $R$ if necessary. Modulo $p$, the
two derivations obtained by differentiating along $w_p$ and
by applying $(\pi/N)\partial_\pi$ to values agree on every
regular function. They agree on the coordinates, giving
$m_i r_i/N$ on $r_i$ and zero on the remaining $s_i$, and
this determines them by \'etaleness. Applying this observation
to $U_0$ and using the displayed formula for $d\log G$ gives,
if $G(y)=\pi^b U_1$ with $U_1$ a unit,
\[
 d\log G(w_p)\equiv
       \frac1N\left(b+\frac{\pi\partial_\pi U_1}{U_1}\right)\pmod p .
\]
This holds also for negative $b$. Since $t=\pi^{N/e}$ up
to an unramified unit, the right side is
$(j+t\partial_t U/U)/e$ when $G(y)=t^jU$.
The lemma follows since $pc_p\in\Z_p$.
\end{proof}

We record how this gives both local conditions.
For primes where we did not adjoin a vector we put $c_p=0$.
For $p>n$ we take $\lambda_p=pc_p/e$, using the inertia
order $e$ of the polynomial in question. Lemma~\ref{lem:algpass}
immediately gives~\eqref{logtest}. If $G=t^v z$ with
$0\ne z\in R$, we have $j=v+e\ord_p z$ and can take
$U$ unramified. Hence
\[
 t^{-v}\bigl(dG(\xi)-\lambda_p vG/p\bigr)
           =za+c_p z\ord_p z
\]
with $a$ integral. This is integral since $z\ord_p z\in pR$.
Once we fix the common parameters, the hypothesis on $dG$
places the left side in $\operatorname{Frac}(R)$, giving~\eqref{adjust}.
For an integral rational coordinate $G$, the variation $dG$
is integral even before we fix the parameters. For $p>n$ this
follows by taking $v=0$, and for $p\le n$ it follows from
$dG=G\,d\log G$ and Lemma~\ref{lem:algpass}, since $p\in S$.
A coordinate vanishing identically has zero variation.

\subsubsection{Completion of the proof of Proposition~\ref{countprop}}\label{sss:fiber}
\begin{proof}
We put $U=\max\{H,\max_x\#\mathcal T(x)\}$ and $T=H^\tau$
with $0<\tau<\min(1,\eps/(m+3))$. We choose a prime
$q\asymp UT^{m+3}$. The admissible tangents at $x$ form an
additive group. By covering the ball of radius $T$ by $O(T^m)$
balls of radius $1/2$ and taking differences, we see that there
are $O(UT^m)$ such tangents of norm at most $T$. Every nonzero
one remains nonzero modulo $q$, since $|\dot x|_\infty\ll HT<q$
for large $H$. Thus a random linear form $A$ modulo $q$ kills
any given nonzero one with probability $1/q$. At each point the
probability of killing even one is $O(T^{-3})$. We may therefore
choose $A$ avoiding all such nonzero tangents at half or more
of the points, and retain just those points.

Since $q\ll H^\eps U$, it suffices to bound the size of each
fiber $Ax\equiv c\bmod q$. Suppose these sizes are unbounded.
For each fiber we take all ordered $k$-tuples of points in it,
allowing repetitions, and write
\[
              Ax_i=c+qh_i,\qquad h_i\in\Z,\quad 1\le i\le k.
\]
We adjoin to the tuple $(x_i,h_i)_{1\le i\le k}$ the $d_0$
common coordinates $A,c,q$ and the original parameters.
We let these vary at first. Taking least nonnegative
representatives and using $U\ll H^m$ gives a bound $O(H^C)$
for all coordinates with $C$ independent of $k$. We fix
\[
                      k>d_0+(Cd_0+2)/\tau .
\]

Along a sequence of fibers some coordinate of $x$ takes
unboundedly many distinct values. The projection of the tuples
to the $k$ copies of this coordinate contains arbitrarily
large Cartesian grids, so is Zariski dense in $\A^k$ by
interpolation. We take an irreducible component of their
closure dominating $\A^k$. It has dimension $d\ge k$ and
is geometrically integral over $\Q$ by density of rational
tuples. By enumerating the proper closed subsets defined over
$\overline\Q$, we may choose a sequence of tuples eventually
avoiding each of them.

On this one variety we now take all the functions used in
specifying the conditions, including the roots, Fourier
coordinates, exterior coordinates and tuple coordinates.
We pull back the fixed covers wherever they apply generically
and take all branches and conjugates in one finite Galois
extension of the function field. We may omit branches vanishing
identically, since their variations along our variety are zero.
On a dense open set the extension is \'etale and the remaining
functions are units on the normalization. Resolving a projective
closure and its boundary~\cite{Hir} gives a smooth projective
model $Y$ over $\Q$ with reduced strict normal crossings
boundary $\Delta_0$ as required above. On shrinking the open set
if necessary, our tuples correspond to points $y\in Y(\Q)$
eventually avoiding every proper closed subset. Their ample
height is $O(\log H)$ by the height estimate for a fixed
rational map (see~\cite[Theorems B.2.5 and B.3.2]{HS}).
The point of allowing the common coordinates to vary was to
obtain a single variety $Y$ on which to apply the height
inequality and the two lemmas. We shall now require the
{\it variations} of the common coordinates to vanish. Thus we
need no uniformity in~\eqref{RV} as $Y$ varies.

By Lemma~\ref{lem:algpass}, variations of all tuple coordinates
in a fixed multiple of $\Lambda$ are integral. At $p\le n$
we may further ensure integrality in $\OO_p$ and its exterior
powers whenever the variations lie in the corresponding
rational spaces. In fact, their embedding coordinates are
integral by the lemma and integrality of the original entries.
Passing to integral bases costs only fixed denominators, since
there are only finitely many local algebras of degree $n$.
At infinity Lemma~\ref{lem:algpass} bounds each variation by
a constant times the absolute value of the function times the
tangent length. Thus projection to the $d_0$ common coordinates
has norm $O(H^C)$ and integral image. The kernel lattice has
rank at least $k-d_0$ and covolume at most $H^{Cd_0+o(1)}$,
by Lemma~\ref{lem:covtan}. In fact the orthogonal projection
of the lattice off the kernel has covolume $\gg H^{-Cd_0}$,
since its image has covolume at least one.
As $T^{k-d_0}>H^{Cd_0+2}$, Minkowski's theorem gives a
nonzero tangent of length $o(T)$ fixing the common coordinates.

The original equations
hold identically on our variety, and the local conditions now
follow from Lemma~\ref{lem:algpass} as explained above, using
also~\eqref{adjust} for the Fourier coordinates $y_i$ of
Section~\ref{lat}. Here $c_p$ is common to the whole tuple.
For the $i$th polynomial, with inertia of order $e_i$ at $p>n$,
we take $\lambda_{p,i}=pc_p/e_i$. We thus obtain admissible tangents of norm
at most $T$ with $A\dot x_i=q\dot h_i$ and $\dot h_i\in\Z$.
Our choice of $A$ forces every $\dot x_i$ and hence every
$\dot h_i$ to vanish. Since the tuple coordinates determine
the tangent on our open set, this is a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{square}}\label{odd}

For the lower bounds in Theorem~\ref{square}, let $g$ be monic
of degree $m$. As in~\cite{BBM}, we have
\[
 \disc(g(x^2))=(-4)^m g(0)(\disc g)^2.
\]
We take $g(0)=(-1)^mb^2$, $1\le b\le\sqrt H$, and vary the other
$m-1$ coefficients freely in $[-H,H]$. For each $b$, only
$O_m(H^{m-2})$ choices give a repeated root, since $\disc g$
does not vanish identically for fixed $g(0)\ne0$. Thus for $n=2m$ we
obtain $\gg_n H^{n/2-1/2}$ examples. For $n=2m+1$, we obtain
$\gg_n H^{n/2-1}$ examples by multiplying the same polynomials
by $x$, which multiplies the discriminant by $g(0)^2$.

We now turn to the upper bounds in Theorem~\ref{square}.
We shall use only the hypothesis of
Lemma~\ref{basic}. It holds when $\disc f$ is a square, since
$|\disc f|=D_K[\OO_K:\Z[\alpha]]^2$. In even degree,
$\min(r,n+1-r)\le n/2$, so the lemma and~\eqref{singlecount}
already give the required bound.

Let $n\ge5$ be odd and put $r=(n+1)/2$. Our aim is to obtain
the bound $O_\eps(H^{r-3/5+\eps})$.

By~\eqref{singlecount}, it suffices to consider polynomials
$f$ with $\#\mathcal V(f)>H^{r-3/5}$. For such $f$ precisely $r$
minima are at most one, since otherwise Lemma~\ref{basic}
gives $\#\mathcal V(f)\ll H^{r-1}$. We put
$\Delta=\lambda_1\cdots\lambda_r$ and $D_0=H^r\Delta$. By
\eqref{cov}, \eqref{min}, and Lemma~\ref{basic},
\[
 1\ll D_0\ll H^{3/5},\qquad \lambda_r\ll D_0/H,\qquad
                          \lambda_{r+1}\gg R_0H/D_0 .
\]
Thus $\lambda_r\to0$ and $\lambda_{r+1}\to\infty$. The
vectors attaining the first $r$ minima span a plane containing
every lattice vector of bounded length. We shall count $f$
together with this plane, using two facts about its image in
coefficient space.

We choose $v_1,\ldots,v_r$ attaining the first $r$ minima and put
\[
        Y=v_1\wedge\cdots\wedge v_r,\qquad P=(\bigwedge^r C_f)Y .
\]
First, $\|Y\|\le\Delta$ and $P$ is an integral Pl\"ucker vector
for the plane $V\subset N=\Q[X]_{<n}$ spanned by the $C_f(v_i)$.
It has size $O(H^r\Delta)=O(D_0)$ since the $i$th vector has
coefficients $O(H\lambda_i)$. We fix one such $P$ for each $f$.
Second, $1,\alpha$ have bounded norm, so their images give
\begin{equation}\label{inc}
                             f',\ Xf'-nf\in V .
\end{equation}
To apply Proposition~\ref{countprop} to $(f,P)$ we impose
the Pl\"ucker equations for $P$ to be decomposable, together with
$f'\wedge P=(Xf'-nf)\wedge P=0$. These are equations in $f,P$
alone. In particular, we never need to differentiate our choice of
vectors attaining the minima.

For any admissible tangent $(g,\dot P)$ of bounded length, we
have $g=C_f(u)\in V$ by the gap between $\lambda_r$ and
$\lambda_{r+1}$. To bound the number of possible $g$ for a
given $\dot P$, we consider differences of tangents having
the same $\dot P$. Differentiating the two incidence equations
with $\dot P=0$ gives $g',Xg'-ng\in V$. Thus these differences
in the first coordinate belong to
\[
                 U=\{g\in V:g',Xg'\in V\}.
\]

\subsubsection{The exceptional planes}\label{sss:planes}

For fixed $\dot P$ we have $O(H^{\dim U})$ choices for $g$,
as we see by projecting onto independent coefficients.
We first show that, apart from a sufficiently small set of
polynomials, we have
\[
 \dim U\le r-2,\qquad
 \dim(V+V'+XV')\ge r+2,
\]
where $V'=\partial_X V$.

The space $V$ cannot be stable under differentiation, since
it contains $f'$ of degree $n-1$ and has dimension $r<n$.
Thus if either inequality fails, we have a pair
\[
 (V_-,V_+)=(U,V)\quad\hbox{or}\quad (V,V+V'+XV'),
 \qquad \dim V_+=\dim V_-+1.
\]
To remove the kernel of differentiation we take $a$ least with
$X^a\notin V$. We have $a<r$, since $V$ contains $f'$, and all
lower powers belong to $U$. Differentiating $V_-,V_+,f$ each
$a$ times, we obtain $W_-,W_+,F$, respectively. Then
$1\notin W_-$ and $d:=\dim W_+=\dim W_-+1$. By the product
rule and~\eqref{inc}, $W_+$ contains
$W_-',XW_-',F',XF'-(n-a)F$.

The hyperplane $W_-'$ consists precisely of the elements of
$W_+$ of degree less than $\deg F'=n-a-1$. Thus, starting
with a monic polynomial $q$ of least degree in $W_+$, we may
multiply by $X$ until we reach degree $\deg F'$. By elimination
of leading terms these multiples form a basis, whence
$\deg q=n-\dim V_+>0$.

Since $q$ divides $F'$ and $XF'-(n-a)F$, it divides $F$.
Thus $q$ divides both $g$ and $g'$ for every $g\in W_-+\Q F$.
Writing $q_0$ for the squarefree part of $q$, we obtain
$W_-+\Q F\subseteq qq_0\Q[X]_{\le d-\deg q_0}$ since
$\deg F=\deg q+d$. The left side has dimension $d$, so $q$
has just one root $z\in\Q$. In the first case $\deg q=r-1$,
and in the second $\deg q=r-2$ and $F'\in W_-$.
In either case $(X-z)^r\mid F$.
Since $F=f^{(a)}$, the denominator of $z$ divides $n!$ and
$|z|\ll H^{1/r}$ by Mahler's inequality. For fixed $a,z$
the $r$ Taylor conditions on $f$ are independent, giving
$O(H^{n-r})$ choices. We thus obtain $O(H^{r-1+1/r})$
polynomials in all, which suffices since $r\ge3$.

\subsubsection{Counting a polynomial together with a plane}\label{sss:flag}

We now exclude these exceptional families and group the values
of $D_0$ in dyadic intervals. Within each interval we apply
Proposition~\ref{countprop} to $(f,P)$, bounding the coordinates
of $P$ by a fixed multiple of the upper endpoint.
In specifying the admissible tangents we shall also use
$Y=(\bigwedge^r C_f^{-1})P$.
At infinity the $I$th embedding coordinate of $Y$ has size
$O(\Delta\prod_{i\in I}B_i)$, so we may include $\|\dot Y\|/\Delta$
in the norm. On rational local tangents $\dot Y$ belongs to the
rational exterior power by equivariance, since local Galois
permutes the roots and their variations together.

At $p\le n$ we require $\dot Y\in\bigwedge^r\OO_p$. At any
$p\nmid\disc f$ this holds automatically by differentiation
of $C_f^{-1}(g)=-g(\alpha)/f'(\alpha)$. For $p>n$ dividing
$\disc f$, we use the exterior coordinates on the $e_i$ of
Section~\ref{lat}, with $w_I=\sum_{i\in I}w_i$. At inactive
primes we apply~\eqref{adjust} to $Y_I$ with weight $w_I$.

At an active prime we put $b_p^*=W_p\alpha$. Completing $b_p^*$
to an integral basis over $R$, we see that $Y$ belongs locally
to $\bigwedge^r L(f)$ precisely when $pY$ and $b_p^*\wedge Y$
are integral. Thus we apply~\eqref{adjust} to $Y_I$ with weight
$w_I-e$, and to $(b_p^*\wedge Y)_J$ with weight $w_J$. These
functions are given by fixed formulas in roots and roots of
unity. Their normalized differentials are unramified by
equivariance and diagonality of $W_p$ in the weighted basis.

We fix a sufficiently large constant $C_n$ and call an admissible
tangent to $(f,P)$ {\it short} if its norm is at most $C_n$.
We denote the rational span of the short tangents by $S$.
Their number is bounded by a constant times the reciprocal of
the lattice covolume in $S$.
We may use the Euclidean norm on $(u,\dot Y/\Delta)$ since
$|g|_\infty\ll H\|u\|$ and
$|\dot P|_\infty\ll D_0(\|u\|+\|\dot Y\|/\Delta)$ by the product rule.

We shall use two projections, the first to exploit the gap
between the minima and the second to use our bound on $\dim U$.
We first project onto $u$. The image has rank at most $r$
and hence covolume $\gg\Delta$ by the successive minima.
In the kernel $u=0$, so at an active prime $db_p^*=0$ and
$\lambda_p\equiv0\bmod p$. Thus~\eqref{adjust} gives the
same integrality conditions on $\dot Y$ as on $Y$. At any
other ramified prime $p>n$, the difference of two kernel vectors
with the same $\lambda_p\bmod p$ has integral exterior coordinates
in the weighted basis, by~\eqref{adjust}. At unramified primes
all the weights are zero. Thus intersecting the kernel with
$\bigwedge^r L(f)$ costs an index of at most $R_0$.

After scaling by $1/\Delta$, the first two minima of this
exterior lattice are $\gg1$ and $\gg\lambda_{r+1}/\lambda_r$,
respectively. To see this we take a reduced basis with lengths
comparable to the successive minima. Its exterior products
have bounded orthogonality defect. Each product other than
the first replaces at least one vector of length $O(\lambda_r)$
by one of length $\gg\lambda_{r+1}$. Thus if the kernel has rank at least
two its covolume is $\gg\lambda_{r+1}/(R_0\lambda_r)$.
Multiplying by the image covolume gives at most
$O(\Delta^{-1}R_0\lambda_r/\lambda_{r+1})=O(H^{r-2}D_0)$ short
tangents, which suffices.

We may therefore assume that the kernel has dimension at most
one, so $s=\dim S\le r+1$. We now project onto $\dot P$ and
denote the image space by $J$, its dimension by $m$ and its
height by $E$. Here the height of a rational subspace is the
covolume of its integral lattice. In each fiber we have
$O(H^{s-m})$ choices for $g$, with $s-m\le r-2$ since the kernel
embeds in $U$. As $J$ is spanned by integral vectors of size
$O(D_0)$, the number of short tangents is
\begin{equation}\label{oddproj}
                 \ll H^{s-m}D_0^m/E,\qquad
                  s-m\le\min(r-2,r+1-m).
\end{equation}
This gives
$O(H^{r-2}D_0^2)$ if $m\le2$ and $O(H^{r-3}D_0^4)$ if $m\ge4$.
Both estimates suffice since $D_0\ll H^{3/5}$. For $m=3$ we
obtain $O(H^{r-2}D_0^3/E)$, which also suffices if $E\ge D_0$.
We are left with $m=3$ and $E<D_0$. It suffices to save a
factor of $D_0/E$ in this case.

\subsubsection{The case of a three-dimensional image}\label{sss:three}

We first show that in this remaining case we can recover
$J$ from $P$. We put $A=\partial_X$, $T_X=X\partial_X$,
acting on exterior powers by the product rule. We claim that
we may assume
\begin{equation}\label{oddeq}
               J=J_0:=\langle P,AP,T_XP\rangle .
\end{equation}
Varying the scalar of $Y$ gives $\dot P=P$, while translating
and dilating the roots with $Y$ fixed give $-AP$ and
$r(n-1)P-T_XP$, respectively. These variations are short
and satisfy~\eqref{adjust} with multiplier zero, since
$W_p\alpha$ stays fixed or is itself dilated.
Thus $J_0\subseteq J$ for every $m$.

A dependence among the three vectors would make $V$ stable
under $A$, already excluded, or under $(X-z)A$ for some
rational $z$. In the latter case $V$ is spanned by powers
of $X-z$, since the eigenvalues are distinct. We treat each
such family separately from the outset by requiring $[P]$
to lie in the smooth translation orbit of the corresponding
monomial plane. Even allowing the scalar of $P$, we then
have $m\le2$. This proves our claim.

Let $W$ be the common radical on $J$ of the polar forms
$q(v+w)-q(v)-q(w)$ of the Pl\"ucker quadrics. By tangency
$P\in W$. In a basis adapted to $V$, a tangent has only
the original coordinate and those for replacing one vector.
The latter form the matrix of the induced map $V\to N/V$.
Since all coordinates for two replacements vanish, the
corresponding Pl\"ucker relations give the two-rowed minors of
this matrix. Thus $W=J$ would imply that every combination of
the maps induced by $A,T_X$ has rank at most one.
Two independent such maps whose sum has rank one share a
kernel or an image, giving $\dim U=r-1$ or
$\dim(V+V'+XV')=r+1$, both excluded.

On $J/W$, of dimension at most two, one polar form or a sum
of two is nonsingular, since two rank-one forms with different
kernels have nonsingular sum. It is integral on the quotient
lattice and of bounded norm on $J\cap W^\perp$. Taking its
determinant in a lattice basis gives $1\ll(E/\hts(W))^2$,
since the quotient covolume is $E/\hts(W)$.

We denote the primitive representative of $P$ by $P_*$ and
its length by $p_*$. The saving will come from counting $P$
together with a primitive Pl\"ucker vector $Q$ of length
$F\le p_*$. If $W=\Q P$, we take $Q=P_*$. If $W$ is a plane,
its vectors are precisely the decomposable vectors in $J$,
since the nonzero restricted quadrics have rank one. Thus
$\PP(W)$ is a pencil of $r$-planes containing an $(r-1)$-plane
$K_0$ and contained in an $(r+1)$-plane $K_1$. These are the
kernel and the inverse image in $N$ of the image of the rank-one
tangent map $V\to N/V$ at $[P]$. We take for $Q$ the Pl\"ucker
vector of a space of least height among $V,K_0,K_1$. Then
\[
             F^2\le\hts(K_0)\hts(K_1)=\hts(W)\ll E.
\]
For the equality we extend an integral basis of $K_0$ to one of
$K_1$, and wedge its first $r-1$ members with each of the last two.

We first separate the cases according as $Q$ represents $V$,
$K_0$, or $K_1$, breaking ties arbitrarily. We group $F$ dyadically,
using the upper endpoint of each interval as a bound for the
coordinates of $Q$. In each case, by~\eqref{oddeq}, $[Q]$ is a
regular function of $[P]$ on
the charts given by fixed ranks and nonzero pivot minors.
We impose the equations of this graph, retaining all the
previous conditions and bounds. Thus every tangent of norm at
most one to $(f,P,Q)$ projects to a short tangent to $(f,P)$.
We may therefore use the same $J$ and $E$ as before. We take
the span of the pairs $(\dot P,\dot Q)$ so obtained together
with $(P,0)$. The latter pair also satisfies the linearized
graph equations, since scaling $P$ leaves $[Q]$ fixed. As
$\dot P\in J$ determines $\dot Q$ modulo $Q$, this span has
dimension at most four.

For $W=\Q P$, the space $J$ is spanned by $Q,AQ,T_XQ$ of
size $O(F)$. We first count $\dot Q\in J$ and then $\dot P$,
obtaining $O((F^3/E)(D_0/F))=O(D_0^2)$ pairs since $F\ll E$.

For a plane $W$, we project this span onto $\dot Q$. The kernel,
identified with a subspace of $J$, contains $\Q P$ and lies in
$W$. For the latter inclusion, we observe that fixing $V,K_0$ or $K_1$
to first order makes $\dot P$ a multiple of $P$, divisible by
the Pl\"ucker vector of $K_0$, or a member of $\bigwedge^r K_1$,
respectively. In each case $\dot P$ is decomposable. Thus if
the kernel has dimension $j=1$ or $2$, its height is $p_*$ or
$\hts(W)$, respectively, in either case $\gg F^j$ and $\ll D_0$.
Its last minimum is therefore $O(D_0)$. Counting $\dot Q$ and
then each fiber gives
\[
             O\bigl(F^{4-j}(D_0/F)^j\bigr)=O(D_0^2)
\]
pairs since $F^2\ll D_0$. Each pair leaves $O(H^{r-2})$ choices
for $g$, as required. Applying Proposition~\ref{countprop} and
absorbing the dyadic sums into $H^\eps$ proves the upper bound
of Theorem~\ref{square} in odd degree.

\pdfbookmark[3]{Square discriminants of non-monic polynomials}{rem1}
\begin{remark}\label{rm:squarenon}\normalfont
The upper bounds in Theorem~\ref{square} hold for non-monic
polynomials with an additional factor of $H$. We sketch the
changes needed in the proof. We fix the leading coefficient
$a_0\ne0$ and first take $f$ primitive. The discriminant of $f$
is $a_0^{2n-2}$ times the discriminant of the rational power
basis. Since a change of basis multiplies the latter by a square,
$\disc f$ and the discriminant of an integral basis still have
the same square class. In the formula for $C_f$ we use $f$
itself, including $a_0$. The argument is unchanged at primes
not dividing $a_0$.

At $p\mid a_0$, we take $L(f)$ locally to be
$I=\OO_K+\alpha\OO_K$ and use its exterior powers without
enlargement. By Gauss's lemma, $[I:\OO_K]=|a_0|$ and the
coefficients of $f/(X-\alpha)$ belong to $I^{-1}$, so $C_f$
is integral on $I$. The vectors $1$ and
$\beta_i=a_0\alpha^i+\cdots+a_i$ for $1\le i<n$ are still
integral and of size $O(H)$ by the two expressions in
Section~\ref{lat}, used also at the finite places.
In~\eqref{cov} we replace $\prod_i B_i$ by
$|a_0|\prod_i B_i\ll H$ and include all ramified primes $p>n$
dividing $a_0$ in $R_0$. In Section~\ref{countproof}, setting
$c_p=0$ at $p\mid a_0$ costs an index of at most
$\prod_{p\mid a_0}p\le H$ for the entire tuple, allowed by
our choice of $k$. The affine variations used in~\eqref{oddeq}
are still allowed, since $1,\alpha\in I$ and we keep $Y$ fixed.

For $p>n$ dividing $a_0$, we use the basis $\varpi^{h+j}$,
$0\le j<a$, of the factor $\varpi^hR[\varpi]$ of
$I\otimes R$, with $\varpi=t^{e/a}$. The unweighted column
depends only on $h+j\bmod a$. The weights $(h+j)e/a$ and their
sums on exterior powers can be unbounded. Since $\lambda_p=0$,
integrality follows from $t^{-v}dG=(t^{-v}G)d\log G$ for the
fixed list of nonzero functions. For $p\le n$, the local
ideals up to powers of $p$ on each field factor form a finite
set, so fixed denominators suffice.

Finally, for $z=c/v$ in lowest terms, $(vX-c)^r\mid F$ implies
$v^r\mid n!a_0$ and $\max(|v|,|c|)\ll H^{1/r}$. Hence there are
$O_\eps(H^{1/r+\eps})$ choices of $z$. We conclude by summing
over $a_0$ and then over the content.
\end{remark}

\subsection{Proof of Theorem~\ref{strong}}\label{strongproof}

The upper bounds just proved apply also to proper primitive
groups. Indeed, such a group contains no transposition. Otherwise
the graph whose edges are its transpositions would be connected
by primitivity, so these transpositions would generate $S_n$.
Thus the tame discriminant formula gives the hypothesis of
Lemma~\ref{basic}.

To determine the order of magnitude in even degree, we need
a further saving for primitive groups. We obtain this saving
in Proposition~\ref{evenprim}. In Proposition~\ref{impcount}, we
determine the order of magnitude of the imprimitive contribution
in every composite degree. For large odd degrees, we combine
the latter estimate with Theorem~\ref{main}.

\subsubsection{Primitive groups in even degree}\label{primproof}

\begin{proposition}\label{evenprim}
Let $n=2m\ge4$. The number of monic integer polynomials of
degree $n$ and height at most $H$ having proper primitive
Galois group is $O_n(H^{m-c})$ for some $c=c(n)>0$.
\end{proposition}

The idea is to use the short vectors of the trace dual of
$L(f)$. Each gives a differential form that vanishes on the
short variations. We shall see that its exterior derivative
also vanishes on pairs of short variations once we impose
suitable additional conditions as in Section~\ref{sss:extratan}.
This will leave at most $m$ independent variations, and we
shall use primitivity to deal with the case of equality.

\begin{proof}
We choose $\eta>0$ sufficiently small in terms of $n$, and
then $\delta>0$ sufficiently small in terms of $n$ and $\eta$.

By~\eqref{singlecount} with $\eps=\delta/2$, we may restrict
attention to $f$ with $\#\mathcal V(f)>H^{m-\delta}$.
By Lemma~\ref{basic}, either
$m$ or $m+1$ minima are at most one. Suppose first that
$\lambda_{m+1}>2\sqrt n$. Then $\lambda_m\ll H^{-1+\delta}$
by~\eqref{min}. The images under $C_f$ of vectors attaining
the first $m$ minima span a space $V$ generated by integral
polynomials of height $O(H^\delta)$. It contains $f'$ and
$Xf'-nf$, since $1,\alpha$ have norm at most $\sqrt n$.
For fixed $V$ these conditions leave at most $m-1$ parameters
in $f$. In fact, on polynomials of degree less than $n$,
$T=X\partial_X-n$ is invertible. The differences of any two such polynomials
belong to $T^{-1}V$ and their derivatives to $V$. If the differences
spanned $T^{-1}V$, we would have $\partial_X T^{-1}V\subseteq V$.
Applying this operator successively to $f'$ would give $n$
independent elements of $V$. Thus there are $O(H^{m-1})$
possibilities for each of $O(H^{nm\delta})$ spaces.

We may therefore assume $\lambda_{m+1}\le2\sqrt n$. We have
$\lambda_1\cdots\lambda_{m+1}\ll H^{-m+\delta}$ and
$\lambda_1\cdots\lambda_n\gg H^{-1}$, whence
$\lambda_{m+2}\gg H^{1-\delta}$ by~\eqref{min}.
The trace dual of $L(f)$ consequently contains $m-1$ independent
elements $v$ satisfying
\[
         \max_i B_i|v_i|\ll H^{-1+\delta}.
\]
Indeed, we may take the last $m-1$ vectors of the dual of
a reduced basis, since the dual norm has weights $B_i$.
Since $\OO_K\subseteq L(f)$, we have $v\in\OO_K^\vee$. Thus
$v=Q(\alpha)/f'(\alpha)$
with $Q=-C_f(v)$ integral of height $O(H^\delta)$.
Moreover $\tr(v)=\tr(\alpha v)=0$, since both traces are
integers of absolute value less than one. Thus the coefficients of $X^{n-1}$
and $X^{n-2}$ in $C_f(v)$ vanish, so $\deg Q\le n-3$.
We fix these $m-1$ polynomials at a total cost $H^{O_n(\delta)}$.

On the space of ordered distinct roots we consider the forms
\[
        \omega_Q=\sum_i v_i\,d\alpha_i,\qquad
        v_i=\frac{Q(\alpha_i)}{f'(\alpha_i)}.
\]
We claim that we may require the short tangents in
Proposition~\ref{countprop} to satisfy
\[
          \omega_Q(u)=0,\qquad d\omega_Q(u,u')=0
\]
for every pair of short tangents $u,u'$ and every $Q$ in our
list. Here $d\omega_Q=\sum_i dv_i\wedge d\alpha_i$, with
$Q$ held fixed. The first equality follows by integrality and the
bound on $v$, since $\omega_Q(u)=\tr(vu)$. For the second
we include the bounds
$B_i|dv_i|\ll H^{-1+\delta}$ in the norm, as permitted in
Section~\ref{sss:extratan}. It remains to show that we can
make the rational number $d\omega_Q(u,u')$ integral up to
a bounded denominator.

At $p>n$ dividing $\disc f$, we write $y_i$ for the root
coordinates of Section~\ref{lat} and $z_i$ for the coordinates
of $v$ in the basis dual to the $e_i$ under the trace pairing.
Thus $\omega_Q=\sum_i z_i\,dy_i$.
We have $a_i^*=t^{-w_i}y_i,\ b_i^*=t^{w_i}z_i\in R$ and
\[
       S=\sum_i w_i y_i z_i=\tr(vW_p\alpha)\in pR
\]
since $W_p\alpha/p$ belongs to the local lattice after
extension to $R$. We apply~\eqref{adjust}
to $z_i$ with weight $-w_i$ and to $S$ with weight $e$.
The normalized differentials are unramified, since the dual
coordinates transform under inertia by the inverse characters.
We denote the two multipliers $\lambda_p$ by $\ell(u)$ and
$\ell(u')$. We evaluate all wedge products on this pair, so
only these two values of $\ell$ are needed. Treating $t$ as
constant, we obtain
\[
 d\omega_Q=\sum_i
  (db_i^*+w_i b_i^*\ell/p)\wedge(da_i^*-w_i a_i^*\ell/p)
                +dS\wedge\ell/p .
\]
Each factor in parentheses is integral, as is the last term
since $dS-eS\ell/p$ takes values in $pR$ and
$\ell\wedge\ell=0$. At $p\nmid\disc f$
integrality is automatic. At $p\le n$ we apply the integral
variation condition to a fixed multiple of $v$ belonging
to $\OO_p$, possible since the degree is fixed. Since $d\omega_Q(u,u')\ll H^{-1+\delta}$ at
infinity, it vanishes, as claimed.

Let $E$ be the span of the short tangents in root coordinates,
extending scalars to the splitting field of $f$.
The $m-1$ forms are independent, so $\dim E\le m+1$.
In case of equality $E$ is their common kernel. For the
translation vector field $Z_0=(1,\ldots,1)$, we have
$\omega_Q(Z_0)=0$ identically and
$d\omega_Q(Z_0,\cdot)=\omega_{Q'}$ by translation of the roots.
As $Z_0\in E$, it follows that $\omega_{Q'}$ vanishes on $E$.
Thus $Q'$ belongs to the span of our list, by injectivity of
evaluation in degrees less than $n$. This holds over $\Q$
since the polynomials have rational coefficients. A space of
dimension $m-1$ closed under differentiation is necessarily
$\Q[X]_{\le m-2}$. By interpolation,
$\sum_i\alpha_i^j/f'(\alpha_i)$ is zero for $0\le j\le n-2$
and one for $j=n-1$. It follows that the vector fields
$Z_j=(\alpha_i^j)_i$, $0\le j\le m$, annihilate all the forms
identically. But $[Z_2,Z_m]=(m-2)Z_{m+1}$, so that
\[
           d\omega_{X^{m-2}}(Z_2,Z_m)=-(m-2).
\]
This excludes equality for $m\ge3$.

For $m=2$, equality would give a nonzero constant $Q=b$.
Here $G_f=A_4$, since the transitive subgroups of $S_4$
of order four or eight are imprimitive.
We show that the existence of such a $b$ contradicts the
size of the discriminant. Since
$v\OO_K\subseteq\OO_K^\vee$ and
$|\N v|\ll H^{-4+4\delta}$, we have $D_K\gg H^{4-4\delta}$.
Also $D_K|\N v|=b^4/[\OO_K:\Z[\alpha]]^2$ is an integer.
Thus at a ramified prime $p>4$ not dividing $b$ the power
basis spans $\OO_p$. Hence the distinct inertia orbits have
distinct reductions, and on each ramified factor the coefficient
of the uniformizer in $\alpha$ is a unit. Otherwise $\alpha$
could not generate the product of the truncated polynomial
rings modulo $p$. We may therefore write
$W_p\alpha\equiv U(\alpha)\bmod p$ with $\deg U\le3$ over $R/pR$.
Since $\tr(vW_p\alpha)\equiv0$, interpolation gives
$[X^3]U=0$, where $[X^3]$ denotes the coefficient of $X^3$. If inertia interchanges a pair of roots of mean $z$,
we have $U(z)=0$ and
$U'(z)=1$, by comparing the constant and linear terms
in the local uniformizer. Two such pairs are impossible, since a quadratic has
opposite derivatives at its two distinct roots.

The remaining possibility is a triple of mean $z$ and a
single root $w$. We put $L=z-w$ and write the triple as the
conjugates of $z+c t+d t^2$, $t^3=p$. Both $L$ and $c$ are
units, again by maximality. We have $U(z)=U(w)=0$ and
$U'(z)=1$, so $U=(X-z)(X-w)/L$ modulo $p$. Comparing the
coefficients of $t^2$ gives $Ld\equiv c^2\bmod p$. The quartic
invariant $I=a_2^2-3a_1a_3+12a_4$ is unchanged by translation.
Using
\[
 f(X+z)=(X+L)(X^3-3pcdX-p(c^3+pd^3))
\]
we get $I\equiv9pLc(Ld-c^2)\equiv0\bmod p^2$.
Since $G_f=A_4$, we have $\disc f>0$
and $I\ne0$ by $27\disc f=4I^3-J^2$, where
$J=72a_2a_4+9a_1a_2a_3-27a_3^2-27a_1^2a_4-2a_2^3$.
At each ramified prime $p>4$ the exponent in $D_K$ is two.
The factors at $2$ and $3$ are bounded in degree four.
Hence $D_K\ll b^2|I|\ll H^{2+2\delta}$, a contradiction.

We now have $\dim E\le m$. If there are at most $H^{m-\eta}$
short tangents, Proposition~\ref{countprop} suffices, since
we fixed the $Q$'s at cost $H^{O_n(\delta)}$ and may take
$\eps<\eta/2$. For the remaining polynomials, the
coefficient images of the short tangents span an $m$-plane $W$
with an integral basis of height $O(H^\eta)$ for $W\cap\Z^n$.
In fact these images are integral of height $O(H)$, so a
smaller rank is impossible, and counting in a reduced basis
gives $\hts(W)\ll H^\eta$. Here $\hts(W)$ denotes the covolume of $W\cap\Z^n$.
We fix such a basis at cost
$H^{O_n(\eta)}$.

We fix a nonzero $Q$ from our list. For $g\in W$, the equation
$\omega_Q(C_f^{-1}(g))=0$, multiplied by $-\disc f$, gives
\[
 \Phi_g(f):=\sum_i Q(\alpha_i)g(\alpha_i)
                 \disc\bigl(f/(X-\alpha_i)\bigr)=0,
\]
since $\disc f=f'(\alpha_i)^2\disc(f/(X-\alpha_i))$.
By symmetry $\Phi_g$ is a polynomial in the coefficients of
$f$. We show that some $\Phi_g$ does not vanish identically
on $f+W$.

Let $G=(g_1,\ldots,g_m)$ be our basis of $W$. The map
$x\mapsto[f(x):G(x)]$ on $\PP^1$ is base point free by
irreducibility and monicity. It is birational onto its image.
Indeed, if the degree of the map to the normalization were $e$,
its fibers on the simple zeros of $f$ would give a Galois
invariant partition into sets of size $e$. Since the image
spans $\PP^m$, it has degree at least two, so $e<n$.
Primitivity forces $e=1$.

We put $F=f+u\cdot G$ and consider the incidence variety
$F(z)=F'(z)=0$. For general $z$ the equations are independent
and $F''(z)\ne0$ for a general solution, by the Wronskians of
$g_1,g_2$ and of $f,g_1,g_2$, respectively. At the generic point
of the component dominating the $z$-line, $du$ ranges over the
hyperplane $du\cdot G(z)=0$, since the second equation determines
$dz$. Any other multiple root $w$ would give $du\cdot G(w)=0$
by differentiation over a finite extension in characteristic
zero. Thus $G(w)$ is proportional to $G(z)$, and $F(w)=F(z)=0$
gives $[f(w):G(w)]=[f(z):G(z)]$, contrary to birationality.

Taking $g$ from the basis with $Q(z)g(z)\ne0$, we now have
\[
 \Phi_g(F)=2Q(z)g(z)\disc\bigl(F/(X-z)\bigr)\ne0,
\]
since only the two terms at $z$ survive. This proves our claim.

By Taylor expansion on $f+W$, some derivative of $\Phi_g$ in
basis directions, possibly of order zero, vanishes at $f$ with
nonzero differential on $W$. There are boundedly many choices.
Adding this equation in Proposition~\ref{countprop} restricts
the old short tangents to a space of dimension at most $m-1$
in coefficient coordinates. Thus the remaining polynomials
number $O_\eps(H^{m-1+O_n(\eta)+\eps})$, as desired.
\end{proof}

\subsubsection{Imprimitive groups}\label{imprproof}

We next give an elementary estimate which determines the order
of magnitude of the imprimitive contribution in every degree.

\begin{proposition}\label{impcount}
Let $n$ be composite, and let $p$ be its least prime divisor.
The number of monic irreducible integer polynomials of degree
$n$ and height at most $H$ having imprimitive Galois group is
$\asymp_n H^{n/p}(\log H)^{p-1}$ for $n>4$ and
$\asymp H^2(\log H)^2$ for $n=4$.
\end{proposition}

\begin{proof}
Let $f$ be such a polynomial and $K=\Q(\alpha)$ the field
generated by a root. Since the stabilizer of a root is
properly contained in the stabilizer of a nontrivial block
containing it, $K$ has a proper subfield different from $\Q$.
We choose such a field $F$ minimal under inclusion. Writing
$k=[F:\Q]$ and $d=[K:F]$, we have $k,d\ge2$ and $kd=n$.
The minimal polynomial $g$ of $\alpha$ over $F$ is monic of
degree $d$ with coefficients in $\OO_F$, and $f=\N_{F/\Q}g$.
At least one coefficient of $g$ is irrational, and every
irrational element of $F$ generates $F$.

By multiplicativity of Mahler measure, we may bound the
coefficients of the $k$ conjugates of $g$ by powers of two
$X_1\ge\cdots\ge X_k\ge1$ with $Y=\prod_i X_i\ll H$.
We take equal bounds at conjugate complex embeddings and allow
all $O_n(1)$ orderings of the embeddings $\sigma_i$.
Let $N$ be the number of elements of $\OO_F$ in the box
$|\sigma_i x|\le X_i$. Thus there are at most $N^d$ choices
of $g$ for this field and box. We have $N\ll Y$, since after
rescaling to the unit box distinct points are separated by
at least $Y^{-1/k}$ by the norm inequality.

The key observation is that if the box contains many integers
of $F$, then a smaller box contains a generator of $F$.
We group the fields according to $M\le N<2M$, with $M$ a
power of two, and put $Z=Y/M$. We take $T_i=\min(X_i,L)$,
choosing $L\ge1$ so that
\[
       T_1\cdots T_{k-1}=\min(X_1\cdots X_{k-1},C Z)
\]
for a sufficiently large constant $C=C(k)$. This is possible
since $M\ll Y$. If the first term is the minimum, we take the
original box, which already contains an irrational coefficient.
Otherwise we divide it into $O_k(Y/\prod_i T_i)$ boxes of side
lengths $O(T_i)$, using two real coordinates at each complex
place. If in each small box all differences were rational, there
would be $O(T_k)$ points in each, since the differences would
be rational integers. This would give $N\ll_k M/C$, a
contradiction. Thus in either case we obtain a generator
$\beta\in\OO_F$ with $|\sigma_i\beta|\ll T_i$.

The translates $\beta+a$, for integers $0\le a\le T_k$, satisfy
the same bounds up to a constant and have distinct traces.
Thus each field gives $\gg T_k$ distinct minimal polynomials,
each of which determines the field up to isomorphism.
The coefficient of degree $k-j$ in each is $O(T_1\cdots T_j)$.
It follows that the number of fields in this range is
\[
 \ll\frac1{T_k}\prod_{j=1}^k(T_1\cdots T_j)
     =(T_1\cdots T_{k-1})^k\prod_{i=2}^{k-1}T_i^{1-i}
     \ll Z^k .
\]
The contribution of this range is thus $O(Y^k M^{d-k})$.
For $d>k$ the sum over $M\ll Y$ is $O(Y^d)$, so the
$O((\log H)^{k-1})$ boxes for each $Y$ give a total of
$O(H^d(\log H)^{k-1})$. For $d=k=2$ we lose one more logarithm.

For $d\le k$ and $k\ge3$, we retain the factor $1/T_2$
in the field count. Since $T_2\gg\min(X_2,Z^{1/(k-1)})$,
our bound becomes
\[
           O\bigl(Y^k M^{d-k}
                 (X_2^{-1}+(M/Y)^{1/(k-1)})\bigr).
\]
For the first term we sum over $X_1$ first, replacing $Y^k$
by $O(H^k)$. The sum over $X_2,\ldots,X_k$ converges by the
factor $X_2^{-1}$, leaving $O(H^k)$ if $d<k$ and
$O(H^k\log H)$ if $d=k$. For the second term the sum over
$M$ is $O(Y^{k-1/(k-1)})$ if $d<k$ and $O(Y^k)$ if $d=k$.
Thus we obtain $O(H^k)$ if $d<k$ and
$O(H^k(\log H)^{k-1})$ if $d=k$. This proves the upper bound
since $\max(k,d)\le n/p$, with equality only if $\min(k,d)=p$.

For the lower bound in degree four we use the count of
$D_4$-quartics of Chow and Dietmann~\cite[Theorem~1.7]{CD}.
Otherwise we take $k=p$ and fix a totally real field $F$ of
degree $p$ in which $2$ is inert. To obtain such a field, we
may change the nonleading coefficients of
$\prod_{i=1}^p(X-iB)$ by at most one to prescribe an irreducible
reduction modulo $2$. For large integral $B$ the roots remain real,
as is clear on rescaling $X$ by $B$.

We prescribe $g$ modulo $2$ to be the minimal polynomial
over $\F_{2^p}$ of a generator of $\F_{2^n}$ over $\F_2$.
The product of its $p$ conjugates is the minimal polynomial of
that generator over $\F_2$. Thus the norm of $g$ is irreducible
modulo $2$, and hence over $\Q$.
We take the first $p-1$ numbers $T_i$ independently among the
powers of two between $H^{1/(2p)}$ and $H^{1/p}$, and set
$T_p=aH/(T_1\cdots T_{p-1})$ for $a>0$ sufficiently small.
For each nonleading coefficient of $g$ we require its $i$th
conjugate to lie in $[T_i,2T_i)$. Every coefficient of the norm is $O_n(\prod_i T_i)=O_n(aH)$,
so its height is at most $H$. For each coefficient we have
$\gg H$ choices, since the box has volume $aH$, all its sides
tend to infinity and the prescribed lattice coset is fixed.
The boxes are disjoint, and a given norm has at most
$\binom nd$ possible monic factors $g$. The roots of the $p$ conjugates of $g$ give
a system of blocks. As there are $\gg_n(\log H)^{p-1}$
choices of the first $p-1$ intervals, the lower bound follows.
\end{proof}

\subsubsection{Completion of the proof of Theorem~\ref{strong}}\label{completeirr}

For $n=3$, we have $E_3^{\rm irr}(H)\asymp H(\log H)^3$ by
Wang and Xiao~\cite[Theorem~1.7]{WX}, since $A_3$ is the only
proper transitive subgroup of $S_3$. In even degree,
Proposition~\ref{evenprim} makes the primitive contribution
negligible, so Proposition~\ref{impcount} gives the asserted
orders of magnitude, including the extra logarithm for $n=4$.

For odd $n\ge5$, the argument of Section~\ref{odd} bounds the
primitive contribution by $O_{n,\eps}(H^{n/2-1/10+\eps})$.
The imprimitive contribution is zero for prime $n$ and is
$O_{n,\eps}(H^{n/3+\eps})$ otherwise by Proposition~\ref{impcount}.
Taking $\eps<1/10$ gives the first bound in Theorem~\ref{strong}
for these degrees as well.

For $n$ odd and sufficiently large, Theorem~\ref{main} with
$\eps=1/24$ bounds the primitive contribution by $O_n(H^{7n/24})$.
If $3\mid n$, this is $o(H^{n/3})$, giving the second line of
the trichotomy by Proposition~\ref{impcount}.

If $(n,6)=1$, the imprimitive contribution vanishes for $n$
prime and is $O_n(H^{n/5}(\log H)^4)$ otherwise, since the least
prime divisor $p$ is at least five and for $p>5$ we have
$H^{n/p}(\log H)^{p-1}=o(H^{n/5})$. The primitive groups other than
$A_n$ and $S_n$ contribute $O_n(H^{25/24})$. Hence
\[
 E_n^{\rm irr}(H)=N_n(A_n,H)+O_n(H^{n/5}(\log H)^4).
\]
The error is negligible by the lower bound
$N_n(A_n,H)\gg_n H^{(n+1)/4}$ of Theorem~\ref{altfamilies}.
Together with Theorem~\ref{main}(a), applied with $\eps/2$ to
absorb the implied constant as $H\to\infty$, this gives the
last line of Theorem~\ref{strong}.

\subsubsection{Square discriminants in odd degree}\label{squaremore}

For all sufficiently large odd $n$, Theorem~\ref{strong}
bounds the irreducible contribution to $N_n^\square(H)$ by
$O_{n,\eps}(H^{n/3+\eps})$. We show that the reducible
contribution is $O_{n,\eps}(H^{(n-1)/2+\eps})$ for every odd
$n\ge3$.

We first count monic integral polynomials of degree $\ell\ge2$ and height
at most $V\ge2$ whose discriminant lies in $D(\Q^\times)^2$,
for a fixed squarefree integer $D\ne0$. Since
$|D|\ll_\ell V^{2\ell-2}$, we may take $D$ as a common parameter in
Proposition~\ref{countprop}. At $q>\ell$ dividing $D$,
\eqref{adjust} with $G=D$ of weight $e$ forces $\lambda_q\equiv0\bmod q$,
since $dD=0$ and $\ord_qD=1$. Thus we may omit the generators of
$L(f)$ at these primes. The remaining ramified primes $q>\ell$
occur in $D_K$ to exponent at least two.
Hence the modified lattice has covolume $\gg_\ell 1/V$
by~\eqref{cov}, and~\eqref{min} is unchanged. As in
Lemma~\ref{basic}, we have $\ll_\ell\min(V^r,V^{\ell+1-r})$
short variations, giving $O_{\ell,\eps}(V^{\lceil\ell/2\rceil+\eps})$
polynomials uniformly in $D$.

We now write a reducible polynomial counted by $N_n^\square(H)$
as $gh$ with $g,h$ monic and $1\le j=\deg g\le(n-1)/2$.
Their dyadic height bounds $U,V\ge2$ satisfy $UV\ll_n H$ by Mahler's
inequality. Since $\disc(gh)=\disc g\,\disc h\,\Res(g,h)^2$,
fixing $g$ determines the square class of $\disc h$. Thus the
number of pairs in these ranges is
\[
 \ll_{n,\eps} U^j V^{\lceil(n-j)/2\rceil+\eps}
 \ll_{n,\eps} H^{(n-1)/2+\eps}.
\]
Summing dyadically and adjusting $\eps$ proves the assertion.

\section{Auxiliary equations for \texorpdfstring{$A_n$}{An}}\label{sec:auxiliary}

Let $\mathcal S$ be a nonempty set of monic integer polynomials
of degree $n$ and height at most $H$ with Galois group $A_n$.
For Theorem~\ref{main}(a) we must show that
$\chi=\log|\mathcal S|/(n\log H)\le1/4+o(1)$ as $H$ and then $n$
tend to infinity. By Proposition~\ref{countprop} it suffices to
bound the number of short variations at each $f\in\mathcal S$
and count the choices of any fixed auxiliary polynomials.

A single multiplier at a ramified prime governs all the poles
there. To exploit this fact, we shall estimate the covolume of
a lattice of variations in two ways. The first estimate uses the
poles of a variation $u\in K=\Q(\alpha)$, where $\alpha$ is
a root of $f$. The second uses the zeros they force in the integral polynomial
$C_f(u)$. On a cycle of length $q$ at $p>n$, we measure pole
orders in the uniformizer $\varpi$ with $\varpi^q=p$, as in
Section~\ref{lat}. For $-1\le j\le q-1$, the condition
$\ord_\varpi u\ge-j$ forces $C_f(u)$ modulo $p$ to vanish to
order at least $q-1-j$ at the reduced root (Proposition~\ref{caps}).

We prove these estimates in Sections~\ref{reduction}
and~\ref{sec:pricing}, respectively. In Section~\ref{cover},
we construct equations on pairs of reduced roots to relate
their poles. In Section~\ref{sec:local}, we use these relations
to decompose the lattice and apply the two estimates at the
same rank on each successive quotient.

\subsection{The contribution of the ramified primes}\label{reduction}

Partitioning $\mathcal S$ into at most $H^{cn}$ classes and keeping
a largest class costs at most $c$ in $\chi$. Thus a factor of $p$ costs
$[p]:=(\log p)/(n\log H)$. We can fix finitely many bounded quantities
up to $o(1)$ at cost $o(1)$ by partitioning into sufficiently slowly
shrinking intervals.

We fix $f\in\mathcal S$. Since $D_K=|\disc K|$ is a square,
$d_p=\tfrac12\ord_p D_K$ is integral. We have
$d_K:=\sum_{p>n}d_p[p]\le1+o(1)$ by
$D_K\le|\disc f|\ll_n H^{2n-2}$.
At $p>n$ we have $2d_p=\sum(q-1)$ over inertia cycles of lengths
$q$. We recall from Section~\ref{lat} that over the unramified ring
$R$ such a cycle consists of the conjugates of
\begin{equation}\label{cycle}
 \gamma=z+\sum_{j=1}^{q-1}c_j\varpi^j,\qquad\varpi^q=p ,
\end{equation}
with $z,c_j\in R$. The average $z$ of these conjugates is the
{\it mean} of the cycle and its residue the {\it reduced mean}.
We call a $2$-cycle a {\it doublet}. A cycle is
{\it active} if some $c_j$ is a unit. By the definition of $W_p$,
$p$ is active precisely when some cycle is active.

We will often wish to ignore a ramified prime $p>n$. To do so,
we sort the short variations at $f$ into at most $p$ classes
according to the multiplier $\lambda_p$ modulo $p$ in~\eqref{adjust}.
The difference of two variations in the same class is integral
at $p$. Thus, at the cost of a factor of $p$ in our count, we may
assume that all variations are integral at $p$. We then say
that we have {\it omitted} $p$. When omitting several primes,
we first sort by all the multipliers and then subtract one
representative of each class. Thus we need only double the
bound on the lengths once.

We fix a large integer $M$ and omit the bounded primes and the
primes with $d_p>M$. The total cost is
$\tau=\sum_{\rm omitted}[p]\le d_K/M+o(1)$. We fix $\tau$ and
$D=\sum d_p[p]$ over the remaining ramified primes up to $o(1)$.

If $D\to0$, we omit the remaining primes at cost at most $D$.
For $0\ne u\in\OO_K$ we have
$1\le|\N_{K/\Q}u|\le (\prod_i B_i)\|u\|^n\ll_n H\|u\|^n$.
Packing at separation $\gg_n H^{-1/n}$ gives $O_n(H)$ integral
variations of bounded length. Thus $\chi\le\tau+1/n+o(1)$
by Proposition~\ref{countprop}.

Passing to a subsequence, suppose now that $D$ tends to a positive
limit. We put $[p]'=[p]/D$, $\chi_0=(\chi-\tau)/D$ and $\delta=1/D-1$.
Since $D(1+\delta)=1$, the bound
\begin{equation}\label{target}
                    \chi_0-\delta/4\le1/4+o(1)
\end{equation}
will give $\chi\le1/4+1/M+o(1)$. We let $M$ tend to infinity last.

We give each remaining cycle weight $(q-1)[p]'/2$, of total one.
Further omissions of total $\sum[p]'=o(1)$ change this total by
$o(1)$ since $d_p\le M$. In particular, we can omit the primes
where a single polynomial $G\in\Z[X]$ of sufficiently small
degree and height vanishes at a reduced mean. At each such prime $p\mid\N_{K/\Q}G(\alpha)$, and by Mahler's
inequality
\begin{equation}\label{normbound}
 \log|\N_{K/\Q}G(\alpha)|\le(b+nc)\log H+O_{n,b}(1)
 \quad(G\in\Z[X],\ G(\alpha)\ne0,\ \deg G=b,\ |G|_\infty\le H^c).
\end{equation}
Thus the primes in question have $\sum[p]\le b/n+c+o(1)$.
We may omit them all for $G\ne0$, $b=o(n)$ and $c=o(1)$,
since then $b<n$.

\subsubsection{Sublattices of the field of a root}\label{sss:field}

Let $\lambda_i(J)$ be the successive minima of a full lattice
$J\subset K$ in the ordinary Euclidean norm on the embeddings,
without the factors $B_i$. We put
\[
 \mu_J(t)=-\log_H\lambda_i(J)\quad((i-1)/n<t\le i/n),\qquad
 F_J(w)=\int_0^w\mu_J(t)\,dt .
\]
Thus $F_J$ is concave. Since the minima repeat $N$ times in
$J^N$, Minkowski's theorem gives
$-(\log\covol L)/(nN\log H)\le F_J(w)+o(1)$ for every
sublattice $L\subset J^N$ of rank $wnN$, with equality up
to $o(1)$ for the lattice generated by vectors realizing the first
$wnN$ minima. Here $N$ is fixed as $H$ grows.

\begin{lemma}\label{spread}
If $J$ is stable under $\Z[\alpha]$, then
$\sup\mu_J-\inf\mu_J\le1+o(1)$. If also
$\OO_K\subseteq J\subseteq\OO_K^\vee$, then
$\sup\mu_J\in[0,1]+o(1)$.
\end{lemma}
\begin{proof}
For a shortest nonzero $v\in J$ the products $v\beta_i$ with the
elements of Section~\ref{lat} are independent in $J$ and have
length $\ll_n H\|v\|_2$. In the second case $1\in J$ and some
$\tr(v\beta_i)$ is a nonzero integer, so
$H^{-1}\ll_n\|v\|_2\ll_n1$.
\end{proof}

We next allow a change of coordinates to specify the poles.
Let $J\subset K^N$ be a full $\OO_K$-lattice and $F/\Q$ a finite
Galois extension containing $K$. Suppose $T\in{\rm GL}_N(F)$
takes $J$ into $\bigoplus_j\mathfrak a_j$ for fractional ideals
of $F$ with $-\log\N\mathfrak a_j\le \Lambda[F:\Q]\log H$.
At each infinite place $v$ suppose $T$ has operator norm at most
$C_v\ge1$, with $\sum_{v\mid\infty}[F_v:\R]\log C_v=o([F:\Q]\log H)$.

\begin{lemma}\label{sc:main}
For every $\Z$-sublattice $L\subset J$ of rank $r=wnN$,
\[
               -\frac{\log\covol L}{nN\log H}
                           \le \Lambda w-d_Kw^2+o(1).
\]
\end{lemma}
\begin{proof}
We apply the $n$ embeddings of $K$ in any order to a basis of $L$,
giving $N$ rows per embedding. The columns are independent since
$K\otimes_\Q F=F^n$. We then apply the corresponding conjugates of $T$
and choose a nonzero minor by taking independent rows greedily,
$a_i$ from embedding $i$. Thus its rows in each prefix span
that prefix.

At $p>n$ we use local bases of $J$ over $R[\varpi]$ on each
cycle. In expanding the minor in these bases the entries in
row $j$ of each change belong to the corresponding conjugate
of $\mathfrak a_j$. In addition, each nonzero local minor gains
valuation $\ge\sum_i a_i h_i/q_i$, where $v(p)=1$ and $h_i$
counts the predecessors of $i$ on its cycle of length $q_i$.
The selected rows in every prefix still span that
prefix, since its rank and the number selected are unchanged. Corresponding rows on a cycle evaluate
a polynomial row over $R$ at conjugates of $\varpi$. We divide this polynomial row
by the monic polynomial on the $h_i$ preceding conjugates.
The remainder at the current conjugate is a linear combination
of preceding rows by interpolation. We subtract this remainder, working
backwards, to gain $h_i$ factors of valuation $1/q_i$.
The interpolation coefficients need not be integral, since the
quotient in the monic division is integral.

We average the product formula over conjugates of this one minor.
By double transitivity two specified embeddings lie in a given
$q$-cycle with probability $q(q-1)/(n(n-1))$, whence
$\mathbb E(h_i/q_i)=2d_p(i-1)/(n(n-1))$. The ideals cost
at most $r\Lambda\log H$ in all, using only these bounds at $p\le n$.
At infinity the original wedge has norm $\covol L$ and each
row costs at most $\log C_v$ at the corresponding place. Thus
\[
 -\frac{\log\covol L}{nN\log H}\le \Lambda w-
 \frac{2d_K}{n(n-1)N}\sum_i(i-1)a_i+o(1).
\]
Since $a_i\le N$ and $\sum a_i=r$, filling the earliest blocks
first gives $\sum(i-1)a_i\ge r(r/N-1)/2$, as required.
\end{proof}

\subsection{Equations on pairs of residues}\label{cover}

To compare the polar parts at two doublets we shall test their
reduced means against short polynomials. More generally, we list
at each retained prime $O_M(1)$ pairs $(z,w)$ of roots of $f$
in $\overline{\F}_p$, including conjugates and transposes.
Constants below may depend on this bound. By the norm of a
polynomial we mean the maximum absolute value of its coefficients.
For $0<\eps<1/10$, we put $m_0=\lfloor\eps n\rfloor$ and denote
by $U$ the rational span of the integral polynomials $\auxp$ of total
degree $<m_0$ and norm $\le H^\eps$ satisfying
\begin{equation}\label{cv:testeq}
                     \auxp(z,w)=0\pmod p
                 \qquad\text{at every listed pair.}
\end{equation}
A pair {\it passes} if some integral $\aux\in U$ is nonzero there
modulo $p$, and {\it fails} otherwise. Although the generators
$\auxp$ all vanish at the pair, an integral polynomial in their
rational span need not, since the denominators may be divisible
by $p$. In Section~\ref{sss:ranks}, we shall use the vanishing
of the $\auxp$ to obtain maps between subspaces, and then use
$\aux$ by linearity to compare dimensions.

A {\it mark} at a residue is a primitive integral univariate
polynomial vanishing there. The cost of marking a set of residues
is the cost in $\chi$ of fixing the polynomials used. We write
$h$ for the absolute logarithmic projective height, taking
$h(x)=h(1:x)$ for an algebraic number and using the coefficient
vector for a polynomial. An equation $P=0$ is {\it bounded} if
its degree is bounded and $h(P)\ll(\log H)/n+O_n(1)$,
with bounds allowed to depend on the fixed parameters.
We use primitive integral representatives.

\begin{proposition}\label{cv:test}
Given $\omega>0$, for $n$ and then $H$ sufficiently large, we
may omit primes of total $\sum[p]\le\omega$ so that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,topsep=3pt,itemsep=3pt]
\item one integral $\aux\in U$ of maximal $Y$-degree in $U$ and
norm $O_n(H^\eps)$ is nonzero at every passing pair on reduction, and
\item outside a symmetric bounded equation both coordinates of
every failing pair can be marked at total cost at most $\omega$.
\end{enumerate}
\end{proposition}
\begin{proof}
We homogenize in a third variable $Z$ and write $P_j$ for the rational
ternary forms of degree $j$, and call integral forms satisfying
\eqref{cv:testeq} at $[z:w:1]$ solutions. A Frobenius orbit of
length $a$ imposes at most $a$ conditions modulo $p$. Since
$\sum[p]\le D$, the solution lattice in each degree has log
index $O_M(n\log H)$. By Minkowski's theorem the solutions of
norm $\le H^t$ span a space of codimension $O_M(n/t)$ in the
degrees used below. Thus $U\ne0$ by taking $j=m_0-1$, $t=\eps$.

The lattice of all integral points of $U$ has a reduced basis
of norm $O_n(H^\eps)$ since the $\auxp$ span $U$. We combine this basis
with independent uniform coefficients in $\{0,\ldots,n-1\}$.
As $p>n$, the probability of vanishing at a passing pair is
$\le1/n$, as is that of missing maximal $Y$-degree. Even conditioning
on maximal degree, the expected omitted weight is $O_M(1/n)$,
proving (a).

For (b) we lift the failures, apart from a common curve,
to finitely many points in characteristic zero. We put
$k=2\lfloor m_0/16\rfloor$ and fix $0<\eta<\eps/2$. The primitive
gcd $G$ of the degree-$k$ solutions of norm $\le H^\eta$ is
bounded. Counting multiples gives
\begin{equation}\label{cv:gcd}
 k\deg G/2\le\dim P_k-\dim P_{k-\deg G}\ll n/\eta,
\end{equation}
and the shortest solution has log norm $\ll_\eps(\log H)/n$
by Minkowski. Log heights add under multiplication up to $O_n(1)$
by Gauss's lemma and compactness at infinity.

Let $V\subset P_k$ be spanned by the solutions of norm $\le H^{\eps/2}$
and the quotients by $G$ of those of norm $\le H^\eta$, multiplied
by all monomials restoring degree $k$. Thus $V$ has gcd one and
$G P_{m_0-1-k-\deg G}V\subset U$. Indeed, multiplying a restored
quotient by $G$ gives a monomial multiple of a solution of norm
at most $H^\eta$. For the other generators the product has norm
$\ll_n H^{\eps/2+O_{M,\eps}(1/n)}<H^\eps$ for $n$ and then $H$
sufficiently large. We set $I_j=P_{j-k}V$ for $j\ge k$.
We claim that $I_{4k}$ has codimension $O_\eps(n)$ and a basis
over $\Q$ of integral forms of total log norm $O_\eps(n\log H)$.
The degree-$k$ solutions attaining the minima up to $H^{\eps/2}$
have this total log norm and miss $O_\eps(n)$ dimensions.
We multiply them by the $28$ monomials of degree six in
$X^{k/2},Y^{k/2},Z^{k/2}$. Every monomial of degree $4k$ has
one as a divisor, by rounding down its exponents to multiples
of $k/2$. Thus only $O_\eps(n)$ more monomial multiples of
generators of $V$ are needed to complete a basis.

We choose two combinations of the restored quotients and a line
$L=0$, with integral coefficients bounded in terms of $n$, such that the two
forms have no common zero on the line. We choose the second
form to avoid the factors of the first, and the line to miss
their finite intersection. We omit primes dividing their binary resultant on
the line, at cost $O(\eta)+o(1)$ since its log size is
$\le2k\eta\log H+O_n(1)$.

We show that each failing pair off $G=0$ lifts to the common
zero set $\Sigma$ of $V$, and that
\begin{equation}\label{cv:lift}
 |\Sigma|\ll_\eps n,\qquad
 \sum_{P\in\Sigma}h(P)\ll_\eps\log H+O_n(1).
\end{equation}
We put $C_j=P_j/I_j$. For $j\ge3k$, multiplication by $L$
identifies $C_j$ with $C_{j+1}$. Indeed, on the line $L=0$
the two chosen forms generate all binary forms of degree
$\ge2k-1$, even modulo every retained prime. Modulo just the
two forms, multiplication by $L$ is therefore surjective for
$j\ge2k$ and both spaces have dimension $k^2$ by counting
multiples. For $j\ge3k$ it thus identifies the multiples of $V$
as well. At each retained prime, Nakayama's lemma gives
surjectivity, hence invertibility, on the lattices of images of
integral forms.

The same argument over $\overline{\Q}$ works for every line
$T=0$ missing $\Sigma$, since two members of $V$ are then
coprime on that line for a general choice. Conversely, if
$T(P)=0$ for $P\in\Sigma$, evaluation at $P$ gives singularity
at every step. Multiplying the $k$ successive determinants gives
\begin{equation}\label{cv:bez}
 \det(T^k:C_{3k}\to C_{4k})
       ={\rm const.}\prod_{P\in\Sigma} T(P)^{m_P},\qquad m_P\ge k.
\end{equation}
In local lattice bases and primitive local coordinates the
constant is a unit, by taking $T=L$. At a failing pair off $G=0$,
every integral form in $I_{4k}$ vanishes modulo $p$. In fact,
multiplying it by $G$ and a suitable power of the homogenizing
variable gives an integral member of $U$, whatever denominators
occur in its expression in terms of the generators. Evaluation
at the pair thus gives a nonzero functional on the degree-$4k$
quotient lattice modulo $p$. Every line through the pair gives
singularity over $\overline{\F}_p$, so some $P$ reduces to the pair.

Finally, the degree $k\dim C_{4k}\ll_\eps kn$ of this determinant gives the first bound
in~\eqref{cv:lift}. Up to scalar, we obtain the determinant by appending to our basis of $I_{4k}$
a monomial basis modulo $I_{3k}$ multiplied by $T^k$.
Its height is thus $\ll_\eps n\log H+O_n(1)$, giving the
second bound by additivity up to $O_n(1)$ and $k\gg_\eps n$.

For any collection of degree-$j$ monomials the lattice of integral
combinations vanishing on a Galois-stable set of points has log
covolume at most
\begin{equation}\label{cv:pl}
                           j\sum_P h(P)+O_n(1).
\end{equation}
The wedge of a maximal set of independent evaluation rows has this
height bound by minors. Their span is rational by Galois stability,
and the length of its primitive integral wedge is the kernel
covolume. We choose $j\ll_\eps\sqrt n$ with $\dim P_j\ge2|\Sigma|+n$.
The kernel for $\Sigma$ has rank at least $n$, so~\eqref{cv:lift},
\eqref{cv:pl} and Minkowski give a primitive form $R_*$ through
$\Sigma$ of height $\ll_\eps(\log H)/\sqrt n+O_n(1)$.
We fix $R_*$ at cost $o(1)$ by its degree and height.
We omit zeros of the univariate factors of the dehomogenization of $GR_*$
by~\eqref{normbound} applied to their product.
We assign each affine lift off the univariate factors to an irreducible
factor $C$ of $R_*$ over $\Q$ through it, breaking ties in a fixed order.
Each assigned set is Galois-stable. We write $b=\deg C$,
$N_C$ for the number assigned to $C$ and $a_C\log H$ for their
total height. By~\eqref{cv:lift},
\begin{equation}\label{cv:budget}
         \sum_C(N_C+b^2)\ll_\eps n,\qquad \sum_C a_C\ll_\eps1 .
\end{equation}

If $N_C>\eta bn$, then $b$ is bounded and at least half the
assigned points have height $O_{\eps,\eta}((\log H)/n)$.
By Galois symmetry each geometric component receives unboundedly
many such points. They therefore determine $C$ by B\'ezout,
giving $h(C)\ll_{\eps,\eta}(\log H)/n+O_n(1)$ by evaluation
minors. These boundedly many factors, $G$ and their transposes
give the bounded exception.

Otherwise we take $j=b+\lceil 2N_C/b\rceil$. The degree-$j$ monomials
not divisible by the leading monomial of $C$ number
$\dim P_j-\dim P_{j-b}\asymp N_C+b^2$, at least $2N_C$.
By~\eqref{cv:pl} and Minkowski they give a form through the
assigned points of height $\ll(a_C/b)\log H+O_n(1)$, prime to
$C$ by its support. The primitive parts of its two resultants
with $C$ mark both coordinates, since they vanish at the lifts before
reduction. Since $C$ is fixed, it suffices to specify the
$O(N_C+b^2)$ coefficients of the auxiliary form. Grouping the
heights dyadically, we see that the total cost is
\[
 \ll\sum_{N_C\le\eta bn}\left(\frac{N_C}{bn}+\frac bn\right)a_C+o(1)
 \ll_\eps\eta+o(1)
\]
by~\eqref{cv:budget}. Taking $\eta$
sufficiently small proves (b).
\end{proof}

For Section~\ref{frames}, we need the proposition with $(z,w)$ replaced
by all $(z,t)$ satisfying $F_0(w,t)=0$ for a bounded equation
$F_0$ without univariate factors. We omit zeros of its leading
coefficient at $w$. The list including conjugates and transposes
grows by a bounded factor. Since $t$ need not be a root of $f$,
we exclude a univariate factor $P$ in $t$ of degree $b=O(\sqrt n)$
and height $o(\log H)$ by applying~\eqref{normbound} to
$\Res_Y(F_0(X,Y),P(Y))$ at $w$. This nonzero resultant has
degree $O(b)$ and log size $O(h(P)+b(\log H)/n)+O_n(1)$.
Likewise eliminating $t$ from the bounded exception and $F_0(w,t)=0$
gives a bounded equation in $z,w$, nonzero since $F_0$ has no
constant branches. We omit primes dividing its content, take the
primitive part and include its transpose.

\subsection{The contribution of the auxiliary equations}\label{sec:pricing}

We seek a partner for each active doublet to compare their poles.
Section~\ref{sec:long} handles coincident reduced means directly.
Thus at each retained prime we {\it list} the active doublets whose
reduced mean differs from that of every other nontrivial cycle.
With two or more listed doublets we take all ordered pairs of distinct
listed means on reduction. A lone listed doublet is paired in both
orders with each unlisted doublet or, in their absence, each longer
even cycle. A partner exists since a permutation in $A_n$ has an
even number of even cycles.

We do not know in advance which exceptional equations will arise
in Proposition~\ref{cv:test}(b). We first choose a bounded
equation $F=0$ accounting for nearly all the weight that can
lie on such equations. We temporarily give each pair weight
$[p]'$, of total $O_M(1)$. For each positive integer $A$ we maximize
the weight on a nonzero integral equation with symmetric zero set,
degree $\le A$ and norm $\le H^{A/n}$. We fix the first $n$ maxima
to within $1/n$ at negligible cost for fixed $n$. A diagonal
subsequence gives a common limit throughout the family for each
fixed $A$.

We choose $A$ with limiting maximum within a prescribed tolerance
of the supremum of these limits. We omit prime divisors of the
content of a maximizing equation at cost $\le A/n^2$, and fix its
primitive squarefree part at cost $o(1)$. We drop the diagonal and,
by~\eqref{normbound}, all univariate factors. We denote the result by $F$,
possibly $1$. Off $F$, any bounded number of bounded equations
now accounts for at most the tolerance in limiting weight.
Otherwise multiplying the maximizing equation by them and their
transposes would contradict the choice of $A$ on increasing the
bounds. Discarding the corresponding primes loses at most $M$
times this weight in normalized discriminant.

We specify the order of the choices, since the bounds for
the equations above may depend on the tolerance. Let $\zeta_0$
denote that tolerance. In Section~\ref{exterior}, we shall use
$\ell$ copies of an exterior power of a space of dimension $m_1+1$. We make the choices from left to right in
\[
 M\ \longrightarrow\ \zeta_0\ \longrightarrow\ A\
 \longrightarrow\ \ell\ \longrightarrow\ m_1/n\
 \longrightarrow\ \eps\ \longrightarrow\ \omega\
 \longrightarrow\ n\ \longrightarrow\ H .
\]
Here $A$ is chosen from the limiting maxima just described.
We take $M$ and $\ell$ large, $\zeta_0$ small, and the limiting
ratio $m_1/n$ small in terms of the preceding choices. We then
take the degree and height parameter $\eps$ of Section~\ref{cover}
small in terms of this ratio, and the error $\omega$ of
Proposition~\ref{cv:test} smaller still. In Section~\ref{frames},
we choose $\eta$ before $\ell$ and use $b$ in place of $m_1$.
We let $H$ tend to infinity first, then $n$, and relax the other
choices in reverse order. We state the identities between weights
in the limit, suppressing errors tending to zero. In omitting
further primes we keep the original space $U$ and the results
of all tests at the other primes.

By~\eqref{normbound}, we omit zeros of leading coefficients and
discriminants in either variable of $F$, resultants of distinct
factors and $F(X,X)$. Each pair on $F$ thus lies on a unique
factor with both partial derivatives units. We join listed doublets
whose reduced means lie on $F$. Distinct endpoints of two successive
edges satisfy $\Res_T(F(X,T),F(T,Y))=0$, a bounded equation,
nonzero since $F$ has no constant branches. We may discard the
primes where these endpoints lie off $F$. The listed doublets
therefore fall into classes with every two distinct members joined.

We return to the cycle weights $(q-1)[p]'/2$. Let $s_0$ be the weight
of listed doublets where the whole list is one class of size at
least two, and $s_1$ that of lone listed doublets having a partner
on $F$. We put $s=s_0+s_1$. We divide each such doublet's weight equally
among its outgoing pairs on $F$, recording the factor for each.

We test all pairs across classes and those from lone listed doublets
having no partner on $F$ by a single application of
Proposition~\ref{cv:test}, including transposes and conjugates.
Let $h$ be the weight of listed doublets incident to a failing pair,
and $g$ that of the other listed doublets in the test, each of
which has a passing partner. By (b) we can fix marks at both ends
of every failure at negligible cost since the bounded exception is
negligible off $F$. We call these {\it free marks}.

Let $\lambda$ be the weight of longer cycles and unlisted doublets,
and $\beta$ that of unlisted doublets alone. The following
table summarizes the partition.
\[
\begin{array}{cl}
\toprule
\text{Weight}&\text{Cycles of inertia}\\
\midrule
\lambda & \text{Cycles of length at least three and unlisted doublets}\\
s & \text{Listed doublets paired on } F \text{ in the classes counted by }s_0,s_1\\
h & \text{Remaining listed doublets incident to a failing pair}\\
g & \text{All other listed doublets}\\
\bottomrule
\end{array}
\]
In particular, we have
\[
 \lambda+s+h+g=1,\qquad 3s_1\le\lambda+2\beta,\qquad s_1\le1/2 .
\]
At most $\beta$ of $s_1$ has an unlisted doublet as partner,
and the remaining partners weigh at least three times as much as
the corresponding doublets.

As in Section~\ref{count}, a fixed mark determines $dz$ modulo
$p$ given $\lambda_p$. At a zero of multiplicity $b$ we apply
\eqref{adjust} with weight $e$ to the $(b-1)$st derivative,
omitting bounded primes. On $F$ we use the same weight for $F(z,w)$,
since inertia fixes the means and their variations.

We next decide how much to pay for further
marks. Fixing a mark gives an additional condition on the
variations. If we elect to leave it unfixed, we can still make
use of the fact that its coefficients would have been expensive
to specify.
We quantify this observation in Lemma~\ref{lem:priced} below. We fix $c_3,c_2>0$.
Each cycle of length $q\ge3$ is an {\it item} of price $(q-1)c_3/2$.
We may also take the $k\ge1$ doublets at $p$ counted in $s$ as
one item of price $kc_2/2$. An item has weight $[p]$ and is
marked by a polynomial vanishing at any one of its reduced means.
For $k>1$, every two of these means are joined on $F$. Once
$\lambda_p$ is given, a mark at one end determines $dz$ modulo
$p$, and hence $dw$ modulo $p$ at the other end, since both
partials are units (see~\eqref{ex:means} below). Thus one
mark suffices for the entire class.

As long as possible we choose a primitive polynomial of degree
$t n<n$ and norm $H^\gamma\le H^6$ marking remaining items of total
weighted price exceeding $(t+1/n)\gamma+n^{-2}$. We remove those
items and repeat. This takes $O_M(n^2)$ steps
since the total weighted price is bounded. Each choice costs
at most $(t+1/n)\gamma+o(1)$ in $\chi$ by counting the $tn+1$
coefficients in dyadic ranges. Here $H$ tends to infinity
first, so the total rounding error is negligible.

We write $\lambda=l+m$, $s=u+v$, where $m-\beta$ and $v$ are the
normalized cycle weights removed among longer cycles and listed
doublets respectively. Thus $m$ includes the unlisted doublets,
which need no marks. We put $v=0$ when doublets are not priced.

For each $f$ we choose the marks once for each of the finitely many
price choices. We partition at negligible cost by all weights used
below, including shares by branch and orientation.
Their number is bounded for fixed parameters. We fix $F$ and the free marks
in both counts. The two counts use different orders of
projection, called grade order and lexicographic order, which
we define in Section~\ref{exterior}. In grade order we partition
further according to the marking polynomials and apply
Proposition~\ref{countprop} to a largest class, with these
polynomials as common parameters. To bound the original count
we multiply by the number of classes. After division by $D$
this costs at most $c_3(m-\beta)+c_2v+o(1)$ in $\chi_0$.
In lexicographic order we leave the polynomials free and use
the same marks only to specify the remaining items
satisfying~\eqref{eq:pricedmarks}. Thus both estimates bound
the size of the same family.

\subsubsection{A determinant estimate for polynomials}\label{sss:priced}

To bound the product of the first $a$ norms of $n$ independent
polynomials, we divide the first $a$ polynomials by their gcd.
This may lose the conditions at the items it marks. But the
longer the gcd retains a mark as $a$ increases, the more it
contributes to the product by~\eqref{eq:pricedmarks}.

For $0\le r<1$, we put $X=1/(1-r)$ and take $y_0$ to be
the unique solution of $y_0 e^{y_0-1}=X$ with $y_0\ge1$. For
$k\ge0$ and $c>0$, we define
\begin{equation}\label{eq:priced}
P_{k,c}(r)=\frac1X\min_{y_0\le y\le X}
 \left\{k(X-y)+cy\left(y-1-\log\frac Xy\right)\right\},
 \qquad P_{k,c}(1)=k .
\end{equation}

\begin{lemma}\label{lem:priced}
Let $g_1,\ldots,g_n$ be independent integral polynomials of
degree $<n$, of norms $\ll_n H^{\sigma_i}$ with
$0\le\sigma_1\le\cdots\le\sigma_n\le5+o(1)$. We divide the items
into fixed classes of prices $c_j>0$ and weights $W_j=\sum[p]$,
counting repetitions. At each item of class $j$, we require
all the $g_i$ to vanish at specified reduced means with
multiplicities summing to $k_j$. When means coincide at the
same prime, we add their multiplicities. Suppose the number of items and their total
multiplicity at each prime are bounded. Suppose also that every
primitive integral polynomial of degree $tn<n$ and norm
$H^\gamma\le H^6$ satisfies
\begin{equation}\label{eq:pricedmarks}
\sum_j c_j W'_j\le(t+1/n)\gamma+n^{-2},
\end{equation}
where $W'_j$ is the weight of items it marks in class $j$.
Let $\sigma(u)=\sigma_i$ for $(i-1)/n<u\le i/n$.
Uniformly for $0\le r\le1$, we have
\begin{equation}\label{eq:pricedbound}
           \Psi(r):=\int_0^r\sigma(u)\,du
                     \ \ge\ \sum_j W_j P_{k_j,c_j}(r)-o(1).
\end{equation}
\end{lemma}

\begin{proof}
We discard classes with $k_j=0$. The coefficient determinant gives
$\Psi(1)\ge\sum_j k_jW_j-o(1)$, since interpolation after
unramified splitting makes all conditions at each prime independent
for large $n$. This also bounds the total weighted price.

We fix $X>1$ and take $y_0$ as in~\eqref{eq:priced}.
For $y_0\le z\le X$, we put
$a=\lceil n(1-1/z)\rceil$. We homogenize to degree $n-1$ and let
$G(z)$ be the primitive gcd of the first $a$ forms, of degree
$tn$ and norm $H^{\gamma(z)}$. The quotients have degree
$d=n-1-tn\ge a-1$ by independence and norms
$\ll_n H^{\sigma_i-\gamma(z)}$. In particular $tn\le n/z$
and $\gamma(z)\le\sigma_1+o(1)$.

We use the quotients to construct a basis in degree $d+q$, where
$q=d+1-a$. After a bounded unimodular substitution we may assume that
the first quotient $F$ has degree $d$ on dehomogenizing. In
$\Q[X]/(F)$ the others span an $(a-1)$-space generating the unit
ideal, so adjoining their successive multiples by $X$ increases
the span until full. We keep the original $a$ forms and adjoin
$q$ further multiples of the other forms with exponents $\le q$
completing a basis modulo $F$, together with $XF,\ldots,X^qF$.
Rehomogenizing gives $a+2q=d+q+1$ independent forms.

As $z$ increases, $G(z)$ decreases under divisibility and is
left-continuous by our choice of the ceiling in $a$. Thus for
each item there is a last $y\in[y_0,X]$ at which $G(y)$ marks it,
with $y=y_0$ by convention if there is none. For $z>y$ division
by the gcd preserves all the required
multiplicities, so the determinant gains $k_j$ in valuation by
interpolation on the projective line since $d+q\ge a-1$ tends
to infinity. The $q$ extra multiples of $F$ have exponents at
most $\sigma_1-\gamma(z)+o(1)$, the other $q$ at most
$\sigma_a-\gamma(z)+o(1)$. Thus
\[
 \Psi(a/n)+(1-a/n-t)(\sigma_1+\sigma_a)
 \ge\sum_j k_j\sum_{y<z}[p]+(2-a/n-2t)\gamma(z)-o(1),
\]
with inner sums over items in class $j$. We add
$t(\sigma_1+\sigma_a)\ge2t\gamma(z)-o(1)$ to eliminate $t$.
Writing $m(z)=\Psi(1-1/z)$, we have $m'(z)=\sigma_a/z^2$
almost everywhere, giving
\begin{equation}\label{eq:pricedode}
 (zm(z))'+\sigma_1/z
 \ge\sum_j k_j\sum_{y<z}[p]+(1+1/z)\gamma(z)-o(1).
\end{equation}

Conversely, for almost every $y_0<z<X$,
\begin{equation}\label{eq:pricedrop}
 \gamma(z)\ge\sum_j c_j\sum_{y>z} y[p]-o(1).
\end{equation}
We factor $G(z)$ into the successive gcd quotients and $G(X)$.
An item lost at a jump $y$ is marked by the corresponding
quotient, since the new gcd is nonzero at all its means.
We include the items still marked at $X$ with the factor $G(X)$.
In either case the factor has degree $\le n/y$ and norm
$\ll_n H^{\gamma(z)}\le H^6$. Applying~\eqref{eq:pricedmarks}
in the original affine coordinate, we obtain a lower bound for
its log norm to base $H$ by multiplying the corresponding weighted
price less $n^{-2}$ by $y/(1+y/n)$. Replacing this multiplier
by $y$ and summing over at most $n$ factors costs $O_X(1/n)$
since the total weighted price is bounded. Log heights add with
error $O_n(1)$, proving~\eqref{eq:pricedrop}.

We integrate~\eqref{eq:pricedode} from $y_0$ to $X$. The initial value
$y_0 m(y_0)\ge(y_0-1)\sigma_1=\sigma_1\log(X/y_0)$ absorbs the integral
of $\sigma_1/z$. Each item contributes through the gcd up to $y$
and through the determinant thereafter, giving
\begin{equation}\label{eq:pricedint}
 X m(X)\ge\sum_j\sum_{\text{items in }j}
[p]\left\{k_j(X-y)+c_jy\left(y-y_0+\log\frac y{y_0}\right)\right\}-o(1).
\end{equation}
Using $y_0-1=\log(X/y_0)$ and minimizing each term gives the bound
at $r=1-1/X$. This suffices by rounding $r$ up on arbitrarily fine
fixed meshes including $1$, since $\Psi$ is $(5+o(1))$-Lipschitz
and $P_{k,c}$ is nondecreasing by the table below.
\end{proof}

For Section~\ref{finish} we record linear lower bounds.
By~\eqref{eq:priced}, $P_{k,c}$ is homogeneous in $(k,c)$ and
concave in $k$ with slopes in $[0,1]$. We put $K_0=k/c$.
The derivative in $y$ of the expression in braces is
$c(2y-\log(X/y)-K_0)$, giving
\[
\begin{array}{ccll}
\toprule
\text{minimizer}&\text{range}&P_{k,c}(r)&\text{tangent at }r\text{ evaluated at }1-x\\
\midrule
y_0 & y_0\ge K_0-1 & k(1-y_0/X)& k\big(1-(e^{1-y_0}+y_0^2x)/(y_0+1)\big)\\
 X & X\le K_0/2 &c(X-1)&c(2X-1-X^2x)\\
 y & K_0/2\le y\le K_0-1&k-cy(y+1)/X&k-c e^{K_0-2y}-cy^2x\\
\bottomrule
\end{array}
\]
In the last row $X=y e^{2y-K_0}$. The slopes increase with $r$
and agree at transitions, so $P$ is convex and each tangent is a
lower bound. For rational parameters one may replace $e^{-v}$ by
the reciprocal of any partial sum for $e^v$, $v\ge0$.

\section{Ramification and proof of Theorem~\ref{main}(a)}\label{sec:local}

We recall that $\chi=\tau+D\chi_0$, where $\tau$ is the cost
of the omitted primes and $D$ is the contribution of the
remaining primes to $d_K$. By~\eqref{target}, it suffices to prove
\[
                 \chi_0\le(1+\delta)/4+o(1),
                 \qquad 1+\delta=1/D.
\]

The difficulty already arises when inertia interchanges two
pairs of roots and both doublets are active. The two polar
parts are determined by the same residue $\lambda_p\bmod p$.
If we allow the two poles independently in Lemma~\ref{sc:main},
we count this residue twice. We would like to project onto
one pair and use integrality at the other pair in the kernel.
However, the pairs of roots in question vary with the prime.

We overcome this difficulty by taking many copies of the lattice
of variations at $f$ and making the same projections at all primes.
In Section~\ref{exterior}, we describe the projections and show
how to compare them at two roots. We begin Section~\ref{sec:long}
with the example of two disjoint transpositions. In the rest of
that section and in Section~\ref{sec:solo}, we bound the poles
for each class of cycles in Section~\ref{sec:pricing}. In Sections~\ref{sec:regroup}
and~\ref{sec:twobounds}, we compare the ranks and apply both
determinant estimates at a common rank. In Sections~\ref{frames}
and~\ref{finish}, we then show that the resulting bounds suffice
for every distribution of the weights $\lambda,s,h,g$.

\subsection{Two orders on exterior monomials}\label{exterior}

We shall use an exterior power to distinguish one vector in a
basis. Each exterior monomial either contains this vector or
does not. By using several exterior powers we can record this
information separately in each of them.

We take $\ell$ large and $m_1/n$ small and positive, and put
$j=\lfloor m_1/2\rfloor$. We consider
\[
  \left(\bigwedge^{j+1}(Ke_0\oplus K^{m_1})\right)^{\otimes\ell}.
\]
We call each of the $\ell$ tensor factors a {\it block}. A
{\it monomial} is a tensor product of exterior basis monomials,
one in each block. Its coefficient is an element of $K$. We
allow each such coefficient, independently, to run through
the lattice generated by the short variations at $f$.

For a variable $x$ we write
\[
           v_b(x)=(1,x,\ldots,x^{b-1}),\qquad
           \xi(x)=(x,\ldots,x^{m_1}).
\]
In each block we replace $e_0$ by the distinguished vector
$e(x)=e_0+\xi(x)$, keeping the basis of $K^{m_1}$ fixed.
Since $u-e_0\wedge v=(u+\xi(x)\wedge v)-e(x)\wedge v$,
the two arrays of coefficients in the new basis are given by
\begin{equation}\label{ex:projection}
 u-e_0\wedge v\longmapsto\bigl(u+\xi(x)\wedge v,\,v\bigr),
 \qquad
 u\in\bigwedge^{j+1}K^{m_1},\quad v\in\bigwedge^j K^{m_1}.
\end{equation}

The {\it word} of a monomial is the string of $\ell$ zeros and
ones whose $i$th digit is one precisely when the $i$th block
contains $e(x)$. Its {\it grade} is the number of ones. In
{\it grade order} we collect the monomials of each grade and
project onto their coordinates in order of increasing grade.
In {\it lexicographic order} we collect those of each word
and project in increasing lexicographic order, with $0<1$.
Thus for two blocks the successive groups of words are
\[
 \{00\},\ \{01,10\},\ \{11\}\qquad\hbox{or}\qquad
 \{00\},\ \{01\},\ \{10\},\ \{11\},
\]
respectively. We use the first order to differentiate in all
blocks at once and the second to compare one block at a time.

We take $x=\alpha$ and at each step restrict the projection
to the kernel of all preceding projections. We call the
resulting array an {\it output}. Its coordinates are again
indexed by exterior monomials, now in $K^{m_1}$, since we
have removed the distinguished entry wherever it occurs.
We retain the original word to specify which blocks have
exterior degree $j$ and which have degree $j+1$.

Within an output we shall make a second projection. We
distinguish a coordinate in each of the new blocks and form
the occurrence word and grade of that coordinate as before.
This time we project in decreasing order of grade or word.
We take first all the coordinates whose grade or word is at
least that of the output. We call this part the {\it image}, and the
remaining part, taken after the image has vanished, the
{\it kernel}. For example, for the output of word $10$ the
image consists of the coordinates with new words $10$ or
$11$. For the output of grade one it includes $01$ as well.
The choice of these coordinates, common to all primes,
will be made in Section~\ref{sss:coords}.

\subsubsection{The case of passing pairs}\label{sss:passing}

We illustrate the purpose of the two projections in the
case $g=1$, when every listed doublet has a passing partner.
We shall see that we may allow poles in the image and require
integrality in the kernel. Suppose the image accounts for
a proportion $t$ of the coordinates of an output. We shall
also see that $t$ becomes uniformly distributed on $[0,1]$
when we weight each output by its number of coordinates.

We measure the rank of each successive projection as a
fraction of the dimension of its target, both taken over $\Q$.
The mean ranks in the image and kernel may differ. In
Sections~\ref{sec:regroup} and~\ref{sec:twobounds}, we show that
we may nevertheless use a common rank $w$ in our upper bound.

To see the advantage of doing so, we note that the linear bounds
of Section~\ref{sec:twobounds} for the image and kernel sum to
$(1+\delta)w+\delta-(1+\delta)w=\delta$. We pair equal portions
of the two parts and use the quadratic bounds $2w-w^2\le1$
and $-w^2\le0$ on the excess. Thus, writing $x_+=\max\{x,0\}$, we obtain
\[
 \chi_0\le\int_0^1\{\delta\min(t,1-t)+(2t-1)_+\}\,dt
       =(1+\delta)/4.
\]
We now develop the argument for general $g$.

\subsubsection{The covolumes of the outputs}\label{sss:outputs}

We denote by $\mathcal V'$ the short variations satisfying
our conditions at $f$, and by $L_i\subset K^{N_i}$ the lattice
of the $i$th output. Thus $N_i$ is the number of coordinates
of this output and $N_*=\sum_iN_i$ is the number of copies
of the original lattice. We claim that
\[
 \frac{\log\#\mathcal V'}{n\log H}\le
 \frac{\sum_i(-\log\covol L_i)}{nN_*\log H}+o(1).
\]

In the original norm the direct sum of $N_*$ copies of the
lattice generated by $\mathcal V'$ contains $(\#\mathcal V')^{N_*}$
bounded vectors. Since bounded vectors span this lattice,
the number of such vectors is at most a constant depending
on $n$ times its reciprocal covolume, by successive minima.
We first bound the change of norm under the simultaneous
change of basis in the blocks. At the embedding
$\alpha\mapsto\alpha_i$ each exterior minor uses at most one
changed column per block. Thus dividing the new coordinates
by $B_i^{1+\ell m_1}$ bounds the change from the original norm
by $O_n(1)$. In this scaled norm the covolume factors over
kernels and orthogonal quotients, and the projection onto the
output can only decrease the quotient norm. The images are
discrete since the maps are rational. Restoring the factors
$B_i^{1+\ell m_1}$ costs at most
$(1+\ell m_1)/n+o(1)$ in the displayed inequality, by the full
determinant and $\prod_i B_i\ll_n H$. This is negligible in
our successive limits. Passing to a sublattice of index $I$
costs $\log I/(nN_*\log H)$.

\subsubsection{Differentiation in grade order}\label{sss:derivative}

We first consider what happens when the earlier projections
vanish to order $a$ at the same point $z$. We shall show that
we can make the next projection vanish to order $a-1$ by
imposing comparatively few further conditions.

For use also in Section~\ref{frames}, we allow a distinguished
subspace in each block, and count towards the grade all the
entries from these subspaces. We write $r_*$ for the sum of
their dimensions and $\rho$ for the limiting ratio of exterior
degree to block length in each block. In our present application
$r_*=\ell$ and $\rho=1/2$.

Over the residue field, we fix complements to the distinguished
subspaces at $z$ and write the subspaces at $z+Y$ as graphs
over those at $z$. We assume that the direct sum $M(Y)$ of the
graph matrices has $M'(0)$ of full column rank. For our lines
this follows at once from the first two coordinates $1,z+Y$.
For a constant array $P$, we write $X_i(Y)$ for its component
of grade $i$ in the moving basis and $N_i$ for the dimension
of that component.

\begin{lemma}\label{ex:boolean}
Suppose that $a\ge2$ and $X_i=0\bmod Y^a$ for $i<k$. Then
$X_k\bmod Y^{a-1}$ lies in a space of dimension at most
$(a-1)c_k$, where
\[
 \frac{\sum_k c_k}{\sum_k N_k}
     \ll (1+r_*\rho(1-\rho))^{-1/2}+o(1)
\]
as the block lengths tend to infinity for fixed $r_*,\rho$,
in residue characteristic sufficiently large in terms of $r_*$.
\end{lemma}
\begin{proof}
The inverse change of basis subtracts $M(Y)$. Differentiating
on the exterior powers, we obtain
\[
           \partial_{M'}X_k=-X'_{k-1}=0\bmod Y^{a-1},
           \qquad X_{-1}=0,
\]
where $\partial_{M'}$ sums over replacements of one
distinguished entry by its image under $M'$. A unit minor
allows us to complete the columns of $M'$ to a basis of the
complement in each block over the truncated ring. Thus every distinguished vector
has a different mate. We take $c_k$ to be the nullity in grade
$k$ of the operator $\partial$ summing over replacements by
these mates.

We group the monomials by the excess $d$ of the number of
distinguished entries over the number of mates, and write $U$
for the transpose of $\partial$. On the space of excess $d$,
\[
 U\partial-\partial U=dI,
\]
since replacements in different pairs commute. Thus over $\R$
we have $\|\partial v\|^2-\|Uv\|^2=d\|v\|^2$. It follows that
$\partial$ is injective for $d>0$ and surjective for $d\le0$,
since $U$ is injective on the target of excess $d-2$. These ranks persist in
large characteristic, as fixing the unpaired entries leaves
only finitely many matrices for fixed $r_*$.

Summing the nullities by excess instead of by grade, we
obtain by telescoping the number of monomials of excess $0$
or $-1$. For a uniform monomial the numbers of distinguished
entries and of mates tend jointly to independent $\operatorname{Bin}(r_*,\rho)$ variables by
sampling without replacement. The limiting proportion is thus
at most twice the largest binomial mass, giving the bound by
Stirling's formula.
\end{proof}

It follows that to make $X_k$ vanish modulo $Y^{a-1}$ we
need impose at most $(a-1)c_k$ residue conditions per cycle.
We include all conjugates after unramified splitting so that
the conditions descend to the ground field. In our applications
$a-1\le q$ on a $q$-cycle, and the nontrivial cycle lengths
sum to at most $4d_p$. Thus the mean cost tends to zero as
$r_*\rho(1-\rho)\to\infty$.

\subsubsection{Comparison of two evaluations}\label{sss:comparison}

We next consider what the vanishing of the earlier projections
at a second point $y$ tells us about the output at $x$. For
a primitive vector $d$ in the $m_1$-dimensional space, we
complete $d$ to a basis in each output block. We write $T(d)$
for the span of monomials in which the grade or word of $d$
is at least that of the output. This space is independent of
the completion, since expanding the remaining basis vectors
in another such basis can only add occurrences of $d$.

We take for $d$ the divided difference
\[
       d=\frac{\xi(x)-\xi(y)}{x-y},
\]
interpreted as $\xi'(x)$ when $x=y$. In grade order, suppose
that the projections of grades less than $k$ vanish on the
same input at $x$ and $y$, and that $x-y$ is a unit. Then
the output of grade $k$ at $x$ lies in $T(d)$. To see this,
we include both $e(x)$ and $e(y)$ in a basis. Each must occur
at least $k$ times, and in grade $k$ at $x$ the second projects
to $d$ up to a unit, since $e(y)=e(x)-(x-y)d$.

In lexicographic order, we can dispense with the unit condition.
We require that the earlier projections at $x$ and their
divided differences at $x,y$ vanish on the same input, taking
the differences before truncation. We claim that the output
at $x$ again lies in $T(d)$.

In each block we use adjacent vectors $e=e(x),d$ in a basis
and retain the exterior signs. We keep $d$ fixed in passing
to the basis at $y$, so that the substitution on coordinates
is $e\mapsto e+(x-y)d$. We fix all other entries and the
number from each pair $e,d$. A monomial of the output lies
outside $T(d)$ only when the first block containing just one
of $e,d$ contains $e$. We write $V_e,V_d$ for the arrays
of suffixes at $x$ following these two choices, and
$\mathcal R$ for the substitution on the suffixes. Thus
\begin{equation}\label{ex:rec}
             V_d(y)=\mathcal R\bigl(V_d+(x-y)V_e\bigr).
\end{equation}
All entries with $d$ in place of this $e$ precede the output.
Hence $V_d=0$ and, on taking the divided difference,
\[
       0=\frac{\mathcal R-I}{x-y}V_d+\mathcal R V_e
         =\mathcal R V_e .
\]
The matrix quotient is polynomial, so this calculation holds
also upon specialization to $y=x$. Since $\mathcal R$ is
invertible, we have $V_e=0$, proving the claim.

We shall use two consequences of these choices of coordinates.
First, in each quotient block the triangular change
$u_i\mapsto u_i-xu_{i-1}$, $0\le i<m_1$, $u_{-1}=0$, sends
$d$ to $v_{m_1}(y)$, even at $y=x$. Its minors have degree at
most $m_1$. Second, a triangular substitution that sends
each monomial to itself plus later monomials leaves the first
surviving projection unchanged. For example, suppose that
the $i$th coordinate of $d$ is a unit. We normalize $d$ so
that this coordinate is one and use $d$ in place of the
$i$th basis vector. In expanding back into the original
basis, each occurrence of $d$ either supplies the $i$th
basis vector or is lost. Thus, if we project in decreasing
order of the grade or word of the $i$th basis vector, an
array in $T(d)$ vanishes on all successive quotients below
the threshold.

We shall also need to compare two lines that coincide on
reduction. In lexicographic order, we fix the number of entries
from two basis vectors $E,F_1$ in each block and call the
first block containing just one of them the {\it first singleton}.
We pair a monomial with the one obtained by interchanging
$E,F_1$ at this singleton. If there is no singleton, we pair
the monomial with itself. We let $Z+1$ count the members of
the pair in $T(E)$, with multiplicity.

\begin{lemma}\label{ex:pair}
Over a discrete valuation ring modulo $\varpi^b$, suppose
$V\in T(E+\theta_0 F_1)$ with $c=\min(b,\ord_\varpi\theta_0)>0$.
We project the $F_1$ entries before the $E$ entries at the
first singleton, in decreasing order of $Z$ within each.
On successive quotients $V$ vanishes for $Z=-1$. For $Z=0$
the two orders are at least $c$ and $b-c$, respectively.
If also $V\in T(E)\bmod\varpi^s$ with $0\le s\le b$, the
first is at least $\max(c,s)$.
\end{lemma}
\begin{proof}
With no singleton the change is trivial. Otherwise we denote
by $T_0,T_1$ the spans of the allowed suffixes in $T(E)$
following $F_1,E$, respectively, at the first singleton.
By lexicographic order, $T_1$ is full whenever $T_0$ is
nonzero. We write $V_F,V_E$ for the corresponding components
of $V$. The substitution $E\mapsto E+\theta_0 F_1$ on the suffixes
has matrix $\mathcal R\equiv I\bmod\varpi^c$, so, up to signs,
\[
          V_E\in\mathcal R T_1,\qquad
          V_F-\theta_0 V_E\in\mathcal R T_0 .
\]
Outside $T_0$, the entries of $V_F$ have order at least $c$
and, under the extra hypothesis, at least $s$. When we reach
the $E$ entries with $Z=0$, both $V_F$ and the $T_0$ entries
of $V_E$ vanish. Thus $\theta_0 V_E\in\mathcal R T_0$ has zero
$T_0$ entries. The principal block of $\mathcal R$ on $T_0$
is invertible, whence $\theta_0 V_E=0$, giving the bound $b-c$.
Finally, if $T_1$ is proper, then $T_0$ is zero and both
vectors belong to $\mathcal R T_1$. Each therefore vanishes
as soon as its $T_1$ entries vanish, as required for $Z=-1$.
\end{proof}

More generally the line may be spanned by $E+\theta_0 F_1+R_1$,
with $R_1$ involving only other basis vectors. We first project by
decreasing counts of $E,F_1$ in each block. Since $E\mapsto E+R_1$
can only lower these counts in new terms, it induces the identity
on successive quotients. Thus the lemma applies there, including
the separate condition modulo $\varpi^s$. In grade order we count
only $E$ and use $E\mapsto E+\theta_0F_1+R_1$ in the same way.

We conclude by computing the proportions of monomials to
which these estimates apply. We choose an output with
probability $N_i/N_*$ and then a uniform monomial in it.
We let $t$ be the fraction of the monomials in that output
belonging to $T(d)$. For fixed $\ell$, the occurrence
indicators for any fixed number of basis vectors become
independent fair bits as $m_1$ grows. Thus $t$ is asymptotically
the upper tail evaluated at a draw from
$\operatorname{Bin}(\ell,1/2)$ in grade order and from the
uniform words in lexicographic order. In both cases the
largest atom tends to zero as $\ell$ grows, so $t$ tends to
the uniform distribution on $[0,1]$.

In grade order we assign to a monomial the sign $V=1$ on
$T(d)$ and $V=-1$ otherwise. In lexicographic order we put
$V=Z$ as in Lemma~\ref{ex:pair}. The limiting laws given $t$ are
\begin{equation}\label{ex:signs}
\begin{array}{lccc}
 & V=1& V=0& V=-1\\
 \text{grade order} & t&0&1-t\\
 \text{lexicographic order} &t^2&2t(1-t)&(1-t)^2 .
\end{array}
\end{equation}
To verify the second row, we note that the occurrence words
of $E,F_1$ are independent in the limit for fixed $\ell$.
We obtain the occurrence words of $E$ in the monomial and
its mate by copying the suffix of the first word to the
second after their first difference. At most one membership
test still depends on its suffix. Thus the number of successes
has the same law as for two independent words. By symmetry
the two orientations at $V=0$ are equally likely. Tests
using disjoint sets of basis vectors are conditionally
independent in the limit.

\subsection{The local estimates at a cycle of inertia}\label{sec:long}

We fix an output in either of the orders of Section~\ref{exterior}.
For each earlier projection we denote its matrix by $\Pi(x)$.
Thus at every root $\gamma$ the array $d\gamma$ of variations
satisfies $\Pi(\gamma)d\gamma=0$. At a fixed prime $p$ we
write $P$ for the array of multipliers in~\eqref{logtest},
one per copy, lifted to $\Z_p$. The same $P$ serves for all
cycles at $p$.

\subsubsection{Two disjoint transpositions}\label{sss:model}

We begin with the case of two transpositions considered in
Section~\ref{lat}. Suppose both doublets are active and their
reduced means are distinct. Thus $e=2$, and we may write the
two pairs of roots as
\[
              z\pm c\pi,\qquad w\pm c'\pi,\qquad
              \pi^2=p,\qquad c,c',z-w\in R^\times .
\]
Here $q=2$ and $r=1$, where $r$ denotes the order of the
difference between a root and its mean in the uniformizer of
its cycle. We put $\gamma=z+c\pi$, $\gamma'=w+c'\pi$,
$U_z=dz$ and $U_w=dw$. By the description of $L(f)$ in
Section~\ref{lat}, we have
\[
 \pi\,d\gamma\equiv cP+\pi U_z,\qquad
 \pi\,d\gamma'\equiv c'P+\pi U_w\pmod{\pi^2}.
\]
For example, $d\gamma-cP/\pi$ is integral with mean $U_z$
over the two conjugates, and hence is congruent to $U_z$
modulo $\pi$.

We denote the output on $d\gamma$ by $V_\gamma$. Throughout
this and the next subsection, we use the coordinates
$u_i-\gamma u_{i-1}$ in each quotient block, as in
Section~\ref{sss:comparison}. Thus the divided difference at
$\gamma,y$ becomes $v_{m_1}(y)$, while the earlier matrices
$\Pi$ still act on the original input.

Applying the earlier projections to the two congruences and
reducing modulo $\pi$, we obtain $\Pi(z)P=\Pi(w)P=0$ on
reduction. Thus the same input $P$ lies in both kernels.
Since $z-w$ is a unit, the comparison of two evaluations in
Section~\ref{sss:comparison} gives
\[
                    \pi V_\gamma\in T(v_{m_1}(w))\bmod\pi .
\]
With $v_{m_1}(w)$ as the distinguished vector for the second
projection, this says that once the image vanishes, $V_\gamma$
is integral in the kernel. This is the saving for a passing
pair. In Section~\ref{sss:coords}, we shall make a single
choice of coordinates that works at all the primes.

Suppose now that $F(z,w)\equiv0\bmod p$. We can do better by
retaining the terms in $\pi$ in the two congruences above.
For example, at the second doublet we obtain
\[
               \Pi(w)U_w+(c')^2\Pi'(w)P=0\bmod p .
\]
Here $\Pi(w)P$ is unramified, so $\pi\mid\Pi(w)P$ implies
$p\mid\Pi(w)P$. Both partials of $F$ are units by
Section~\ref{sec:pricing}. Let $Y=\theta(X)$ be the branch
through the reduced pair. We now impose the additional
condition~\eqref{adjust} with $G=F(z,w)$ and weight $2$.
Thus $F_XU_z+F_YU_w$ is a multiple of $P$ modulo $p$.
Since $\theta'=-F_X/F_Y$ along the branch, this gives
$U_z\equiv U_w/\theta'(z)+aP\bmod p$ for some $a\in R$. Hence
\[
      \pi\,d\gamma\equiv(c+\pi a)(P+\pi uU_w)\bmod\pi^2,
      \qquad u=\frac{1}{c\theta'(z)} .
\]
It follows by Taylor expansion that for
$y=w+\pi u(c')^2$ we have
\[
 \Pi(y)\pi\,d\gamma\equiv
 c\pi u\bigl(\Pi(w)U_w+(c')^2\Pi'(w)P\bigr)\equiv0\pmod{\pi^2}
\]
for every earlier projection. Comparing at $\gamma,y$ now gives
$\pi V_\gamma\in T(v_{m_1}(y))\bmod\pi^2$.

We wish to compare the line at $y$ with that at $\theta(\gamma)$.
Since $\theta(z)\equiv w\bmod p$, we have
\[
 y-\theta(\gamma)\equiv
 \pi\,\frac{(c')^2-c^2\theta'(z)^2}{c\theta'(z)}\pmod{\pi^2}.
\]
If the two squares differ modulo $p$, the displacement has order
one in $\pi$. In the value and derivative coordinates at
$\theta(\gamma)$ the line at $y$ has coordinates
$(1,y-\theta(\gamma))$ modulo $\pi^2$. In lexicographic order,
Lemma~\ref{ex:pair} gives orders at least $2,1,0$ for
$\pi V_\gamma$ on the successive quotients with $Z=-1,0,1$,
respectively. Thus $V_\gamma$ has a zero in the first case,
is integral in the second, and has at most a simple pole in
the third. If the two squares agree, we must carry the
comparison further. We do this in Section~\ref{sec:solo},
where we also allow the partner to be a longer cycle.

\subsubsection{Vanishing at the mean of a cycle}\label{sss:mean}

We return to an arbitrary cycle. We shall impose residue
conditions on $P$ separately for each projection. At an active
prime $P\bmod p$ is an additive function of the input. If
our conditions cut the kernel $\Lambda$ of the preceding
projections down to $\Lambda'$, their cost at the current
projection $T$ is bounded by
\[
               [T(\Lambda):T(\Lambda')]\le[\Lambda:\Lambda'].
\]
Thus we need not recover $P$ from the output. At the next step
we start again with the full kernel of all preceding projections.

For a cycle of length $q\ge2$, we write $\gamma=z+X$ as
in~\eqref{cycle} and put $r=\ord_\varpi X$, $U_z=dz$. Thus
$q\nmid r$, the cycle is active precisely when $r<q$, and
$U_z$ is integral by~\eqref{adjust}. We apply~\eqref{logtest}
to $X$ and to differences of roots, including all conjugates.
Since $e\nmid\ord_t X$, the leading term of $X$ is moved by
an inertia generator $\sigma$, whence
$\ord_t X=\ord_t(\gamma-\sigma\gamma)$. An order exceeding
$en^3$ therefore implies $\ord_p\disc f>2n^3$. We may omit
such primes at negligible cost, as well as the bounded primes,
so that all positive orders in question are units at $p$.
We denote by $\mathfrak b_\gamma$ the product of $X$ and a lift
to $R[\varpi]$ of the parenthesis in~\eqref{logtest} for $X$.
Such a lift exists since $X/\varpi^r$ is a unit in $R[\varpi]$
and $t\partial_t$ preserves this ring modulo $p$. We write
$k=R/pR$ for the residue field and put $d=\lceil q/r\rceil$.
If $q=dr$, we put $C_z=d/(e\bar c_r^d)$, where $\bar c_r$
is the reduction of $X/\varpi^r$ in $k$. Otherwise we put $C_z=0$.

\begin{samepage}
\begin{lemma}\label{lem:mean}
For a cycle of length $q\ge2$ with root $\gamma=z+X$, we have
\begin{equation}\label{fourier2}
 p\,d\gamma\equiv \mathfrak b_\gamma P+pU_z\bmod\varpi^{q+r},
 \qquad \overline{\mathfrak b_\gamma/X}=er/q .
\end{equation}
For every earlier projection $\Pi$, we have over the residue field $k$
\begin{equation}\label{nond}
\Pi(z+Y)(P+C_zY^{d-1}U_z)=0\bmod Y^d,\qquad
\Pi(z)U_z=0\quad\text{if }r\nmid q .
\end{equation}
\end{lemma}
\end{samepage}
\begin{proof}
We have $d\gamma=U_z+dX$. Multiplying~\eqref{logtest} for $X$
by $X$ gives the congruence in~\eqref{fourier2}, and the weight of
the leading term is $\ord_t X=er/q$. We now apply
$\Pi(\gamma)$ to~\eqref{fourier2}.
Since $p(\Pi(\gamma)-\Pi(z))$ is divisible by $\varpi^{q+r}$, we get
$\mathfrak b_\gamma \Pi(z+X)P+p\Pi(z)U_z=0\bmod\varpi^{q+r}$.
A first nonzero coefficient of $\Pi(z+Y)P$ on reduction, of
degree $i<d$, contributes at order $(i+1)r<q+r$. Coefficients
divisible by $p$ do not contribute. Since $\Pi(z)U_z$ is unramified,
cancellation requires $q\mid(i+1)r$. This is impossible for
$r>q$, since then $i=0$, and for $r<q$ it requires $(i+1)r=q$.
At that order the multiplier of the coefficient is $e\bar c_r^d/d$,
giving the correction term in~\eqref{nond}. In the absence
of cancellation the term $p\Pi(z)U_z$ itself vanishes modulo
$\varpi^{q+r}$, so $\Pi(z)U_z=0$ on reduction.
In particular, $\Pi(z)P=0$ on reduction for every nontrivial
cycle.
\end{proof}

When $q=2r$, the correction term in~\eqref{nond} may
already enter in degree one. To show that $\Pi'(z)P$ nevertheless
vanishes in the cases of interest, we compare two nearby
points. We give the calculation in a form that will apply also
to a partner in Section~\ref{sec:solo}.

For even $e$, we put $\pi=t^{e/2}$ and $P_2=(e/2)P$.

\begin{samepage}
\begin{lemma}\label{lem:contact}
Let $x_1,x_2$ be distinct points with $x_i-z$ divisible by
$\pi$ for some $z\in R$. Let $\Delta=x_1-x_2$ and suppose
$j_\Delta=\ord_\pi\Delta$ is $p$-integral. We put
$c_i=\overline{(x_i-z)/\pi}$ and $U_i=\pi\,dx_i$. Suppose
$c_1,c_2,c_1+c_2$ are nonzero, $\bar U_i=c_i\bar P_2$, and
$p\,d\log\Delta=b_\Delta P_2+O(p)$ with $\bar b_\Delta=\overline{j_\Delta}$.
If $\Pi$ is an integral analytic matrix over the unramified
ring and $\Pi(x_2)U_2=0$, then for every integral $s$ we have
\begin{equation}\label{collision}
\overline{\frac{\Pi(x_2+s\Delta)U_1}{\Delta}}
=(\overline{j_\Delta} c_2+\bar s c_1)\,\overline{\Pi'(z)P_2}.
\end{equation}
If also $\Pi(x_1)U_1=0$ and $j_\Delta+1$ is a unit, then
$\Pi'(z)P=0$ on reduction.
\end{lemma}
\end{samepage}
\begin{proof}
Since $\Pi(x_2)U_2=0$ and $c_2$ is nonzero, $\Pi(z)P_2$
vanishes on reduction and is divisible by $p$ by unramifiedness.
We write the numerator on the left of~\eqref{collision} as
\[
     \Pi(x_2)(U_1-U_2)+\big(\Pi(x_2+s\Delta)-\Pi(x_2)\big)U_1 .
\]
For the first term we multiply
$(U_1-U_2)/\Delta=(b_\Delta/\pi)P_2+O(\pi)$ by $\Pi(x_2)$
and expand about $z$, using $p\mid \Pi(z)P_2$.
For the second we expand $\Pi(x_2+s\Delta)$ about $x_2$.
If $\Pi(x_1)U_1=0$, we take $s=1$. The coefficient on the right
is $c_1+c_2$ when $j_\Delta=1$ and $(\overline{j_\Delta}+1)c_1$ when $j_\Delta>1$,
since then $c_1=c_2$. This proves the last assertion.
\end{proof}

In our applications $j_\Delta$ may be fractional, but its numerator
and denominator are bounded in terms of $n$. We omit the
bounded primes at which $j_\Delta+1$ is not a unit.

For $q=2r\ge4$, we take $x_1=\gamma$, $x_2=\sigma^2\gamma$,
distinct with the same leading term about $z$. The hypotheses
of Lemma~\ref{lem:contact} follow from~\eqref{fourier2}
and~\eqref{logtest}. Thus $\Pi'(z)P=0$ and hence
$\Pi(z)U_z=0$ by~\eqref{nond}.

For an unlisted active doublet, another nontrivial cycle has
the same reduced mean. If this cycle is active and longer, then
$\Pi'(z)P=0$ by the preceding argument and~\eqref{nond}. For a second
active doublet we use~\eqref{collision}, choosing signs so that
$c_1+c_2\ne0$. For an inactive partner of mean $w$, we append
$z-w$ with weight $e$ in~\eqref{adjust}. Then $U_z-U_w$ is
a multiple of $P$ on reduction, giving $\Pi(z)U_z=0$ by~\eqref{nond}
at $w$. In each case~\eqref{nond} gives the other vanishing as well.

\subsubsection{Pole orders at longer cycles and unlisted doublets}\label{sss:poles}

A pole of order at most $j$ means membership in
$\varpi^{-j}R[\varpi]$. Inactive cycles are integral.
At an active cycle the initial bound is $j_0=q-r$
by~\eqref{fourier2}. In lexicographic order we take $Z$ as in
Lemma~\ref{ex:pair} for the value and derivative vectors
$E=v_{m_1}(\gamma)$ and $F_1=v_{m_1}'(\gamma)$.

\begin{lemma}\label{lem:cyclepoles}
At any active cycle other than a listed doublet, the pole
orders on the successive quotients satisfy the following
upper bounds, at negligible cost in grade order.
\begin{equation}\label{longlist}
\begin{array}{c|c|ccc}
 &\text{grade}&\multicolumn{3}{c}{\text{lexicographic}}\\
 &\text{unmarked}&Z=-1&Z=0&Z=1\\ \hline
q=dr,\ d\ge3&r&0&(r,r)&j_0\\
\text{otherwise}&0&0&(0,\min(r,j_0))&j_0 .
\end{array}
\end{equation}
The middle entries refer to the derivative and value in that order.
In grade order we obtain integrality at every marked mean.
\end{lemma}
\begin{proof}
In both orders, we start with $\Pi(z+Y)P=0\bmod Y^a$, where
$a=d-1$ in the first row and $a=d$ in the second, by~\eqref{nond}
and the preceding comparison. In grade order, we can use $a=d$
even in the first row at a marked mean, since $U_z$ is then a
multiple of $P$ on reduction by Section~\ref{sec:pricing}.
By Lemma~\ref{ex:boolean}, we can require the output on $P$
to vanish modulo $Y^{a-1}$ at negligible cost. Substitution $Y=X$ gives divisibility
by $\varpi^{(a-1)r}$ since $(a-1)r\le q$. Multiplying by
$\mathfrak b_\gamma/p$ leaves pole order at most $(q-ar)_+$ as claimed.

In lexicographic order, we return to the original $a$ and choose a nontrivial
$a$th root of unity $\zeta$ over a residue field extension.
For $G(Y)=\Pi(z+Y)P$ the degree-$a$ term cancels, giving
\begin{equation}\label{longfirst}
 \frac{G(Y)-G(\zeta Y)}{(1-\zeta)Y}=0\bmod Y^a .
\end{equation}
Thus we can apply~\eqref{ex:rec} both at $z+Y,z+\zeta Y$ modulo
$Y^a$ and, by differentiation, at equal arguments modulo $Y^{a-1}$.
Substituting $Y=X$, we find that in these coordinates the
output $V_P$ on $P$ satisfies
\begin{equation}\label{longlast}
V_P\in T(v_{m_1}(z+\zeta X))\bmod\varpi^{j_0},\qquad
V_P\in T(E)\bmod\varpi^s,\quad s=\min(j_0,(a-1)r).
\end{equation}
Here $ar\ge j_0$, and we include the conditions for every conjugate.
In the Taylor basis at $\gamma$ the first vector in~\eqref{longlast}
is $E+(\zeta-1)XF_1$ up to higher Taylor terms. We may omit
these on successive quotients by the observation following
Lemma~\ref{ex:pair}.
Lemma~\ref{ex:pair} with $b=j_0$, $c=\min(j_0,r)$
gives vanishing modulo $\varpi^{j_0}$ for $Z=-1$ and orders at least
$s,j_0-c$ for $Z=0$. Subtracting these orders from $j_0$ gives
the pole bounds in~\eqref{longlist}, since $s=j_0-r$ in the first
row and $s=j_0$ in the second.
\end{proof}

\subsection{The partner of a listed doublet}\label{sec:solo}

For a listed doublet, the first-order comparison of
Section~\ref{sss:model} suffices for a passing pair. For other
partners we shall need one further order of vanishing.

We write $\gamma=z+c\pi$ for a root in the doublet and $w$
for the mean of a partner. Both $c$ and $z-w$ are units.
We put $\OO=R[\pi]$ and again write $V_\gamma\in\pi^{-1}\OO^N$
for the output on $d\gamma$, where $N$ is the output dimension. By
Lemma~\ref{lem:mean}, the normalized input is
$\pi\,d\gamma=cP_2+\pi U_z\bmod\pi^2$. Since $\Pi(z)P=\Pi(w)P=0$
on reduction, comparison at the two means gives
$\pi V_\gamma\in T(v_{m_1}(w))\bmod\pi$. This suffices for passing pairs.
For a failure off $F$ a free mark makes $U_z$ a multiple of $P$
on reduction. Then $\pi\,d\gamma$ is a unit times $P$ modulo $\pi^2$.
Comparing at $\gamma,w$ gives the same inclusion modulo $\pi^2$.

For a pair on $F$, we append $F(z,w)$ with weight $e$ in~\eqref{adjust}, obtaining
\begin{equation}\label{ex:means}
 F_X(z,w)U_z+F_Y(z,w)U_w\equiv e\frac{F(z,w)}{p}P\pmod p.
\end{equation}
Both partials are units, so a mark at either end makes both
velocities multiples of $P$ on reduction. Whenever $U_z$ is such
a multiple, \eqref{nond} gives $\Pi(z+Y)P=0\bmod Y^2$.
Lemma~\ref{ex:boolean} then removes the grade-order pole.
In lexicographic order, the equal-argument comparison at $z$
gives $\pi V_\gamma\in T(v_{m_1}(\gamma))\bmod\pi$, since both the
earlier projections on $P$ and their derivatives vanish at $z$.

We write $Y=\theta(X)$ for the branch of $F$ through the
reduced pair, given by the implicit function theorem since
$F_Y$ is a unit. To apply Lemma~\ref{ex:pair}, we must compare
the line at $\theta(\gamma)$ with a second line which agrees
with it on reduction but is distinct to the precision used.
We therefore seek a point $y$ close to $\theta(\gamma)$ at
which the earlier projections vanish on the normalized input.

\begin{lemma}\label{lem:partner}
Let $\gamma$ belong to a listed doublet of mean $z$, and let
$w$ be the mean of a partner with $F(z,w)\equiv0\bmod p$.
Let $Y=\theta(X)$ be the branch through the reduced pair.
There exist a quotient $S$ of a discrete valuation ring by
the $b$th power of its maximal ideal $\mathfrak m$, a local
homomorphism $\iota:\OO\to S$ with kernel contained in $(\pi^2)$,
and a point $y\in S$ reducing to $w$, such that for every
earlier projection $\Pi$ we have
\begin{equation}\label{ex:partner}
\Pi(y)\iota(\pi\,d\gamma)=0,\qquad
 0<\ord_{\mathfrak m}(y-\iota(\theta(\gamma)))<b .
\end{equation}
On the successive quotients in lexicographic order the pole
order of $V_\gamma$ is at most $Z$, with the sign of
Lemma~\ref{ex:pair} taken at $\theta(\gamma)$. In grade
order the corresponding bounds are $-1$ and $1$ according
as the number of occurrences of the value coordinate is less
than the required grade or at least that grade.
\end{lemma}
\begin{proof}
We first deduce the pole bounds from~\eqref{ex:partner}.
Since $\iota(\gamma)-y$ is a unit, comparison gives
$\iota(\pi V_\gamma)\in T(v_{m_1}(y))$. In the Taylor basis
at $x_0=\iota(\theta(\gamma))$ the first two coordinates of
$v_{m_1}(y)$ are $1,y-x_0$. The rest need not vanish in $S$,
but the observation after Lemma~\ref{ex:pair} allows us to
omit them on successive quotients.
Since $0<\ord_{\mathfrak m}(y-x_0)<b$, Lemma~\ref{ex:pair}
gives positive order for both entries with $Z=0$ and vanishing
in $S$ for $Z=-1$. These give divisibility of $\pi V_\gamma$
by $\pi$ and $\pi^2$, respectively, by locality and the kernel
condition. In grade order we count just the value entries.
The same observation gives vanishing in $S$ below the
required grade, and hence the bound $-1$ there.

We now construct $y$. When both doublets are listed, we take
$x_1=\theta(\gamma)=b_1+c_1\pi$,
$x_2=\gamma'=b_2+c_2\pi$ in $\OO$, choosing signs so $c_1+c_2$
is a unit. The unit derivative gives $\bar c_1=\overline{\theta'(\gamma)c}$,
so both $c_i$ are units. By analytic division
$F(\gamma,\gamma')$ is a unit times $\Delta=x_1-x_2$.
We may omit primes with $j_\Delta=\ord_\pi\Delta>2n^3$ at negligible
cost. To see this, we consider the integer
$\prod_{i\ne j}F(\alpha_i,\alpha_j)$. Its log absolute value is
$O_A(n\log H)+O_n(1)$ by the root bounds and Section~\ref{sec:pricing}.
It is nonzero, since otherwise double transitivity would give
$n-1$ roots of $F(\alpha_i,Y)$, impossible by degree.
We may use~\eqref{logtest} for $\Delta$. Indeed, $F$ is fixed,
and after inverting the leading coefficient and discriminant
of $F(\gamma,Y)$ its roots are regular functions on a finite
\'etale cover. Hensel's lemma gives the chosen root in $\OO$.
Together with~\eqref{fourier2}, this allows us to apply
Lemma~\ref{lem:contact} with center $b_2$.
Choosing $s$ to cancel the right side of~\eqref{collision}
and using the fact that $j_\Delta c_2+c_1$ is a unit gives
\begin{equation}\label{ex:contacts}
y=x_2-j_\Delta(c_2/c_1)\Delta,\qquad
\ord_\pi(y-x_1)=j_\Delta,\qquad \Pi(y)\pi\,dx_1\equiv0\bmod\pi^{j_\Delta+1}.
\end{equation}
Since $dx_1=\theta'(\gamma)d\gamma$ and $\theta'(\gamma)$ is a
unit, this proves~\eqref{ex:partner} with $S=\OO/(\pi^{j_\Delta+1})$.
For $j_\Delta=1$,~\eqref{ex:contacts} gives
$y\equiv w+\pi c_2^2/c_1\bmod\pi^2$,
as in Section~\ref{sss:model}.

For a lone listed doublet, \eqref{ex:means} gives the normalized
input up to a unit as $P+\pi uU_w\bmod\pi^2$, with
$u=-2F_Y/(ecF_X)\in R^\times$. Unless the partner has $q=dr$
with $d\ge3$, Section~\ref{sec:long} gives $\Pi(w)U_w=0$ on
reduction for all earlier $\Pi$. We can then take $S=\OO/(\pi^2)$
and $y=w$. The displacement has order one since $\theta'$ is a unit.

For a partner with $q=dr$, $d\ge3$, we instead match the term
$\pi uU_w$ to the correction term of degree $d-1$ in~\eqref{nond}.
We take
\begin{equation}\label{inverse}
 S=k[Y]/(Y^d),\qquad
 \iota(\pi)=(C_w/\bar u)Y^{d-1},\qquad y=\bar w+Y .
\end{equation}
Since $\iota(\pi)$ is nonzero with square zero, this embeds
$\OO/(\pi^2)$ in $S$. Under this embedding $P+\pi uU_w$ becomes
$\bar P+C_wY^{d-1}\bar U_w$, exactly the input in~\eqref{nond}
at $w$. The displacement has leading term $Y$ since $d-1>1$.
This proves~\eqref{ex:partner}.
\end{proof}

We take the intersection of the lattices obtained from all the
partners. Since we used only the earlier projections at each
partner, the comparison remains valid even when we have required
the partner's own output to be integral.

\subsection{Comparison of the ranks}\label{sec:regroup}

The local conditions of Sections~\ref{sec:long} and~\ref{sec:solo}
vary with the prime. We wish to choose a single order of projection
in which we can use all these conditions. To this end we first
group the branches of $F$. We then show how to compare the ranks
of the successive projections by changing one entry at a time in
an exterior monomial.

\subsubsection{Grouping the branches}\label{sss:branches}

In Section~\ref{sss:comparison}, the choice of two coordinates in each
block gave rise to a sign in~\eqref{ex:signs}. We shall use the
same two coordinates for several branches of $F$, so that all these
branches receive the same sign.

For a rational irreducible factor $F_i$ of $F$, we divide its
weight and marked weight equally among its $e_i=\deg_Y F_i$
branches, which we may group arbitrarily. If $b_j,v_j$
are the totals for group $j$, then $\sum b_j=s$ and
$\sum v_j=v$. An empty group may receive an independent sign.
We only use several groups when the limiting $D$ exceeds $1/2$.
The next lemma justifies the equal division in that case.
Constants depending on $F$ use only its degree and height bounds.

\begin{lemma}\label{lem:branches}
Let $Q$ be a rational irreducible factor of $F$, of degree
$r$ in $Y$. If $\theta$ is a root of $Q(\alpha,Y)$ and
$e=[K(\theta):K]$, then
\begin{equation}\label{irr}
                           d_K\le e/r+o(1).
\end{equation}
In particular, if the limiting $D$ exceeds $1/2$, then
$Q(\alpha,Y)$ is irreducible over $K$ for all sufficiently
large $n$ and $H$.
\end{lemma}
\begin{proof}
We choose $a$ maximal with $ar+(r-1)\deg_X Q<ne$. Then
$\alpha^i\theta^j$, $0\le i\le a$, $0\le j<r$, are independent
over $\Q$. Otherwise the curve of a relation and $Q=0$ meet
at all $ne$ conjugates of $(\alpha,\theta)$, contrary to
B\'ezout's theorem on $\PP^1\times\PP^1$. They have no common
component, by irreducibility over $\Q$ and the degrees in $Y$.

Their span has codimension $ne-(a+1)r=O_F(1)$. Thus we can
complete the basis by increasing $a$ by $O_F(1)$, since a
stationary span is stable under multiplication by $\alpha$
and contains $1,\ldots,\theta^{e-1}$.
At each place $w$ their absolute values are at most
$\max(1,|\alpha|_w)^{a+O_F(1)}\allowbreak\max(1,|\theta|_w)^{r-1}$.
By Hadamard's inequality at infinity and the inclusion of their
$\Z$-span in the fractional ideal they generate at the finite
places, the tower formula gives
\[
 e\log\sqrt{D_K}\le\log\sqrt{D_{K(\theta)}}
 \le ne\big((a+O_F(1))h(\alpha)+(r-1)h(\theta)\big)+O_n(1).
\]
We have $a=ne/r+O_F(1)$ and $h(\alpha)\le(\log H+O_n(1))/n$.
Applying the root height bound to $Q(\alpha,Y)$ gives
$h(\theta)\ll_F(\log H)/n+O_n(1)$. Since
$\log\sqrt{D_K}\ge n d_K\log H$, we obtain~\eqref{irr}.
If the limiting $D$ exceeds $1/2$, then $d_K\ge D$ gives
$e>r/2$ for every root. There is therefore room for only one
irreducible factor.
\end{proof}

To distinguish the branches, we adjoin the ordered roots of each
$F_i(\alpha,Y)$, first making it monic and then dividing out
linear factors successively. The resulting algebra over $K$ is
a product of fields of total dimension $L=\prod_i e_i!$. The successive
power bases identify this algebra with $K^L$ as a vector space.
We thus take $L$ copies of the lattice, leaving its normalized
log covolume unchanged. At retained primes,
evaluation at all orderings after unramified splitting is integrally
invertible by the unit discriminants. Suppose the limiting value
of $D$ exceeds $1/2$. For any embedding of $K$, we average over
its extensions to a common normal closure. By Lemma~\ref{lem:branches},
each label then runs uniformly over the roots of its polynomial,
giving the asserted equal division of weights. If the limiting
value of $D$ is at most $1/2$, we use a single group and need
only its total weight and total marked weight.

\subsubsection{A common order of projection}\label{sss:coords}

The change of coordinates used in the preceding two sections
is given simultaneously at all embeddings by the single map
$u_i\mapsto u_i-\alpha u_{i-1}$ over $K$. We shall now use
three sets of coordinates,
the first for passing pairs, the second for the lines from
$\alpha$ and $F$, and the third for failures off $F$.
We now put $Q=(Y-\alpha)\prod_i F_i(\alpha,Y)$ with the factors
made monic, $J=2M+2$, and $d=J\deg Q$. Thus $Q^J$ vanishes to
high order at exactly the points for which we want to use the
middle coordinates. In each block we make the change
\[
 v_{m_1}(y)\longmapsto
 \big(H_0(y),\ v_d(y),\ Q(y)^Jv_{m_1-1-d}(y)\big),\qquad
 H_0(Y)=Y^a Q(Y)^J \aux(\alpha,Y)^2,
\]
with $\aux$ from Proposition~\ref{cv:test}(a). We choose $a$ so
that $\deg H_0=m_1-1$, which is possible since $\eps n$ is small
compared with $m_1$. The row degrees are then $0,\ldots,m_1-1$ in
some order, so the change is invertible. We omit primes under
nonunit pivots by~\eqref{normbound}, as well as those dividing $f(0)$.

We first project by decreasing occurrences of $H_0$. In grade
order, we compare the total count and then the lexicographic
pattern of occurrences. In lexicographic order, we compare the
occurrence words. The part at or above
the output grade or word is the {\it image}, the rest the
{\it kernel}. At a passing pair $H_0$ is a unit on the partner
line, forcing integrality in the kernel by triangularity.
At a failure off $F$, the square $\aux^2$ makes this
coordinate vanish modulo $\pi^2$.
On the other lines $Q^J$ vanishes to the precisions
of~\eqref{longlast}, \eqref{ex:partner} and~\eqref{inverse},
since $Jj_\Delta\ge j_\Delta+1$ at a contact and $J>q$ elsewhere.

We next compare the counts of middle entries in the blocks in
increasing lexicographic order. Lines on which $Q^J$ vanishes use only
middle entries. A failure off $F$ has a unit among the last coordinates,
so recovering the middle entries from it only increases the
counts. We may thus retain just the last set for such a line.

In the middle coordinates, we use the basis $v_d^{(i)}(\theta)/i!$
for $Q(\theta)=0$, $0\le i<J$, with $\alpha$ in its own group.
Its determinant is a unit by the confluent Vandermonde formula,
since the roots of $Q$ remain distinct on reduction.
In each nonempty group we replace one value coordinate and one
derivative coordinate by their respective sums over the group.
If $y$ reduces to $\theta$, Taylor expansion modulo $(y-\theta)^J$
gives $(1,y-\theta)$ in these sums and zero in the other groups.
This holds also in~\eqref{inverse}. We compare the counts from
each pair in each block, highest first. Since the remaining
entries of the vector belong to the same group, the observation
following Lemma~\ref{ex:pair} applies to all the groups at once.
In grade order, we use just the value, comparing first the
counts in decreasing order and then the patterns. This gives one sign $V_j$ per group and one at $\alpha$.

For failures off $F$ the free mark removes the pole in grade
order. In lexicographic order, we project by decreasing occurrence
word of the first row $Q^J$ of the last set. Let $S$ indicate
that this word is at least the output word, and $I$ membership
in $T(E)$ for $E=v_{m_1}(\alpha)$, the value coordinate at
$\alpha$. By Section~\ref{sec:solo}, $\pi V_\gamma$ lies in the partner
space modulo $\pi^2$ and in $T(E)$ modulo $\pi$. Since $Q(w)$
is a unit, $S=0$ thus forces $\pi V_\gamma=0\bmod\pi^2$ on the
successive quotients. Likewise $I=0$ forces $\pi V_\gamma=0\bmod\pi$.
The pole order is therefore at most
$W_*=(1+I)S-1$.

After the counts and, in lexicographic order, the test on $Q^J$,
we compare the middle pairs in turn as in Lemma~\ref{ex:pair}
when applicable, then the remaining middle indices.
We break ties by the output word and then lexicographically
on the indicators of the unused rows of the last set. We call
these unused rows {\it ordinary}.

We must check that this change of coordinates has negligible
cost. We form the exterior minors first and then clear each
change and its inverse in the power bases by common scalars
in $\Z[\alpha]$. For fixed $\ell$, all cleared minors and
denominators have degree $o(n)$ in $\alpha$ and log coefficient
norm $o(\log H)$ in the successive limits. The reason is that
the first row and pivot occur at most once per minor, costing degree
$O(\eps n)+O_{M,F}(1)$ and log height
$O(\eps\log H)+O_{M,F}(n^{-1}\log H)+O_n(1)$.
Each of at most $m_1$ convolution rows costs $O_{M,F}(1)$ and
$O_{M,F}(n^{-1}\log H)+O_n(1)$. We use complementary minors for
inverses. Power basis products require boundedly many operations
for fixed $M,F$. We thus obtain the asserted bounds by taking
$m_1/n$ and then $\eps$ small. By~\eqref{normbound}, we may
omit primes under nonunit clearing factors, using the integrality
of the cleared maps there.

\subsubsection{The ranks in the image and kernel}\label{sss:ranks}

We fix an output of dimension $N$. Our aim is to compare
the mean rank in the image with the mean rank in the kernel.
We shall do so by replacing occurrences of $H_0$ by ordinary
entries, one at a time. To construct the required maps we
impose the conditions on the lines before taking successive
projections. Before the change with first row $H_0$, we
define a full lattice $\mathcal L\subset K^N$ by imposing
only the scalar pole bounds and the conditions on the lines
at the retained primes, and integrality at all other primes.
For example, in lexicographic order~\eqref{longlast} holds for
$\varpi^{j_0}$ times the output at an active long cycle
by~\eqref{fourier2}, since $\mathfrak b_\gamma/\varpi^r$ is
a unit. The output lattice, after the restriction on the input
in grade order explained in Section~\ref{sec:long}, is contained
in $\mathcal L$. It need not itself have full rank. We shall
construct our maps on $\mathcal L$.

We shall compare the ranks with and without an occurrence
of $H_0$ in a given block. Let $v$ be an ordinary basis vector
in that block with denominators cleared. Thus $H_0v=0$ and $v$
is defined over $K$ since only the middle basis uses the branches. We replace
$\aux^2$ in $H_0$ by $\aux\auxp$ for a short generator
$\auxp$ of $U$ as in~\eqref{cv:testeq}. The resulting row $H'$
has degree $\le m_1-1$ by maximality of $\deg_Y\aux$. We clear
these rows by a common $C\in K^\times$.

We claim that $CvH'$, acting by the product rule on exterior
products, preserves $\mathcal L$. At a passing pair, $\auxp$
vanishes on the partner line on reduction. At a failure off $F$,
the product $\aux\auxp$ vanishes on the partner line modulo
$\pi^2$, and $Q^J$ vanishes on $E$, preserving the condition in
$T(E)$. On all other lines $Q^J$ vanishes to the required
precisions, also under $\iota$. In each term of the product
rule, an action on any other entry leaves the required
occurrences in place.

We put $P_\sigma=H\max(1,|\sigma\alpha|)^n$ at each embedding.
By the minor bounds above, all these operators and cleared
coordinate changes have norm $\le P_\sigma^{\eta_0}$ for some
$\eta_0=o(1)$. For $i\ge0$, we let $A_i$ be the rational span of
vectors of $\mathcal L^{\oplus L}$ of norm at most one after
dividing coordinates at $\sigma$ by $P_\sigma^{i\eta_0}$.
Each operator $CvH'$ thus maps $A_i$ into $A_{i+1}$, as does
the action of $CvH_0$ by rational linearity in $\auxp$. This
is why we have passed to rational spans. The polynomial $\aux$
is in the rational span of the generators $\auxp$, but it does not vanish
at the passing pairs on reduction.

Let $d_0$ be the number of $H_0$ positions, here $\ell$.
Since the $A_i$ are nested and have dimension at most $nNL$,
summing the increments $\dim A_{i+d_0}-\dim A_i$ counts each
increase at most $d_0$ times. With $d_0$ fixed, we may thus choose
$i<\eta_0^{-1/2}$ such that $\dim A_{i+d_0}-\dim A_i=o(nNL)$.
As in Section~\ref{sss:outputs}, it suffices to bound the reciprocal
covolume of $\mathcal L^{\oplus L}\cap A_i$. By successive minima,
this lattice maximizes the reciprocal covolume in the scaled
norm up to fixed-dimensional factors. Restoring the norm and changing coordinates
costs $O((i+1)\eta_0)=o(1)$ by the full determinant and
$\prod_\sigma P_\sigma\ll_n H^{2n}$.

For each monomial, we project onto its coordinate the vectors
of $A_i$ with all earlier coordinates zero. We call the dimension
of the image over $\Q$, divided by $nL$, its {\it rank}.
We fix the output word and all nonordinary entries except the
$H_0$ entries, which we call distinguished. Let $w_1,w_0$ be
the mean ranks in the image and kernel, respectively. Let $w_0'$
be the mean in the kernel computed with $A_{i+d_0}$ in place of
$A_i$. We write $p_0$ for the proportion of monomials in
the kernel for these fixed data.

\begin{lemma}\label{lem:rankcomparison}
Whenever both the image and the kernel are nonempty, we have
\begin{equation}\label{order}
                              w_1\le w_0'.
\end{equation}
Moreover, on averaging over the fixed data in our output, we have
\[
 0\le\mathbb E\{p_0(w_0'-w_0)\}
 \le\frac{\dim A_{i+d_0}-\dim A_i}{nNL}=o(1),
\]
where an empty kernel contributes zero.
\end{lemma}
\begin{proof}
For a monomial containing $b$ distinguished entries, we compute
its rank in $A_{i+d_0-b}$. With this convention, replacing a
distinguished entry by a vacant ordinary entry in its block can
only increase the rank. In fact, $CvH_0$ maps $A_{i+d_0-b}$ into
$A_{i+d_0-b+1}$ and kills the monomials not admitting the
replacement. On the others it preserves order, since we delete
and insert the same entries throughout. It therefore induces
an injection on the corresponding successive quotients.

In each block we order the distinguished and the ordinary
positions independently at random and take the required number
from the beginning of each list. Thus, given the counts of
distinguished entries, our monomial is uniform, and decreasing
any count by one effects just such a replacement. Hence the
mean rank decreases weakly in each count, whereas the indicator
of the image increases weakly.

Before we condition on the image or kernel, the counts in
different blocks are independent. Hence these two
functions have nonpositive covariance. For one variable this
follows by averaging
$(f(x)-f(y))(g(x)-g(y))\le0$ over independent copies $x,y$.
The general case follows by induction, conditioning on one variable,
since the means retain their monotonicity. Thus the mean rank
in the image is at most that in the kernel. These means are
respectively $\ge w_1$ and $\le w_0'$ by inclusion, proving~\eqref{order}.

Finally, each rank increases weakly from $A_i$ to $A_{i+d_0}$.
The increases in the kernel sum to at most the total increase,
which before normalization is $\dim A_{i+d_0}-\dim A_i$.
\end{proof}

\subsection{Two estimates at a common rank}\label{sec:twobounds}\label{sec:alternating}

We shall now use Lemma~\ref{lem:rankcomparison} to apply the two determinant
estimates of Section~\ref{sec:auxiliary} at a common rank.
We first collect the bounds on the pole orders of a monomial.
Their sum enters the quadratic estimate, while the orders of
vanishing they force on the coefficient variations enter the
linear estimate.

We return to the weights of Section~\ref{sec:pricing}. We recall that
$\lambda=l+m$ and $s=u+v$, where $m$ includes the unlisted
doublets of weight $\beta$, and $m-\beta$ and $v$ are the
weights removed by marking. We take $t$ uniform on $[0,1]$ and,
given $t$, use the independent signs of~\eqref{ex:signs}.

For a listed doublet with a partner in group $j$ on $F$, we
have the bound $V_j$ on the pole order by Lemma~\ref{lem:partner}.
At a mark in grade order this becomes $\min(V_j,0)$. With
several partners we may bound both the minimum order and its
positive part by the respective averages. A failing pair off
$F$ gives order zero in grade order and $W_*$ in lexicographic
order. At a doublet counted in $g$, one passing partner gives
order one in the image and zero in the kernel.

For a cycle of length $q\ge3$, we put $\nu_q=(q-1)/2$. In grade
order, we set $Z=0$ and allow order $\nu_q$ if unmarked and zero
otherwise. In lexicographic order, we use $\nu_q(1+Z)$ with $Z$
the sign at $\alpha$. By
\eqref{longlist} the only exception is $q=2r$, $Z=0$, where
we majorize $0,r$ by $2\nu_q/3,4\nu_q/3$ since $r\ge2$. For unlisted
doublets we use zero in grade order, and in lexicographic order
$(1+Z)/2$ for $Z=\pm1$ and $0,1$ in the two orientations at $Z=0$.

In lexicographic order,~\eqref{ex:signs} and the symmetry of
the two orientations allow us to write $Z=I+I'-1$, with $I,I'$
independent indicators of mean $t$ given $t$. The test $S$
uses a separate coordinate, so it too has mean $t$ and is
independent of both and of the group signs, given $t$. We recall that $W_*=(1+I)S-1$.

Let $B,B^\ast$ be the sums of these bounds and their positive
parts, respectively, weighted by $[p]'$ and excluding $g$.
Thus a doublet contributes twice its weight times the bound.
The longer cycles and unlisted doublets together contribute
$l$ to both sums in grade order and $\lambda(1+Z)+\Delta$ in
lexicographic order. The two exceptions at $Z=0$ change the
bounds by opposite amounts in the two orientations, so $\Delta$
is a fixed multiple of $I-I'$ with
$|\Delta|\le(\lambda-\beta)/3+\beta$. We give the expanded
formulas in Lemma~\ref{num}.

In the quadratic bounds in grade order, we may further deduct
$(3s_1-m-2\beta)_+/5$ from $B$, leaving $B^\ast$ unchanged.
At most $\beta$ of the weight $s_1$ has an unlisted doublet as
partner. The remaining partners have even length at least four.
Their unmarked weight is therefore at least
$3(s_1-\beta)-(m-\beta)$. By Lemma~\ref{lem:cyclepoles}, their orders
are at most $1$ for $q=4$ and at most $q/3$ for $q\ge6$,
in either case at most $4\nu_q/5$.

For the estimates from zeros of the coefficient variations,
we put $k_\pm=1\pm Z$, except that $k_\pm=2/3$ when $Z=0$
in lexicographic order. With $P_{k,c}$ as in~\eqref{eq:priced},
we put
\[
 A(w)=lP_{k_-,c_3}(w),\qquad C(w)=lP_{k_+,c_3}(w).
\]
When we use one group and price the doublets on $F$ as well,
we add $uP_{2(1-V_1),c_2}(w)$ to $A(w)$ and
$uP_{2(V_1)_+,c_2}(w)$ to $C(w)$. These terms account for the
unmarked items. For the image and kernel, respectively, we
take the better of the linear and quadratic estimates at
each rank fraction $w$, writing
\begin{align*}
 L_1(w)&=\min\{(1+\delta)w-A(w),\ (B+2g)w-w^2\},\\
 L_0(w)&=\min\{\delta+B^\ast-(1+\delta)w-C(1-w),\ Bw-w^2\}.
\end{align*}

\begin{proposition}\label{caps}
With the preceding notation we have, in the limit,
\begin{equation}\label{eq:twobounds}
 \chi_0\le\kappa+\mathbb E\max_{0\le w\le1}
            \{tL_1(w)+(1-t)L_0(w)\},
\end{equation}
where $\kappa=c_3(m-\beta)+c_2v$ in grade order and
$\kappa=0$ in lexicographic order. The expectation is over
$t$, the signs in~\eqref{ex:signs} and, in lexicographic order,
the test $S$ and the orientation at $Z=0$.
\end{proposition}

\begin{proof}
We fix the signs and, when used, the orientation and the outcome
of the test $S$. In the power basis of $K^L$ we let $J_0,J_1$
be the lattices imposing the integer pole bounds in the kernel
and image, respectively, before averaging over partners or
allowing fractional orders. These conditions descend by
equivariance. At omitted primes we require integrality.
Thus $J_0\subseteq J_1$. The only difference is at doublets counted in $g$, where
$J_1$ allows the codifferent and $J_0$ requires integrality.

We put $F_i=F_{J_i}$, taking intervals of length $1/(nL)$.
We first bound their slopes so that we can make a small change
of rank. Each $J_i$ lies between
$L$ copies of the codifferent and $L$ copies of the ideal imposing
simple zeros at all doublets. The latter has mean slope
$\ge-3d_K+o(1)$ as the zeros cost at most $2d_K$. By Lemma~\ref{spread},
its least slope is therefore $\ge-4+o(1)$, while the greatest
slope of the codifferent is $\le1+o(1)$. The same two bounds
hold for the slopes of $F_i$ by inclusion.

Each successive projection in part $i$ lies in $J_i$. Thus
$F_i$ at its normalized rank bounds its normalized log reciprocal
covolume up to $o(1)$. By concavity the average is bounded by
$F_i(w_i)+o(1)$. In the kernel we may replace $w_0$ by $w_0'$
at negligible cost in the total average, by the slope bounds
and the second assertion of Lemma~\ref{lem:rankcomparison}.

When both parts occur, we may use the common rank
$w=(1-p_0)w_1+p_0w_0'$. In fact, $F_1-F_0$ is nondecreasing
since $J_0\subseteq J_1$, and $w_1\le w$ by~\eqref{order}.
Applying concavity to $F_0$ gives
\[
 (1-p_0)F_1(w_1)+p_0F_0(w_0')
 \le F_0(w)+(1-p_0)(F_1-F_0)(w).
\]
If only one part occurs, we use its own mean rank.

For the quadratic bound we apply Lemma~\ref{sc:main} to
vectors attaining the first $wnL$
minima, using evaluation at the ordered roots in a common normal
extension. At retained places this is integrally invertible.
The remaining denominators and the archimedean norms cost $o(1)$ by the height
bound $O_F((\log H)/n)+O_n(1)$ for power basis products.
An order $j$ costs $j[p]$ from $q$ embeddings of valuation
$\ge-j/q$. Averaging first over partners then over embeddings
as in Section~\ref{sss:branches}, separately for marked and
unmarked parts, gives the ideal bound $D(B+2ig)+o(1)$ per
evaluation. Thus $F_i(w)/D\le(B+2ig)w-w^2+o(1)$ since
$d_K\ge D$, also between ranks by concavity of the bound.

For the linear bounds we first relax the negative orders to
zero in $J_0$ and denote the resulting lattice by $J_0^+$.
Conjugation identifies the trace dual for
$\tr_{K/\Q}(x^{\mathsf T}y)$ with the Euclidean dual.
Opposite minima of $J_0^+$ and its dual have product
$\asymp_{nL}1$ (cf.~\cite{Ban}). Indeed, each product is at
least one since spaces of dimensions summing to $nL+1$
cannot be orthogonal, and all together multiply to
$O_{nL}(1)$ by Minkowski's second theorem. Summing logarithms
over the last fraction $1-w$ of the minima of $J_0^+$ and
counting the allowed poles gives
\[
 F_0(w)\le F_{J_0^+}(1)+F_{(J_0^+)^\vee}(1-w)+o(1),
 \qquad F_{J_0^+}(1)\le-d_K+DB^\ast+o(1).
\]

In evaluation coordinates on a $q$-cycle, duality replaces
order $j$ by $q-1-j$, since the different has order $q-1$.
The coordinate change on the dual is the inverse transpose
of that on the lattice. In both $J_1$ and $(J_0^+)^\vee$ we
allow the codifferent at all doublets, retaining the restrictions
on those on $F$ only when using one group and both prices.
Now the fractional ideal on each cycle is the same for every
ordering. Since both coordinate changes are integrally invertible
at the retained primes, they preserve these direct sums.
Each relaxed lattice is therefore $L$ copies of a lattice
$J\subset K$ in the power basis. We consider one copy.

Applying $C_f$ to vectors attaining its minima gives independent
integral polynomials with coefficient exponents $\le1-\mu_J+o(1)$,
in the range of Lemma~\ref{lem:priced} by the slope bounds.
For $v\in J$ and a cycle $C$ of length $q$, mean $z_C$, and
allowed order $j_C$, we put $f_C=\prod_{\gamma\in C}(X-\gamma)$. Then
\[
 -C_f(v)=\sum_C (f/f_C)\,\tr_C\bigl(v_\gamma f_C/(X-\gamma)\bigr).
\]
The trace polynomial is integral by the codifferent bound.
In powers of $X-z_C$, its coefficient of degree $q-1-i$
vanishes modulo $p$ for $i>j_C$, since each term has valuation
at least $(i-j_C)/q>0$. Hence it is divisible modulo $p$ by
$(X-z_C)^{q-1-j_C}$, even for $j_C=-1$. These multiplicities
add at coincidences, since $f_C\equiv(X-z_C)^q\bmod p$.

For an unmarked cycle of length $q\ge3$, the two multiplicities
are therefore $2\nu_q-j,j$. By~\eqref{eq:priced}
the slopes of $P_{k,c}$ as a function of $k$ are between zero
and one. Consequently $-P_{2\nu_q-j,\nu_q c_3}(w)$ and
$j-P_{j,\nu_q c_3}(1-w)$ are nondecreasing in $j$. We may therefore replace $j$ in both estimates by its
fractional upper bound above. At this enlarged value of $j$,
both $2\nu_q-j$ and $j$ are at least $2\nu_q/3$ when $Z=0$
in lexicographic order.
Homogeneity of $P_{k,c}$ in $(k,c)$ now gives the terms in $l$.
Similarly, in the case of one group and both prices, a class
of $k$ unmarked doublets on $F$ has multiplicities
$k(1-V_1),k(V_1)_+$ and price $kc_2/2$, giving the terms in $u$.

Lemma~\ref{lem:priced} gives $F_1(w)\le w-DA(w)+o(1)$ and
$F_0(w)\le-d_K+DB^\ast+1-w-DC(1-w)+o(1)$. Dividing by $D$
gives the linear bounds by $1/D=1+\delta$ and $d_K\ge D$.

It remains to average the better estimate for each lattice at
this common rank. For fixed parameters, the conditioning in
Section~\ref{sss:ranks} specifies only boundedly many entries
per block. Thus by sampling without replacement $p_0$ tends to
$1-t$ for each fixed pattern, as in Section~\ref{sss:comparison}.
There are now only finitely many signs and tests, so we may pass
to uniform $t$ as in~\eqref{ex:signs}.
Proposition~\ref{countprop} therefore gives~\eqref{eq:twobounds}
as in Section~\ref{sec:pricing}. Its $H$ term costs at most
$1/n$ in $\chi$. Only grade order fixes the priced marks at cost
$\kappa$, since lexicographic order uses them only in the determinant.
\end{proof}

We first settle the range $0<D\le1/2$. We take one
group in grade order without priced marks. Keeping only the
quadratic bounds and maximizing over $w\ge0$ gives
$\chi_0\le\mathbb E(gt+\lambda/2+sV_1)_+^2$. The right side is
convex in $g,\lambda,s,h$ and has values $1/3,1/4,1/2,0$ at
the respective vertices of the simplex. Thus $D\chi_0\le1/4$.
Henceforth we may assume $D>1/2$ in the limit. We then have
$0\le\delta\le1$, and may divide the branches into groups as
in Section~\ref{sss:branches}.

\subsection{Correspondences of large weight}\label{frames}

In Section~\ref{finish}, we shall divide the branches of $F$
into three groups. We first deal with a branch which contributes
more than a third of $s_0$ and might therefore prevent such a
division into groups of comparable weight. It belongs to a
correspondence with few distinct iterates. In place of the
distinguished line at $X$ we use the span of the lines at
these iterates. The same estimate will also settle the case
$h\ge s/2$.

\begin{proposition}\label{fr:reduce}
We have $D\chi_0\le1/4$ if $h\ge s/2$ or if the contribution of
any one branch to $s_0$ exceeds $s_0/3$.
\end{proposition}

\begin{proof}
We first suppose that a branch of a rational irreducible factor
$C$ of $F$ contributes more than $s_0/3$ to $s_0$. In grade
order we shall remove the poles at both ends of every $C$-edge
between listed doublets at negligible cost. To apply the two
estimates of Section~\ref{sec:twobounds} to the remaining poles,
we shall count each lone listed doublet paired on $F$ together
with a Frobenius orbit of its partners.

Since the branches of $C$ have equal weight, we have
$\deg_Y C\le2$. The transpose contributes equally by symmetry
on complete classes. If $\deg_Y C=2$, then $C$ alone accounts
for more than $2s_0/3$, so it must coincide with its transpose,
giving a symmetric correspondence of bidegree $(2,2)$.
If $\deg_Y C=1$, then $C$ is the graph of a rational function
$\phi$. Its graph and transpose again account together for
more than $2s_0/3$ unless they coincide, i.e., unless $\phi$
is an involution. In this case they account for more than $s_0/3$.

We fix a small $\eta>0$ before choosing the number $\ell$ of
blocks, as in Section~\ref{sec:pricing}. Over $\overline{\Q(X)}$,
let $S_i$ consist of $X$ and the
vertices reached in at most $i$ forward steps along $C$.
Each step adds at most two vertices. For a graph we merely
iterate $\phi$, and for a symmetric $(2,2)$ correspondence
each of the two paths has at most one continuation without
backtracking. Thus for $N=\lceil 2/\eta\rceil$ we have
\[
 r=|S_N|,\qquad r'=|S_{N+1}|\le(1+\eta)r,
\]
since either growth has stopped or $r\ge N+1$. For an involution
we take $N=1$.

These sets are defined by bounded equations. Starting with
$\mathcal D_0=Y-X$, we obtain $\mathcal D_{i+1}$ as the primitive squarefree part of
$\mathcal D_i\Res_T(\mathcal D_i(X,T),C(T,Y))$, removing factors in $X$ alone.
No branch is constant, since each vertex is transcendental.
By~\eqref{normbound}, we omit zeros of the leading coefficients,
the resultants with either partial and the resultants of
$\mathcal D_i(X,T)$ with the leading coefficient and discriminant of
$C(T,Y)$ in $Y$. Thus for each branch $\theta$ of $C$,
\[
 S_N(X)\cup S_N(\theta(X))\subseteq S_{N+1}(X)
\]
also on reduction, with the vertices varying analytically with
unit derivative by Hensel's lemma.

We now use the tensor product of Section~\ref{exterior} with
$\ell=\lceil\eta^{-1/2}\rceil$ blocks of length $b$. In each
block we distinguish the span of $v_b(t)$ for $t\in S_N(X)$,
taking exterior degree $\lfloor\rho b\rfloor$ with $\rho=1/(2r)$.
The expected number of distinguished entries is asymptotic to
$\ell/2$. Passing to $S_{N+1}$ adds at most $\eta\ell/2$ in
expectation. Thus the larger span contains the two spans we
wish to compare, at the expense of only a small increase in
the expected grade.

The first $r$ rows give an invertible matrix on this span
by the Vandermonde formula. We keep these rows and use $Y^j\mathcal D_N(\alpha,Y)$, $0\le j<b-r$, for the rest. The
latter vanish there and are an invertible combination of the graph
rows $(-M,I)$ locally. Minors have degree $O_{\eta,F}(\ell b)$
in $\alpha$ and log height $O_{\eta,F}((\ell b/n)\log H)+O_n(1)$,
so we take $b/n$ small. For either set, Hermite interpolation on
$v_b(t),t'v_b'(t)$ gives full rank of the graph derivative for
$b\ge2r'$. Hence Section~\ref{sec:long} applies.

At grade $k$, we take roots $x,y$ of two listed doublets on
$C$ modulo $p$. We write $y=\theta(x_*)$ locally with $x_*$ reducing
to $x$, choosing signs so that the coefficients of $\pi$ in $x$
and $x_*$ have nonzero sum modulo $p$. The earlier projections
require in $dx,dy$ at least
$k$ entries from the spans for $S_N(x),S_N(y)$, hence also
for $S_{N+1}(x),S_{N+1}(x_*)$. Since $dx_*$ is a unit times
$dy$, every projection $\Pi$ below grade $k$ for the larger
spaces satisfies $\Pi(x)dx=\Pi(x_*)dx_*=0$. Since both partial
derivatives are units at the reduced pair, $C(x,y)$ and
$F(x,y)$ are each a unit times $\Delta=x-x_*$ on this branch.
Thus the product over distinct roots in Section~\ref{sec:solo}
bounds the order of $\Delta$ as before. We apply~\eqref{logtest}
to $\Delta$, using the inverse branch of $C$ on a finite
\'etale cover as in that section. Lemma~\ref{lem:contact} gives
$\Pi(z)P=\Pi'(z)P=0$ on reduction
at the mean $z$ of $x$.

Applying Lemma~\ref{ex:boolean} with exponent two to the input
as in Section~\ref{sec:long}, we may require grade $k$ of $P$
for the larger span to vanish at relative cost
$O(\ell^{-1/2})+o(1)$ summed over grades, since $\rho\ell r'\ge\ell/2$.
On reduction, both smaller spans lie in this same larger span.
In a basis adapted to either inclusion, any surviving monomial
of grade $k$ for the smaller span uses an extra position.
Their total proportion is at most $\eta\ell/2$ by our choice
of $\rho$. The two spans in each inclusion are defined over the
residue field of the corresponding pair, so only the conjugate
pairs need be counted. Since each prime has $O_M(1)$ edges,
we may require these terms to vanish at both ends at negligible
cost as $\eta\to0$. This removes both poles by~\eqref{fourier2}.

We must also adapt the test for passing pairs to the new spans.
For pairs $(z,w)$ across classes or from lone listed doublets
without a partner on $F$, we test all $(z,t)$ with $t\in S_N(w)$
by the variant at the end of Section~\ref{cover}, including
transposes and conjugates. A failure lets us mark $z$ and remove
its pole at negligible cost. Thus each surviving doublet in these tests
has a passing partner, even if its partner's pole was removed.

For an involution we put $L(X,Y)=\Res_T(F(X,T),\mathcal D_N(T,Y))$,
and otherwise we put $L=1$. This extra factor will distinguish
the partners on $F$ from the pairs just tested. We may suppose
$\mathcal D_N(z,t)L(z,t)$ is a unit on every tested pair. Otherwise the
resultant of $\mathcal D_N(X,Y)L(X,Y)$ and $\mathcal D_N(W,Y)$ in $Y$ vanishes
at $(z,w)$ on reduction. This is a nonzero bounded equation
in $X,W$, so we may omit these primes by Section~\ref{sec:pricing}
since the pairs lie off $F$.

Consequently the two spans at $z,w$ are disjoint by Vandermonde.
On reduction $P$ requires at least $k$ entries from each. Thus
after projection at $z$ we still need at least $k$ entries from
the partner columns $\mathcal D_N(z,t)v_{b-r}(t)$. In each quotient block
we distinguish the $r$ rows $Y^jL(\alpha,Y)\aux(\alpha,Y)$,
$0\le j<r$, with $\aux$ from Proposition~\ref{cv:test}.
We use their leading coefficients as pivots, omitting primes
where they are nonunits by~\eqref{normbound}. They give a Vandermonde matrix on these
columns up to units. By triangularity a pole therefore requires
at least $k$ distinguished quotient entries.

For an involution, a survivor in $s_0$ has a partner on $F$
in a disjoint $\phi$-orbit. The factor $L$ makes the distinguished
rows vanish on both partner columns. The rows $1,Y$ are
invertible on these columns and available since $\deg_Y L\ge2$.

We project by decreasing distinguished count and, for an involution,
then by decreasing count from $1,Y$. We break ties lexicographically
by these patterns, then by the original distinguished entries
and finally by the indicators of ordinary entries. For an
involution a surviving pole from $s_0$ requires this second count to be
at least $k$. For other correspondences we allow all surviving
poles from $s_0$.

To compare ranks as in Section~\ref{sss:ranks}, we impose
the conditions on the partner subspaces before the successive
projections, and the scalar bounds elsewhere. When we replace
$\aux$ by a short generator $\auxp$, each distinguished row
vanishes on the required partner columns by the test or by $L$.
Its cleared product with an ordinary basis vector therefore
preserves these conditions under the product rule. Clearing
pivots costs $O_{\eta,F}(\eps)+o(1)$ for $r$ changed rows per
block. Rational linearity gives the action with $\aux$ on
passing to the next span. Membership in the image requires
that the sum of the distinguished quotient counts be at least
$k$. This is an increasing condition, so~\eqref{order} applies
with $d_0=\ell r$.

For fixed $\eta$, sampling without replacement as $b$ grows
gives independent limiting indicators of bias $\rho$ for the
first $r$ positions, the $r$ distinguished quotient positions
and, for an involution, the two further positions in each block.
Since $r=2$ for an involution, the grade and subsequent counts
thus have independent $\operatorname{Bin}(\ell r,\rho)$ laws.
Given the grade, each test succeeds independently with probability
$t$ equal to the upper tail at that grade. We take $b/n$, $\eps$
and $\omega$ successively small. As $\eta\to0$, $t$ becomes
uniform since $\ell r\rho(1-\rho)\ge\ell/4$.

It remains to account for lone listed doublets paired on $F$.
Each is fixed by Frobenius, since it is the only listed
doublet at its prime. We combine it with one Frobenius orbit
of partners on $F$ of even lengths $q_i$ in a single item of
normalized cycle weight $\nu_*[p]'$, where
$\nu_*=(1+\sum_i(q_i-1))/2$.
By~\eqref{longlist} each partner has order at most $(q_i-2)/2$,
including order zero for an unlisted doublet. Thus, even allowing
the listed pole in both image and kernel, we may use the common
upper bound $j=1+\sum_i(q_i-2)/2\le \nu_*$ for the total pole
order. Since $\nu_*$ may be a
half-integer, we first apply Lemma~\ref{lem:priced} with
the integral multiplicities $2\nu_*-j$ and $j$ in the image
and dual estimates, respectively. Only then do we increase
$j$ to $\nu_*$ by the monotonicity proved in
Section~\ref{sec:twobounds}. A mark at any of these means removes all the poles
by~\eqref{ex:means} and Frobenius conjugacy. We now apply
the marking procedure of Section~\ref{sec:pricing} to the new
list of items, giving this item price $\nu_* c_3$. We count the
remaining unlisted doublets as marked at full price and apply
$C_f$ in the original coordinates.

For the remainder of this proof, we let $g$ denote the new
passing weight, $l,m$ the unmarked and marked weights counted
with the longer cycles, and
$a=1-g-l-m$ the rest, including doublets whose poles were
removed. Let $R'$ be the part of $a$ on which we allow poles. For an
involution $R'=RI$ with $I$ the indicator of the second test
of conditional mean $t$, and $R$ the surviving weight from
$s_0$. Otherwise $R'=R/2$ with $R$ twice the surviving weight.
We retained at most $2s_0/3$ and $s_0/3$, respectively, so
$R\le2s_0/3\le2a/3$.

The same estimates cover $h\ge s/2$ directly, without
enlarging the distinguished spaces. In Proposition~\ref{caps}
we take one group in grade order, leave the doublets unpriced
(so $v=0$), and relax negative orders to zero. Then $a=h+s$
and $R'=s(V_1)_+=RI$ with $R=s\le2a/3$.

For $a\ge1/2$ the quadratic bounds alone suffice. Without priced
marks and with $R$ increased to $2a/3$, they give
\[
 \chi_0\le\mathbb E((1-a-g)/2+R'+gt)^2
 \le\mathbb E(2aI/3+(1-a)t)^2
 =\frac{2+(1-a)^2}9\le\frac14 .
\]
For the second inequality we keep the mean fixed. The variance
increases on replacing constant $R'$ by $RI$ and increasing $g$
to $1-a$, since $\mathbb E(tI)=1/3$.

For $a\le1/2$, we take $c_3=1/4$. Repeating the proof of
Proposition~\ref{caps} with the above items and bounds on
the orders, we may take $B=B^\ast=l+2R'$, $A=C=lP_{1,1/4}$
and $\kappa\le m/4$.
By convexity,
$P_{1,1/4}(w)+P_{1,1/4}(1-w)\ge2P_{1,1/4}(1/2)=1/2$.
Thus the two linear bounds have sum at most $\delta+l/2+2R'$.
Pairing them with weight $q=\min(t,1-t)$ as in
Section~\ref{sss:passing}, maximizing the remaining quadratic
and using $\mathbb E q=1/4$, we obtain
\[
 \chi_0-\delta/4\le m/4+\mathbb E\{q(l/2+2R')
       +(1-2q)(l/2+R'+g\mathbf1_{\{t>1/2\}})^2\}.
\]
Here we may increase $R$. Integrating on the two halves using
$\mathbb E(I\mid t)=t$ and substituting $l=1-a-g-m$ gives
for $R'=RI$
\begin{equation}\label{fr:bound}
\begin{split}
8(\chi_0-\delta/4)-2\le{}&4R-3a+(a-R)^2+R^2\\
 &-g(1-g-4R/3)-m(l+g+2R-a).
\end{split}
\end{equation}
Taking $R'=R/2$ only improves the bound on $\chi_0$, by $R^2/8+Rg/6$.
In deriving~\eqref{fr:bound} for $a\le1/2$, we have not yet
used $R\le2a/3$. We now increase $R$ to $2a/3$. Both subtracted terms are nonnegative since
$g\le1-a$. The rest is $a(5a-3)/9\le0$.
\end{proof}

\subsection{Completion of the proof of Theorem~\ref{main}(a)}\label{finish}

By Section~\ref{sec:twobounds} and Proposition~\ref{fr:reduce}, it remains to
prove $\chi_0-\delta/4\le1/4$ when $0\le\delta\le1$, $h\le s/2$
and no branch contributes more than $s_0/3$ to $s_0$.
We treat the ranges near $\lambda=1$ and $g=1$ directly
and use a finite calculation in the intervening range.

\subsubsection{The ranges near \texorpdfstring{$\lambda=1$ and $g=1$}{lambda=1 and g=1}}\label{sss:edges}

For $\lambda\ge13/16$, we put $a=s+h$, so $g+a\le3/16$.
If $g\ge2a$, we again take one group in grade order, leave
the doublets unpriced ($v=0$), and relax negative orders to
zero. We may now use~\eqref{fr:bound} with $R=s$ increased to $a$.
Since $1-g-4a/3\ge3/4$, we obtain
$8(\chi_0-\delta/4)-2\le a+a^2-3g/4\le0$.

For $g\le2a$, we take one group in grade order without priced marks
and use the quadratic bounds alone.
Then $\chi_0\le\mathbb E(gt+\lambda/2+sV_1)^2$. The quantity squared
has mean $(1-a)/2$ and differs from it by at most
$g/2+s\le\min(2a,3/16)$. Thus $\chi_0\le(1-a)^2/4+3a/8\le1/4$.

We next suppose that $W=1-g\le3/16$. We take $c_3=3/16$ and
$c_2=7/16$. As in Section~\ref{sss:passing}, we pair the linear
bounds in~\eqref{eq:twobounds} with weight $q=\min(t,1-t)$.
Since $\int_0^1 q\,dt=1/4$, we obtain
\begin{equation}\label{fn:small}
\begin{split}
 \chi_0-\delta/4\le\kappa+\mathbb E\max_{0\le w\le1}
 \Big\{&q\big(B^\ast-A(w)-C(1-w)\big)\\
 &+(1-2q)\big((B+2g\mathbf1_{\{t>1/2\}})w-w^2\big)\Big\}.
\end{split}
\end{equation}
We fix the order, the grouping, and the proportions within $W$,
including the marks. The right side is convex in $W$, being an
average of maxima of affine functions. At $W=0$ it equals $1/4$ by Section~\ref{sss:passing}.
We may therefore choose the order and grouping at $W=3/16$
and use that choice throughout the segment. In passing to this
endpoint we scale all weights other than $g$ by the same factor.
All the homogeneous inequalities among them persist, and the
constraint $s_1\le1/2$ follows from $s_1\le W$. We shall check
the endpoint for all such proportions, whether or not they
arise from a polynomial.

\subsubsection{The remaining range}\label{sss:remaining}

There are two advantages which we cannot in general obtain
simultaneously. By taking all the branches in one group, we
retain the contribution of the unmarked doublets to $A$ and $C$.
By dividing the branches among three groups, we can reduce
the variance of their contribution to $B$ for fixed $t$.
We shall use the better of the two estimates.

To keep the three weights close, we assign the positive
contributions to $s_0$ in decreasing order, each to a group
of least weight. The resulting totals $a_1\le a_2\le a_3$
satisfy $a_3-a_1\le s_0/4$. In fact, if $a_3>s_0/3$,
its last contribution was at most the fourth largest, hence
at most $s_0/4$, and the group was then a smallest one.

We add the contributions to $s_1$, assigning new branches
arbitrarily. The resulting group weights $b_j$ satisfy
\begin{equation}\label{variance}
 \left(\frac32\sum_{j=1}^3(b_j-s/3)^2\right)^{1/2}
       \le R_3:=s_0/4+s_1 .
\end{equation}
Before adding $s_1$, the square on the left was
$(a_3-a_1)^2-(a_2-a_1)(a_3-a_2)$. By the triangle inequality,
each addition increases the norm by at most the weight added.

We state the remaining numerical inequality separately. In row~0
we bound the right side of~\eqref{fn:small}, and in rows~1 and~2
we bound the right side of~\eqref{eq:twobounds} less $\delta/4$.
No arithmetic hypotheses on the weights are needed.

\begin{lemma}\label{num}
Let $l,m,s,v,h,\delta,s_1,\beta$ be nonnegative real numbers. Put
$\lambda=l+m$, $W=\lambda+s+h$, $g=1-W$, and suppose that
\[
\begin{gathered}
 3/16\le W\le 1,\quad \lambda\le13/16,\quad h\le s/2,\quad
 \delta\le1,\quad v\le s,\quad \beta\le m,\\
 s_1\le\min(s,1/2),\qquad 3s_1\le\lambda+2\beta .
\end{gathered}
\]
For each row of the following table we use the prices and
numbers $r$ of groups indicated. In the last row we require
$v=0$ and omit the terms involving $c_2$.
\[
\begin{array}{ccccc}
\toprule
 &\text{range}&c_3&c_2&r\\
\midrule
 0&W=3/16 & 3/16 & 7/16 &1,\ 3\\
 1&s\le3/8,\ \lambda\le1/4 & 3/16 & 7/16 &1,\ 3\\
 2&s\ge3/8\ \text{or}\ \lambda\ge1/4 & 1/4&\text{---}&3\\
\bottomrule
\end{array}
\]
For each allowed $r$, let $0\le v_j\le b_j$ with $\sum_{j=1}^r b_j=s$ and
$\sum_{j=1}^r v_j=v$. For $r=3$ we require~\eqref{variance}, i.e.,
\[
 \frac32\sum_{j=1}^3(b_j-s/3)^2\le R_3^2,\qquad
 R_3=(s-s_1)/4+s_1.
\]

Let $t$ be uniform on $[0,1]$. Given $t$, we take independent
$V_1,\ldots,V_r$ with probabilities $(t,0,1-t)$ in grade order
and $(t^2,2t(1-t),(1-t)^2)$ in lexicographic order
for the values $(1,0,-1)$.
We write $\Phi(x)=(x,x_+)$.
In grade order we put
\[
 (B,B^\ast)=\Phi(l)+2\sum_j\{b_j\Phi(V_j)-v_j\Phi((V_j)_+)\},
 \quad\kappa=c_3(m-\beta)+c_2v,\quad k_\pm=1,
\]
and deduct $(3s_1-m-2\beta)_+/5$ from $B$ alone.
In lexicographic order, conditionally on $t$, we take three further
independent Bernoulli variables $I,I',S$ of mean $t$,
independent also of the $V_j$, and put $Z=I+I'-1$, $W_*=(1+I)S-1$. We set
\[
 (B,B^\ast)=\Phi(\lambda(1+Z)+\Delta)
       +2\sum_j b_j\Phi(V_j)+2h\Phi(W_*),\qquad \kappa=0,
\]
where $\Delta$ is any fixed multiple of $I-I'$ with
$|\Delta|\le(\lambda+2\beta)/3$. We take $k_\pm=1\pm Z$
if $Z\ne0$ and $k_\pm=2/3$ otherwise.

We recall from~\eqref{eq:priced} that for $0\le w<1$,
$X=1/(1-w)$ and $y_0 e^{y_0-1}=X$, $y_0\ge1$, we have
\[
 P_{k,c}(w)=\frac1X\min_{y_0\le y\le X}
 \left\{k(X-y)+cy\left(y-1-\log\frac Xy\right)\right\},
 \qquad P_{k,c}(1)=k .
\]
Let
$A(w)=lP_{k_-,c_3}(w)$ and $C(w)=lP_{k_+,c_3}(w)$,
adding $(s-v)P_{2(1-V_1),c_2}(w)$ and
$(s-v)P_{2(V_1)_+,c_2}(w)$, respectively, for $r=1$.
In rows~1 and~2, we put
\[
\begin{aligned}
 U_1(w)&=\min\{(1+\delta)w-A(w),\, (B+2g)w-w^2\},\\
 U_0(w)&=\min\{\delta+B^\ast-(1+\delta)w-C(1-w),\,Bw-w^2\},\\
 U(w)&=tU_1(w)+(1-t)U_0(w)-\delta/4.
\end{aligned}
\]
In row~0, we put $q=\min(t,1-t)$ and
\[
 U(w)=q\{B^\ast-A(w)-C(1-w)\}+
 (1-2q)\{(B+2g\mathbf1_{\{t>1/2\}})w-w^2\}.
\]
Then in each applicable row
\[
 \min_{r,\,\mathrm{order}}\left\{\kappa+
      \mathbb E\max_{0\le w\le1} U(w)\right\}<0.24995.
\]
\end{lemma}

\begin{proof}
We proceed in two steps. We first give quadratic upper bounds in the
weights, valid for all choices of the group weights satisfying
the stated constraints. We then cover the domain by boxes on
each of which one of these bounds, or a convex combination of two
of them, suffices. For each bound, we fix the order and the
number of groups before taking the expectation.

For fixed signs, orientation and test outcome, $\max_w U(w)$
is convex in $t$ on each half of $[0,1]$ as a maximum of
affine functions. We interpolate from above at $t_j=j/64$,
$0\le j\le64$,
before multiplying by probabilities. At each node we fix
$Z$ (zero in grade order) and the counts $a_+,a_0,a_-$
of $1,0,-1$ among the $V_i$. We weight the piecewise linear
function equal to $\mathbf1_{i=j}$ at $t_i$ by the probability
of $Z$ and the multinomial probability of these counts.
Its integral $w_j$ and normalized mean $\mu$ of $t$ follow
by rescaling each interval and using
$\int_0^1 x^i(1-x)^{i'}\,dx=i!\,i'!/(i+i'+1)!$.
We omit zero masses.

At this node the subscripts of all $P$'s are fixed, since the
terms involving $V_1$ in $A,C$ occur only for $r=1$. We use
$P_{2/3,c_3}=(2/3)P_{1,3c_3/2}$. We may replace each subtracted
$P$ by zero or by a supporting line from Section~\ref{sec:pricing},
and each minimum by a convex combination of its entries.

In grade order, writing $B_0$ for $B$ before the deduction and
$c=(3s_1-m-2\beta)/5$, we have $B=\min(B_0,B_0-c)$. Since
$B$ has nonnegative multiplier, we may choose either affine
bound before completing the square. Each is valid on the
entire box even if $c$ changes sign, and changes neither
the variance of $B$ nor the value of $B^\ast$.

We use the same choices for every permutation of the signs,
orientation and test outcome. The resulting upper bound on
$U(w)+\delta/4$ in rows~1 and~2, or on $U(w)$ in row~0, has
the form $\xi+\zeta w-dw^2$. In rows~1 and~2 we include a quadratic
estimate to ensure $d>0$. In row~0 we have $d=1-2q$, except
at $t_j=1/2$, where we add $.012w(1-w)\ge0$ and $\zeta$ is constant.

We write bars for means at the node, averaging also over the
permutations, orientation and test $S$. The random part of $\zeta$
comes solely from $dB$, so $\operatorname{Var}(\zeta)\le
d^2\operatorname{Var}(B)$. For any real $z$ we use $zw\le z_+$
and complete the square in $(\zeta-z)w-dw^2$ to obtain
\begin{equation}\label{fn:cov}
 \mathbb E\max_{0\le w\le1}(\xi+\zeta w-dw^2)
 \le \bar\xi+z_++\frac{(\bar\zeta-z)^2}{4d}+d\mathcal E,
\end{equation}
where $\mathcal E$ is any upper bound for $\operatorname{Var}(B)/4$.

Writing $k=(a_+-a_-)/r$ and $p=a_+/r$, we obtain, before
the deduction in grade order,
\[
\begin{array}{c|cc}
 &\overline B&\overline{B^\ast}\\ \hline
 \text{grade}&l+2ks-2pv&l+2p(s-v)\\
\text{lexicographic}&\lambda(1+Z)+2ks+\big((3+Z)\mu-2\big)h&
 \lambda(1+Z)+2ps+(1+Z)\mu h .
\end{array}
\]
From the first entry in the grade row we subtract $0$ or
$c$ according to the choice already made.
For $r=3$, we write $e=2p-k-k^2$ for the variance of a uniformly
chosen group sign. For $r=1$, we set $e=R_1=0$. We may take
\begin{align*}
 \mathcal E_{\rm gr}&=e(R_r+v/2)^2,\\
 \mathcal E_{\rm lex}&=eR_r^2+
\frac{5+3Z}{2}\mu(1-\mu)h^2
        +\mathbf1_{\{Z=0\}}\left(\frac{\lambda+2\beta}{6}
                       +\frac{\mu h}2\right)^2.
\end{align*}
To see this, for $r=3$ sampling without replacement gives
$\operatorname{Var}(\sum_i d_iV_i)=3e\sum_i(d_i-\bar d)^2/2$.
We apply~\eqref{variance} and the triangle inequality with
$d_i=b_i$ in lexicographic order and $d_i=b_i-v_i/2$ in
grade order, where $(V_i)_+=(1+V_i)/2$. The contribution to the
norm from the vector $(v_i)$ is at most $\sum_i v_i=v$.
In lexicographic order $S$ and $I$ are independent at the node
with means $\mu$ and $(1+Z)/2$, respectively. Given the orientation,
$hW_*$ has variance $h^2(1+I)^2\mu(1-\mu)$, giving the middle
term upon averaging. At $Z=0$ its conditional mean changes by
$\mu h$ between orientations. Combining half this difference
with the bound on $|\Delta|/2$ gives the last term.

We sum~\eqref{fn:cov} with weights $w_j$ and add $\kappa-\delta/4$
in rows~1 and~2, or $\kappa$ in row~0. This gives a quadratic
form in $(1,l,m,s,v,h,\delta,s_1,\beta)$ with $g=1-l-m-s-h$.
We use a grid of $2048$ intervals only to choose supporting
lines and convex combinations. The resulting estimates hold
for every $w\in[0,1]$. We complete
the square in $w-w_0$ at a trial rank $w_0$, taking $z=0$ unless
$w_0$ is an endpoint, and $zw_0=z_+$ in all cases. This gives
exactly~\eqref{fn:cov}.

On each box we rescale the varying coordinates to $[-1,1]$.
We bound diagonal and mixed terms by the positive parts and
absolute values of their coefficients, respectively. The resulting
affine bound, or a convex combination of two such bounds, has
maximum equal to the constant plus the sum of the absolute
values of the linear coefficients. Until interval arithmetic
certifies the desired bound we try further bounds or bisect
a longest side. In row~2 we enlarge the range $\lambda\ge1/4$
to $\max(l,m)\ge1/8$.

Before testing a box we narrow it using the linear constraints
in the lemma. Its endpoints on entry are multiples of $2^{-36}$,
as checked in the program. Each of three passes through the
constraints introduces at most one more binary place, so the
dyadic additions, subtractions, and halvings are exact. We round
the upper bound $(l+m+2\beta)/3$ for $s_1$ up to a multiple
of $2^{-12}$. The division is exact if the quotient lies on
this grid. Otherwise its distance from the grid is at least
$2^{-39}/3$, greater than the rounding error.

For the interval operations we use IEEE binary64 arithmetic
with rounding to nearest. We replace each computed upper
endpoint $x$ by $(x+2^{-50}|x|)+2^{-990}$, and treat lower
endpoints by negation. The two additional terms cover rounding
error and underflow, respectively. For the supporting lines we
use $e^{-x}\le(\sum_{i=0}^{32}x^i/i!)^{-1}$ for $x\ge0$.
The numerical search affects only which bounds we try.
We check the validity of the supporting lines and the resulting
bounds by interval arithmetic.

For each row we give the number of boxes tested after narrowing
and the largest bound used to accept a box, rounded upwards to
ten decimal places.
\[
\begin{array}{crr}
\toprule
\text{Row}&\text{Boxes tested}&\text{Largest upper endpoint}\\
\midrule
0&1{,}301&0.2474997326\\
1&81{,}873&0.2499499990\\
2&8{,}840&0.2497999432\\
\bottomrule
\end{array}
\]
All three bounds are less than $0.24995$.

The complete C++ program follows \verb|\end|\verb|{document}|
in the \LaTeX{} source of this paper. To reproduce the calculation,
one may copy the lines following that command into \texttt{check.cpp}
and run
\begingroup
\small
\begin{verbatim}
clang++ -std=c++20 -O3 -fno-fast-math -ffp-contract=off check.cpp -o check
./check
\end{verbatim}
\endgroup
The program requires no input files. It prints the row, the
numbers of boxes tested and quadratic forms constructed, and
the largest upper bound. The choice of trial estimates, and
hence the subdivision, may vary with the compiler.
\end{proof}

We now apply Lemma~\ref{num}, using the same marks in both
orders for each price choice. We take all branches together
for $r=1$ and use~\eqref{variance} for $r=3$. In either case
$0\le v_j\le b_j$ and $\sum_jv_j=v$. The other constraints
follow from Section~\ref{sec:pricing} and the preceding reductions.
Row~0 bounds~\eqref{fn:small} at $W=3/16$ and hence gives
\eqref{target} by convexity for $W\le3/16$. In the remaining
range, rows~1 and~2 give~\eqref{target} directly by
Proposition~\ref{caps}, leaving doublets unpriced in row~2.

Finally, since $\chi=\tau+D\chi_0$, $D(1+\delta)=1$ and
$\tau\le1/M+o(1)$, we have $\chi\le1/4+1/M+o(1)$. Letting
$M\to\infty$ proves Theorem~\ref{main}(a).

\pdfbookmark[3]{Non-monic polynomials with alternating Galois group}{rem2}
\begin{remark}\label{rm:altnon}\normalfont
We sketch the changes for a primitive non-monic polynomial
$f$. We fix $a_0$ as in Remark~\ref{rm:squarenon}. Omitting the primes $p\mid a_0$
costs at most $1/n$ in $\chi$. In~\eqref{normbound} the integer
$a_0^b\N_{K/\Q}G(\alpha)$ satisfies the same bound by Mahler's
inequality. We clear products over pairs similarly, using the
degree in each root. We still have
$h(\alpha)\le(\log H+O_n(1))/n$.

At $p\mid a_0$, we put $I=\OO_K+\alpha\OO_K$. Cleared exterior
minors of degree $d=o(n)$ take integral input into $I^d$.
Thus requiring integral output costs at most
$(d+1)\log|a_0|/(n\log H)=o(1)$. In defining $A_i$ in
Section~\ref{sec:regroup}, we allow $I^{id}$ at these primes in place
of integral input, choosing $d$ to bound also the degrees of the
cleared operators and $\eta_0\ge d/n$. Each operator then takes
the $i$th lattice into the next, and intersecting back with the
original lattice costs at most $id/n\le i\eta_0=o(1)$, also in
Section~\ref{frames}.

The lattices to which we apply Lemma~\ref{spread} are
$\OO_K$-stable, so we
may use the $\beta_i$ of Remark~\ref{rm:squarenon}. The square of the embedding
determinant of $1,\beta_1,\ldots,\beta_{n-1}$ is $\disc f$, so
$D_K$ still divides $\disc f$. We obtain the asserted bound by
summing over $a_0$ and the content.
\end{remark}

\section{The \texorpdfstring{$p$}{p}-adic determinant method}\label{sec:determinants}

In this and the next section, we prove that, for each fixed
$0<\vartheta<1/4$, we have
\[
               N_n(G,H)\ll_{n,\vartheta} H^{1+3\vartheta+o(1)}
\]
for all sufficiently large $n$ and all primitive $G\ne A_n,S_n$.
Here $o(1)$ tends to zero with $n$ for fixed $\vartheta$. We allow
implied constants and degree bounds to depend on $n,\vartheta$.
By the degree of a reducible set we mean the sum of the degrees
of its components. We shall say that a step in the count has
{\it cost} $c$ if it introduces a factor of $O(H^c)$.

We use Heath-Brown's $p$-adic version~\cite{HB} of the
determinant method of Bombieri and Pila~\cite{BP}. As in
Salberger~\cite[Section~2]{Salberger}, we combine the divisibility
conditions on a single determinant at several primes. In our
application we choose these primes successively, sorting our
polynomials into congruence classes at each step. On a variety of dimension
$b$, recording the coefficients modulo a prime of size $H^\rho$
costs $b\rho$. Within each class, we obtain further equations
among the roots. In this way, the first congruence reduces the
cost of imposing the next one, and so on.

In Section~\ref{prim:section}, we show how to reduce the
dimension before imposing even the first congruence. We then
give three determinant estimates governing the choice of primes.
In Section~\ref{terminal}, we prove Proposition~\ref{last},
which completes the count once the dimension is bounded
independently of $n$. In Section~\ref{sec:actions}, we use the
action of $G$ to pass from the first dimension bound to the last.

\subsection{Relations among the roots}\label{prim:section}

We order the roots $\alpha_i$ of each $f$ counted by $N_n(G,H)$ so
that $G$ acts on their positions. We write $K=\Q(\alpha_1)$ and
$D_K=|\disc K|$. By Mar\'oti~\cite[Theorem~1.1]{Maroti}, either
$\log|G|\ll(\log n)^2$ or
\begin{equation}\label{prodact}
 (A_a)^r\le G\le S_a\wr S_r,\qquad n=\binom aj^r,\qquad
 j\le a/2,\quad m=rj\ge2,
\end{equation}
on $r$-tuples of $j$-subsets of $r$ alphabets of size $a$.

Suppose $D_K\le H^{1000/\vartheta}$. At each active prime its
exponent is the index of an inertia generator. Hence
\[
 [L(f):\OO_K]=P_0\le D_K^{1/\ind(G)}
   \le H^{1000/(\vartheta\lfloor\sqrt n\rfloor)}
\]
by~\cite[Theorem~12]{B}. A nonzero difference $u$ in one coset
satisfies $1\le|\N_{K/\Q}u|\le (\prod_i B_i)\|u\|^n\ll H\|u\|^n$.
Packing balls of half the resulting separation $\gg_n H^{-1/n}$
gives $O_n(H)$ short vectors per coset. Proposition~\ref{countprop}
with $\eps=1/n$ thus gives cost $1+o(1)$.

For larger $D_K$, we shall generally begin with a congruence
modulo a prime of size $H^{(2+o(1))/n}$. To bring its cost down from nearly
$2$ to nearly $1$, we first use ramification to halve the dimension.

\begin{lemma}\label{firsteq}
The coefficient vectors of all $f$ counted by $N_n(G,H)$ with
$D_K>H^{1000/\vartheta}$ lie on an algebraic set independent of $H$
of dimension less than $\lceil(1/2+\vartheta)n\rceil$.
\end{lemma}
\begin{proof}
We fix a set $I$ of $\lceil(1/2+\vartheta)n\rceil$ positions. We seek
a fixed nonzero polynomial $P$ in the $X_i$, $i\in I$, of individual
degrees at most $L=100$, highly divisible at the roots for many
choices of inertia.

The number of elements of $G$ moving precisely $s>0$ positions is at most $\exp(o(s))$.
To see this, we have $s\ge\lfloor\sqrt n\rfloor$ by~\cite[Theorem~12]{B}, and even in~\eqref{prodact}
with $m\ge3$ we have $m\le\log_2 n$, $a\le jn^{1/m}$ and
$\log|G|\ll n^{1/3}(\log n)^3$. For $m=2$, moving $k$ letters
moves at least $k(a-k/2-1)$ unordered pairs or $ak/2$ array
entries, counting both alphabets when preserved. There are at
most $(2a)^k$ such permutations. Interchange fixes at most $a$
entries, so $\log|G|=O(a\log a)=o(s)$ in this case too.

For $g$ moving $s$ positions we put $m_g=|I\cap\operatorname{supp}(g)|$.
In each cycle of length $q>1$ we retain its $h$ positions in $I$
if $h\ge\max(2,q/2)$. The number $b$ retained satisfies
$b\ge2m_g-s$, by summing $2h-q$ over the cycles.
We impose conditions only for $b\ge\vartheta s$.

We write $e=\ord(g)$ and choose a primitive $e$th root of unity $\zeta$.
We number the positions of each retained cycle in cyclic order and
write $X_i=\sum_{j=0}^{q-1}\zeta^{ije/q}Y_j$. In the space of
linear forms in the $h$ retained variables we take a basis over
$\Q(\zeta)$ with coefficients in $\Z[\zeta]$, beginning with a basis of the
subspace cancelling the $Y_j$ for $j<q/8$. We mark these initial
forms, which constitute at least half the basis since $\lceil q/8\rceil\le h/2$.

If $g$ generates inertia at a place over $p>n$, we choose $\zeta$
lifting its character on a uniformizer. At $X_i=\alpha_i$ the
$Y_j$ are integral there since $p\nmid q$. Comparing leading
residues in $g(Y_j)=\zeta^{ej/q}Y_j$ gives $v(Y_j)\ge j/q$,
with $v(p)=1$. Thus every marked form has valuation at least $1/8$.

We now require every monomial of $P$ in the new coordinates to have
degree at least $b$ in the marked forms together. Forbidden
monomials have fewer than $\binom{2b}b$ possible marked parts,
and degree at most $Lb$ in the at most $b/2$ unmarked transformed
variables. Thus the relative codimension is at most
\[
 \left(\frac4{L+1}\right)^b
 \binom{Lb+\lfloor b/2\rfloor}{\lfloor b/2\rfloor}
 \le\left(\frac{4\sqrt{\mathrm e(2L+1)}}{L+1}\right)^b<.93^b.
\]
We include all conjugate bases, of which there are at most $e\le s^{\sqrt{2s}}$
by counting distinct cycle lengths. The sum of relative codimensions
is at most $\sum_{s\ge\lfloor\sqrt n\rfloor}\exp(o(s))(.93)^{\vartheta s}<1$.
By Galois descent we may choose a nonzero rational $P$ and clear
denominators in all coordinate systems.

Let $M_f$ be the splitting field of $f$ and
$\boldsymbol\alpha_I=(\alpha_i)_{i\in I}$. At every place of
$M_f$ over a ramified $p>n$ we thus have
$8v(P(\boldsymbol\alpha_I))\ge b-\vartheta s\ge2m_g-(1+\vartheta)s$, even for
$b<\vartheta s$. By transitivity $m_g$ has mean $s|I|/n$ over
these places. Hence the mean valuation is at least $\vartheta s/8$.
Since $\ord_p D_K\le s$ and the primes $p\le n$ contribute
$O_n(1)$ to $\log D_K$, the norm and Mahler's inequality give
\[
 D_K^{\vartheta/8}\ll_{n,\vartheta}|\N_{M_f/\Q} P(\boldsymbol\alpha_I)|^{1/|G|}
     \ll_{n,\vartheta}H^L
\]
if $P(\boldsymbol\alpha_I)\ne0$. As $D_K^{\vartheta/8}>H^{125}$ and $L=100$,
this is impossible for large $H$.
The relations for all $I$ bound the transcendence degree on each
component. We pass to coefficients by the finite map given by the
elementary symmetric functions and adjoin the finitely many
exceptions of bounded height.
\end{proof}

\subsubsection{Relations obtained by imposing congruences}\label{sss:congruences}

We now choose a bounded number of distinct primes $p\nmid\disc f$
of product $\asymp H^t$. At a fixed place over each such $p$
we record $f\bmod p$ and the $G$-orbit of the reductions of
the ordered roots in $\overline{\F}_p$. Once $f\bmod p$ is
given, there are at most $n!$ orderings of its roots.
We call the set of polynomials giving the same data, including
the primes themselves, a {\it class}.

If our coefficient vectors lie on a variety of bounded degree and
dimension $b$, we may increase $t$ by $\rho>0$ at cost at most
$b\rho$. For each $f$ we choose a new prime $q\asymp H^\rho$
from a bounded list. By Bertrand's postulate we can take disjoint
lists whose products exceed any prescribed fixed power of $H$.
We may thus avoid the divisors of any nonzero integer of size
$H^{O_n(1)}$ attached to $f$. To see that there are only $O_n(q^b)$
possible residues, we interpolate on $\F_q^n$ in degree $n(q-1)$.
The evaluation rows at distinct residues are independent modulo
$q$, hence also in characteristic zero. The Hilbert function of
the variety bounds their rank by $O_n(q^b)$ (see~\cite{Chardin}).
The same argument over a field of characteristic zero gives
$O_n(W^b)$ points if each coordinate takes at most $W$ values.

Our first estimate gives a relation on any specified set
of positions whose orbit is sufficiently small. We state it
for algebraic numbers, since we shall apply it both to roots
and to symmetric functions of subsets of roots. At each chosen
prime we take reductions in a fixed algebraic closure of $\F_p$.

\begin{lemma}\label{prim:thresholdlem}
Let $k,M$ be positive integers and $\nu,t>0$, all fixed.
Suppose that a finite Galois-stable set of $k$-tuples $z$ of
algebraic numbers satisfies the following conditions.
The absolute multiplicative heights of $(1:z_1:\cdots:z_k)$
are $O_n(H^\nu)$. At each of a bounded number of distinct
primes of product $\asymp H^t$, the coordinates are integral
and unramified and there are at most $M$ distinct reductions
of the tuples. If
\begin{equation}\label{prim:threshold}
                     t>(1+1/k)\nu M^{1/k},
\end{equation}
then, for all sufficiently large $H$, a nonzero polynomial
over $\Q$ of bounded degree vanishes on all the tuples.
\end{lemma}
\begin{proof}
We evaluate $h$ monomials on the tuples, with one row for each
tuple, and consider a determinant of $h$ rows. At a chosen prime
$p$ we expand each row about a common lift of its reduction.
The Taylor row of multi-index $\alpha$ occurs with a factor
divisible by $p^{|\alpha|}$, since the extension is unramified.
No Taylor row can occur twice in a nonzero term.

We record the count in a form that we shall use several times.
If at most $N(j)=Mj^b/b!+O_n(j^{b-1})$ rows of order below $j$
are available, then at least $h-N(j)$ must have order at least
$j$. Hence the valuation is at least
\[
 \sum_{j\ge1}\max(0,h-N(j))
  =h\left(\frac b{b+1}(b!h/M)^{1/b}+O_n(1)\right),
\]
by summing up to $(b!h/M)^{1/b}+O_n(1)$.

We take all $h=\binom{T+k}k$ monomials of degree at most $T$.
Here $N(j)=M\binom{j+k-1}k$, so the valuation per row is at
least $\frac{k}{k+1}M^{-1/k}T-O_n(1)$. The same bound holds for
each conjugate, by Galois stability. The product at the other
places, with the usual normalized weights, is
$\ll_{n,T}H^{\nu Th}$ by the row heights. By~\eqref{prim:threshold}
the product formula forces every such determinant to vanish
for $T$ sufficiently large and then $H$ large. The nonzero kernel
descends to $\Q$ by Galois stability.
\end{proof}

For $k$ specified roots in a class, taken in all $G$-orderings,
we may take $M$ to be the size of the orbit of the ordered
positions and $\nu=k/n$ by irreducibility and Mahler's inequality.
In our first application we can do better by using only
squarefree monomials.

\begin{lemma}\label{prim:stoplem}
Suppose $1\le d<n$, $0<\eta<1/10$ and $|G|e^{-2\eta^2d}\le\eta$.
For a class defined by one prime $p\asymp H^{t_0}$, where
\begin{equation}\label{prim:stop}
 t_0=\frac1{n(1/2-\eta)(1-\eta)}+n^{-2},
\end{equation}
and $H$ sufficiently large, the roots in any $d$ specified
positions satisfy a common nonzero polynomial relation over
$\Q$ of degree at most one in each variable. Thus the coefficient vectors in the class
lie on an algebraic set of bounded degree and dimension $<d$.
\end{lemma}
\begin{proof}
For the $h=2^d$ squarefree monomials the Taylor indices also
belong to $\{0,1\}^d$. By Hoeffding~\cite[Theorem~2]{Hoeffding}
at most $e^{-2\eta^2d}h$ have degree below $(1/2-\eta)d$.
Even over all $|G|$ possible reductions these account for at
most $\eta h$ rows. Thus the valuation per row is at least
$(1/2-\eta)(1-\eta)d$. Multiplication by $t_0$ gives strictly
more than the height exponent $d/n$. As in the preceding
proof, we obtain the required relation. We conclude by
applying the finite map from ordered roots to coefficients,
as in Lemma~\ref{firsteq}.
\end{proof}

For $\eta=o(1)$ and $D_K>H^{1000/\vartheta}$, Lemma~\ref{firsteq}
bounds the cost of this first prime by
$(1/2+\vartheta)nt_0=1+2\vartheta+o(1)$.

To use these relations in ordered root space, we may work on a
$G$-stable irreducible variety over $\Q$.
A component over $\Q$ containing an ordered tuple
contains its $G$-orbit by conjugacy. We intersect its translates and decompose
over $\Q$, repeating when necessary since proper intersections
lower dimension. All degrees remain bounded.

In its function field we say that some coordinates {\it recover}
another if it is algebraic over them. Thus $b$ roots recovering
all others give dimension at most $b$. In a dependent set whose
setwise stabilizer acts transitively, any one entry is recovered
by the rest, by moving a member of a minimal dependent subset.
For a dependent pair, either every coordinate is algebraic by
transitivity or each endpoint recovers the other. The graph of
the pair orbit is connected by primitivity, so one root suffices.

\subsubsection{The effect of the degree of a projection}\label{sss:projection}

In Lemma~\ref{prim:thresholdlem}, we used the dimension of
the ambient space. If we know a projection of large degree, we
can do better. We call the intersection of an integral variety
with a hypersurface over $\Q$ of bounded degree not containing
it a {\it proper section}.

\begin{lemma}\label{prim:projectlem}
Let $V$ be an integral affine variety over $\Q$ of bounded
degree in a fixed affine space, and let $z:V\to\A^b$ be a
dominant projection of degree $l$, given by bounded integral
linear forms, where $b=\dim V>0$. Let $\mathcal P$ be a finite
Galois-stable set of points on $V$ of one of the following types:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,topsep=3pt,itemsep=2pt]
\item integral rational points of size $H^{O_n(1)}$ with
$|z_j|\ll_n H$,
\item tuples of roots of the polynomials being counted, with
$z_j$ individual roots.
\end{enumerate}
For a fixed positive integer $M$ let $\rho=2(M/l)^{1/b}$
in case \textup{(i)} and $\rho=(3/n)(M/l)^{1/b}$ in case
\textup{(ii)}. For sufficiently large $H$, we can choose a
bounded integral linear form $w$ and, outside a proper section,
assign to each Galois orbit in $\mathcal P$ a prime
$p\asymp H^\rho$ from a bounded list, with the following property.
Any Galois-stable subset assigned the same prime and giving at
most $M$ reductions of $(z,w)$ at that prime lies on a proper
section of $V$.
\end{lemma}
\begin{proof}
We choose $w$ separating the $l$ points of a general fiber.
Coefficients $(1,t,t^2,\ldots)$ with bounded $t$ suffice,
since each pair excludes boundedly many values. The primitive
equation $F(z,w)=0$ of the image has degree $l$ in $w$ and
total degree at most $\deg V$.

If the points satisfy a second independent equation in $(z,w)$
of total degree $\le\deg F$, we already have a proper section.
Otherwise evaluation minors determine $F$ up to scalar. Their
heights are $H^{O_n(1)}$ by the height bounds on the points,
so the primitive coefficients of $F$ satisfy the same bound.
We exclude the proper section cut out by $F_w=\partial F/\partial w$.
For each remaining orbit we choose a fresh prime $p\asymp H^\rho$
as above, avoiding the numerator and denominator of the norm of
$F_w(z,w)$, of size $H^{O_n(1)}$ since the point degrees are bounded.
For root tuples we also avoid the primes dividing $\disc f$.
Within each reduction, Hensel's lemma now expresses $w$ as an
integral power series in the differences of the $b$ coordinates
of $z$ from those of any one lift.

On a subset as in the statement we evaluate the $h=l(T+1)^b$
monomials $z^\alpha w^i$ with $0\le\alpha_j\le T$, $0\le i<l$.
They are independent on $V$ by the degree of $F$ in $w$.
Expanding in the $b$ variables as in Lemma~\ref{prim:thresholdlem}
gives valuation per row at least
$\frac b{b+1}(b!l/M)^{1/b}T-O_n(1)$. In case (i), summing
column degrees gives height exponent $bT/2+O_n(1)$ per row,
since the average of each $\alpha_j$ is $T/2$ and $i<l$.
In case (ii), the row heights give $bT/n+O_n(1)$ per row.
Since $(b+1)/(b!)^{1/b}\le {\rm e}$ by integrating $\log x$,
our choice of $\rho$ gives strict inequality against each of
these bounds for sufficiently large $T$. Thus the determinants
vanish and we obtain a proper section over $\Q$.
\end{proof}

\subsection{Counting points on varieties of small dimension}\label{terminal}

Once the dimension is bounded, we would like to spend at most
$\vartheta$ more in each residue class. The obstruction is that
a curve of small degree may already contain many of the
polynomials we wish to count. We show that we can count all
such exceptions together, before imposing any congruences.

\begin{proposition}\label{last}
Let $b_0$ be a positive integer and $\vartheta>0$. For all sufficiently large $n$, we
may set aside $O_{n,\vartheta,b_0}(H^{1+\vartheta})$ polynomials
counted by $N_n(G,H)$ so that every variety in coefficient
space of dimension at most $b_0$ and bounded degree contains
only $O(H^\vartheta)$ of the rest. The latter constant may depend
also on the degree bound.
\end{proposition}

\begin{proof}
We first explain why a choice of ordering is useful even on
a variety $X$ of small dimension. We lift $X$ to the quotient
of ordered root space by $G$. This quotient is finite
over coefficient space and \'etale with fiber $S_n/G$ over
separable forms. Our ordering gives an integral point above each $f$
of size $H^{O_n(1)}$ in coordinates given by integral generators
of the invariant ring over $\Q$.

We choose $E$ sufficiently large in terms of $b_0,\vartheta$.
We argue by induction on the dimension of a component of the lift.
The assertion is immediate in dimension zero.
Intersecting distinct conjugates through rational points, we
reduce to a geometrically integral $V/\Q$ of dimension $m>0$. We write $W$ for its image in
coefficient space. A general linear projection of $W$ to $\A^m$
is finite of degree $\deg W$. The composite map from $V$
therefore has degree $l=(\deg W)[\Q(V):\Q(W)]$.
Bounded integral forms suffice since only boundedly many normals
$(1,t,t^2,\ldots)$ cut out a hyperplane containing a component
of the preceding intersection at infinity.

For $l>E$ we apply Lemma~\ref{prim:projectlem}(i) with $M=1$ and
$\rho=2l^{-1/m}$, separately
in each residue of $(u,w)$, where $u$ denotes this projection.
The primitive equation is nonzero modulo $p$, hence gives only
$O_n(p^m)$ residues. Allowing also the excluded section, cutting
the dimension down costs $2ml^{-1/m}$. The total cost is
$\le2\sum_{m=1}^{b_0}mE^{-1/m}\le\vartheta$.

If $l\le E$, we first treat the singular locus of $W$ by
induction. To justify the degree bound, a
general projection of the projective closure
onto a hypersurface is
finite birational, hence an isomorphism over the smooth locus
of the image. Pulling back a nonzero partial derivative gives
a hypersurface of degree at most $\deg W-1$ containing the
singular locus but not $W$. If any of our points remain, specialization there gives
$G\le A$ up to conjugacy, where $A$ is the generic arithmetic
group on $W$, by \'etaleness and normality. The $A$-orbit in
$S_n/G$ giving $V$ has size $[\Q(V):\Q(W)]$, so
$|A|\le E|G|<n!/2$ by~\eqref{prodact} and Mar\'oti's order bound. Since $A$ contains a primitive group, it too is primitive.
It follows from Lemma~\ref{dimension} below that $m=1$.

A nonconstant coefficient on a curve gives $O(H)$ possibilities
for $f$, by B\'ezout. This proves the preliminary bound
$O(H^{1+\vartheta})$ on any one variety of bounded dimension
and degree. We claim that all the curves $W$ just encountered
lie in a single closed set $Z$ depending only on $n,E$, of
dimension $O(E^2)$. Applying the preliminary bound to $Z$
with a new cutoff depending only on $E,\vartheta$ then sets
aside all these points at once. We take $n$ large enough for
both applications. Off $Z$ the total cost is at most $\vartheta$.

To prove the claim, we view monic polynomials as binary
$n$-ic forms up to scaling on the chart where the leading
coefficient is nonzero. The projective closure of $W$ has
degree $e\le E$. Let $C_0$ be its normalization over $\C$.
By the {\it normalized root cover} $Y\to C_0$ we mean the
normalization of $C_0$ in the algebra $\C(C_0)[X]/(f)$, where
$f$ is the generic polynomial. This cover has $O(e^2)$ branch
values on $C_0$. Indeed, Lemma~\ref{dimension} gives $O(e)$
over the smooth locus of $W$, and the derivative section accounts
for at most $e(e-1)$ points of $C_0$ over its singular locus.
The root function $z$ on $Y$ has total degree $e$, since
prescribing a general root cuts out a hyperplane on $W$.
The geometric group, normal in the primitive group $A$, is
transitive or trivial. In the latter case the $n$ root functions
on $C_0$ are conjugate and hence have equal degree, impossible
since $0<e<n$.
Thus $Y$ is connected.

A general linear combination $t$ of the coefficients has the
full pole divisor at infinity and separates a general fiber
of $z$, since the coefficients and $z$ generate $\C(Y)$.
Hence $Y$ is the normalization of an irreducible curve
$P(t,z)=0$ of bidegree $(e,ne)$, monic in $z$ by integrality
over $\C[t]$. The cover $Y\to\PP^1_t$ has $O(e^2)$ branch
values, since the same holds for $C_0\to\PP^1_t$ by
Riemann--Hurwitz and $g(C_0)\le(e-1)(e-2)/2$.

This branch condition is constructible. In each family we
spread out the normalization of the generic curve, shrinking
the base so that the fibers are smooth and the normalization
maps finite and birational. We apply Chevalley's theorem to
tuples of ramification points with distinct images, and use
Noetherian induction on the complement. For fixed branch
values there are only finitely many covers by Riemann existence.
There are also only finitely many possible pole divisors for
$z$ of degree $e$ over infinity, each allowing at most $e+1$
parameters for $z$. Hence the equations $P$ depend on $O(e^2)$
parameters.

Finally, $P(t,X)$ is the norm of $X-z$ down to $\C(t)$.
Taking the norm first to $\C(C_0)$ gives the original polynomial,
so every affine member of $W$ divides $P(t_*,X)$ at its value
$t_*$. This holds also at branch values, with the factors
repeated according to ramification index. Allowing $t_*$ and
taking the closure of all monic degree-$n$ factors for $e\le E$
gives the required $Z$, since each specialization has only
finitely many such factors.
\end{proof}

\begin{lemma}\label{dimension}
Let $W$ be a geometrically integral projective variety over
$\Q$ of degree $e$ and dimension $b>0$ in the space of binary
$n$-ic forms. Suppose the generic form is separable with
primitive arithmetic group $A\ne A_n,S_n$. Then the branch
divisors of the normalized root cover over the smooth locus
have total degree $O(e)$. For $n$ sufficiently large in terms
of $e,b$, we have $b=1$.
\end{lemma}

\begin{proof}
At each branch divisor a generator of inertia moves some roots.
If it moves at least $n/8$, the discriminant vanishes to order
at least $n/16$, since the order is at least the inertia index.
Here we make the leading coefficient a unit at the generic point
by a change of variable. The discriminant has degree $2n-2$, so
these divisors have total degree $O(e)$.

For the remaining branch divisors, by Liebeck--Saxl (see~\cite[after
Theorem~3.2]{MSurvey}), $A$ acts as in~\eqref{prodact}.
We call the $d=nj/a$ roots indexed by tuples containing a
given letter its {\it star}. In place of the discriminant of
the entire form, we use the product of the discriminants of
the $ra$ stars, i.e., the product
of squared differences within each star for monic forms.
It is invariant under $A$. Each root occurs in $rj$ stars,
so multiplying by the leading coefficient to the power
$k=(2d-2)rj$ gives a section of $\OO(k)$ on the normalization
of $W$. The expressions on monic charts agree under
changes of variable of determinant one, by the transformation of
differences, and are integral over each chart. Its zero divisor
thus has degree $ke$ with respect to the pulled-back hyperplanes.

An inertia generator moving fewer than $n/8$ roots preserves
each alphabet, since permuting the alphabets nontrivially makes
one coordinate of a fixed tuple determine another. In each alphabet fewer than half the
letters move. Otherwise a random letter of a random $j$-subset
is sent outside it with probability at least $(a-j)/(2a-2)\ge1/4$.

Suppose a letter $u$ is sent to $v\ne u$. At least $d/2$ tuples contain
$u$ and omit $v$, and all move. Among their other $rj-1$ letters
at least half on average are fixed, since $u,v$ both move. Thus there are $\gg drj$ incidences of moved tuples
with inertia-stable stars, as $rj\ge2$. Over the strict
henselization the discriminant of each such star has order at
least half the number of its moved roots. Summing gives order
$\gg drj$ for the product and proves the degree bound.

Suppose $b\ge2$. By purity the normalized root cover $Y\to W$
is \'etale off a hypersurface section $Z_0$ of bounded degree.
Here we include the singular locus as above and use projection
to contain the branch divisors in such a section.

We shall obtain a bound for $n$ depending only on $e$ and $b$
by constructing $n$ linear sections of $W$ through the same
point, distinguished by which root stays constant.

We take a general complex point $f$ off $Z_0$ with distinct roots.
The root differentials span the cotangent space there, since the
roots are local coordinates on the space of forms up to scalar.
Over the generic splitting field transitivity implies that none
vanishes. Proportionality would give a system of blocks, so by
primitivity and $b\ge2$ no two are proportional. These properties
therefore hold at $f$ and persist on cutting by $b-2$ general
hyperplanes through $f$.

We intersect further with the hyperplane of forms vanishing at the
$i$th root of $f$. The resulting section $C_i$ is a smooth
curve near $f$. On the component through $f$ the $i$th root
is constant, while every other root has nonzero differential
at $f$.

We work in the span of $W$, of dimension $\le e+b-1$. For
each linear section $C$ of codimension $b-1$ transverse at
$f$, let $C^\circ$ be its transverse locus off $Z_0$ and $U_C$
the component of $C^\circ$ containing $f$. By Hardt's theorem
\cite[Theorem~4.1]{Coste}, the sections fall into boundedly many
path-connected families on each of which the triples
$(C,C^\circ,f)$ are topologically trivial. Thus we identify
the compact sections continuously, keeping $C^\circ$ and $f$ fixed.

Indeed, we apply the theorem to the universal family in this
span. Projection cuts out $W$ set-theoretically by equations
of degree at most $e$, and $Z_0$ has bounded degree.
Transversality is semialgebraic since the tangent space
at a smooth point is its tangent cone. A second application,
to the resulting parameter sets over $(W,Z_0,f)$, bounds
the number of path components in every fiber independently of $n$.

Suppose $C_i,C_j$ occur in one family. Along a path joining
them we identify all $U_C$ with one fixed $U$. The constant
root on $U_{C_i}$ gives a lift to $Y$, first over forms with
distinct roots and then by properness. Since $Y$ is \'etale
off $Z_0$, the covering homotopy property continues this lift,
keeping its value over $f$ fixed. The image on each fiber
is open and closed in the pulled-back cover, hence a connected
component and therefore algebraic. Thus the chosen root is
constant or has cofinite image in $\PP^1$.

In the spherical metric of diameter one, the supremum over
$U$ of the distance of this root from its value at $f$ is
therefore zero or one. It varies continuously. In fact, by
compactness of the trivialization and continuity of the
unordered roots, on a sufficiently short subpath the roots
stay in the union of the $\eps$-balls about their starting
values, uniformly on $U$. Each component of this union has
diameter at most $2n\eps$. Thus the supremum stays zero,
contrary to the nonzero differential on $C_j$ for $j\ne i$.
This bounds $n$ by the number of families, as desired.
\end{proof}

\section{Proof of Theorem~\ref{main}(b)}\label{sec:actions}

We apply Proposition~\ref{last} with $b_0=64$, setting aside
$O(H^{1+\vartheta})$ polynomials once and for all. For
$D_K>H^{1000/\vartheta}$, Lemma~\ref{firsteq} bounds the initial
dimension by $(1/2+\vartheta)n$. Thus it suffices to reach dimension
at most $64$ at cost $1+2\vartheta+o(1)$. The three estimates
of Section~\ref{prim:section} allow us to do this whenever
we have sufficiently many small orbits on tuples. We treat
first the groups of small order, and then the actions in
\eqref{prodact}. In just one case we shall return directly to
Proposition~\ref{countprop}.

\subsection{Primitive groups of small order}\label{classify}

For $\log|G|\ll(\log n)^2$ we take $d=\lceil(\log n)^4\rceil$ and
$\eta=(\log n)^{-1/2}$ in Lemma~\ref{prim:stoplem}. This is permissible since
$\eta^2d\ge(\log n)^3$. After the first prime, we increase
$t$ to $(\log n)^{-5}$ at cost $dt=o(1)$. By~\eqref{prim:threshold}
we obtain a relation on any ordered $k$-tuple of distinct positions
whose orbit has size $\le n^k/(\log n)^{6k}$, for $2\le k\le65$.

A pair orbit this small gives curves by primitivity.
For $|G|\le n^{64}$ every $65$ roots satisfy a relation, so
we may assume $|G|>n^{64}$ and that all pair orbits are large.
We will see that, in this case, even the relations on triples
and quadruples suffice.

On a $G$-stable component we define the {\it rank} of a set of
positions to be the transcendence degree of the corresponding
roots. This is the dimension of the span of their differentials
over the function field, and is $G$-invariant. Suppose
that the total rank exceeds $64$. As in Lemma~\ref{dimension},
any two root differentials are independent. We shall use the
following observation both for affine groups and for certain
classical groups.

\begin{lemma}\label{prim:affinerank}
Let a collection of positions be indexed by an affine space over
$\F_p$, with each translation induced by an element of $G$.
Suppose any two of the corresponding roots are algebraically independent.
If $p$ is odd, suppose the roots at any three distinct collinear
points are dependent. If $p=2$, suppose the roots at the four
points of any plane are dependent. Then the collection has rank
at most three.
\end{lemma}
\begin{proof}
We first show that the differentials at any set of points span
those at all points of its affine span. For
odd $p$ pairwise independence gives closure under lines, hence
under scalar multiples and midpoints after translation to the
origin. For $p=2$ we take distinct $x,y,z$. If independent, their
differentials span that at $x+y+z$ by the plane relation.
Otherwise the differential at $z$ is spanned by those at $x,y$,
and translation by $x+y$ interchanges these two, giving the
same conclusion.

Now four independent differentials would give four affinely independent
points. In the affine three-space they span, every affine
basis would therefore give four independent differentials.
Extending affinely independent sets to bases, we see that all
ranks agree with the affine ranks. Quotienting by the differential at the
origin and projectivizing gives a representation of the projective
plane over $\F_p$ in characteristic zero preserving collinearity
in both directions. We normalize the line at infinity and the points
$(0,0),(1,0),(0,1)$. Parallels to the axes send $(i,j)$ to
$(u_i,w_j)$, while diagonal parallels give
$u_{i+1}-u_i=w_1-w_0=1$, impossible on summing over $i\in\F_p$.
\end{proof}

For an affine group the last point of each such triple or
quadruple is a fixed prime-field affine combination of the
others. Thus each ordered triple or quadruple has orbit of
size at most $n^2$ or $n^3$, respectively. By~\eqref{prim:threshold} the
hypotheses of Lemma~\ref{prim:affinerank} hold for the entire
set of positions, a contradiction.

We now use the O'Nan--Scott theorem~\cite[\S2]{LPS}
(see also~\cite[\S4]{HLM}). Besides the affine case, we must
consider almost simple groups, groups preserving a product
decomposition, and groups of diagonal type. We include twisted
wreath groups in the product case, since the factors of the
regular socle give such a decomposition. In a product action
on $r\ge2$ copies of an $a$-element set, the stabilizer of a
point preserves its $r(a-1)$ neighbors differing in just one
coordinate. Hence a pair orbit has size $\le nra$, too small
since $a\le\sqrt n$ and $r\le\log_2 n$. On diagonal cosets in $S^r$, with
$S$ nonabelian simple and $n=|S|^{r-1}$, we take the diagonal coset
and one represented by a single nonidentity entry. Simultaneous
automorphisms and permutations give orbit size $\le nr|S|$,
too small for $r\ge3$. For $r=2$,
$|G|\le2|S|^2|\operatorname{Out} S|<n^{64}$ since
$|\operatorname{Out} S|\ll\log|S|$ by~\cite[p.~309]{KLS}.

\subsubsection{The almost simple groups}\label{sss:simple}

For the simple socle $S$ we have
$[G:S]\ll\log|S|\ll(\log n)^2$. If $S=A_a$, a point moved by
a three-cycle and its image have orbit size $\le[G:S]na^3$,
too small since $a\ll(\log n)^2$. Thus $S$ is nonalternating.
The action of $S$ is itself primitive. Otherwise we could choose $m$ nontrivial blocks on
which $S$ acts primitively, hence faithfully by simplicity.
By Mar\'oti, $\log n\le\log|S|\ll(\log m)^2$. Thus $m$ exceeds
every fixed power of $\log n$, and two points of one block give
orbit size $\le[G:S]n^2/m$, again too small.

A base of $b$ points with trivial pointwise stabilizer gives
$|S|\le n^b$, so $b>63$. By Halasi, Liebeck, and
Mar\'oti~\cite[\S\S3.2--3.3, 4.1]{HLM}, only two classical
actions remain. To see why we may exclude the actions on pairs
of subspaces of unequal dimensions, we observe that the pairs
with a given smaller member form a block for $S$. There are
several choices of the larger member, whether it contains the
smaller one or is complementary to it. Thus $S$ would be
imprimitive, contrary to what we have just proved. For
complementary subspaces of equal dimension the base size is
at most five by~\cite[\S3.3]{HLM}.

We write $d$ for the natural dimension
over $\F_q$, $q$ square in unitary type, identifying odd-dimensional
orthogonal groups in characteristic two with symplectic groups.

The positions are either $k$-spaces $U$, with $k\le d/2$ by
duality, or, for $\mathrm{Sp}_d(q)$ with $q$ even, quadratic
forms $Q$ of given type with fixed polar form $\langle\cdot,\cdot\rangle$. We put $k=1$
in the latter case. The respective base bounds $d/k+11$ and
$d+1$ of~\cite[Theorem~3.3 and \S3.3]{HLM} give $d>52k$.

To apply Lemma~\ref{prim:affinerank}, we construct an affine
space through each position. For $U$,
we take a totally singular space $W\subset U^\perp$ disjoint from
$U$ and use all graphs of maps $U\to W$ (with the zero form
in linear type). For $Q$, we take $W$ totally singular for $Q$ and
use $Q_w(v)=Q(v)+\langle w,v\rangle^2$ for $w\in W$.
In both constructions we require $\dim W\ge3k$.

In each case $S$ induces all translations and $\mathrm{SL}(W)$.
To see this, on $U\oplus W$ the shears fixing $W$ and the elements
of $\mathrm{SL}(W)$ fixing $U$ extend by linearity or Witt's
lemma. For $Q$, we extend $\mathrm{SL}(W)$ by Witt's lemma and
use the transvection $v\mapsto v+\langle w,v\rangle w$.
It sends $Q_c$ to $Q_{c+w}$, since $Q(w)=\langle c,w\rangle=0$
for $c,w\in W$. In either case the group of permutations of
our collection generated by these maps is perfect. Indeed,
$\mathrm{SL}(W)$ is perfect and its commutators with the
translations generate all $k$ copies of $W$. Thus commutators
of the lifts suffice, and lie projectively in
$S$~\cite[Chs.~3--6]{Cam}.

A totally singular space of dimension at least $(d-2)/2$ exists
by Witt decomposition. Even requiring it to be perpendicular
to and disjoint from a given $7k$-space costs at most $14k$
dimensions, by intersection and passage to a complement. Thus
we may take $\dim W=6k$, giving
\begin{equation}\label{prim:polar}
                         n\ge q^{6k^2}.
\end{equation}
An affine combination of $h=2$ or $3$ graphs lies in their sum,
which contains $O(q^{(h-1)k^2})$ subspaces of dimension $k$.
The implied constant is at most $\prod_{i\ge1}(1-2^{-i})^{-1}$
by the formula for the Gaussian binomial coefficient.
For forms the combination is determined by its coefficients
since the symplectic action is affine. Thus the triples and
quadruples used above over the prime field have $G$-orbits of
size $O([G:S]n^h q^{2k^2})\le n^{h+1/3+o(1)}$.
By~\eqref{prim:threshold} and Lemma~\ref{prim:affinerank}, we obtain
rank at most three for each affine space.

At any one position all these affine spaces give the same
span of root differentials. Indeed, for nested choices of $W$,
the differentials at the origin and at most two other points
span all those in the larger collection.
Their parameters use at most $2k$ dimensions, which
$\mathrm{SL}(W)$ can move into the smaller space. The two ranks,
and hence the spans, are equal. For two $3k$-spaces we choose
a third perpendicular to and disjoint from their sum together
with $U$ (omitting $U$ for forms). Adding it to each of the two
spaces reduces the assertion to the nested case.

Each affine space can be based at any of its points with the
same $W$. Thus equality of the spans attached to positions
is an $S$-invariant equivalence relation identifying distinct
positions. Primitivity gives just one class, so the total rank
is at most three, a contradiction.

\subsection{Products of actions on subsets}\label{actions}

In~\eqref{prodact}, changing one letter gives $s=m(a-j)$
neighbors, hence a pair orbit of size $\le ns$. Thus by
\eqref{prim:threshold} we reach curves at $t_2=4\sqrt{s/n}$.
We seek to reach $t_2$ at negligible cost after the first prime.

We take $\eta=(\log n)^{-1/2}$ and $d=\lceil a(\log n)^4\rceil$
in Lemma~\ref{prim:stoplem}. Here $2^m\le(a/j)^m\le n$ gives $d<n$,
and $\eta^2d\ge a(\log n)^3$ dominates $\log|G|\ll a(\log n)^2$.
For $m\ge4$ we can now proceed directly to $t_2$, since
$a\le jn^{1/m}$ gives $dt_2\ll n^{-1/8}(\log n)^6$.

For $m=2,3$ we call the $a-j+1$ positions obtained by varying
one letter a {\it line}. We put $k=\lceil a^{1/8}\rceil$.
The following lemma shows why it suffices to find a relation
on any $k$ entries of a line.

\begin{lemma}\label{prim:lines}
Suppose that, on a $G$-stable component, every line has rank
less than $k$. Then any $k-1$ entries on a line recover the
whole line, and the component has dimension at most
$\binom{k+j-1}j^r$.
\end{lemma}
\begin{proof}
The stabilizer of a line is $k$-transitive on it, since
$k+j+2<a$. Thus we may move a transcendence basis for the
line into any given $k-1$ positions on it. We now retain
$k+j-1$ letters in each alphabet. Each outside letter in a
given position admits at least $k-1$ replacements by retained
letters. Induction on the number of outside letters shows
that the positions using only retained letters recover all
the others.
\end{proof}

Once the lemma applies, reaching $t_2$ costs at most
$\binom{k+j-1}j^r t_2\ll k^m\sqrt{a/n}\ll n^{-1/8}$.
To obtain the required relations, we consider the monic
polynomial whose roots are the entries on a line. Its
coefficients have joint height $\ll_n H^{a/n}$ by the root
heights and at most $nm$ reductions, one per position and
choice of letter. At $t_1=(1+a^{-1/10})a/n$ any $k$
coefficients satisfy a relation by~\eqref{prim:threshold},
since $(1+1/k)(nm)^{1/k}=1+O(a^{-1/8}\log a)$. Thus the
coefficients, and hence the roots, have rank less than $k$.
Since $dt_1=o(1)$ for $m=3$, this settles $m\ge3$.

\subsubsection{Relations among six roots}\label{blocks}

For $m=2$, we write $x_{ij}$ for the roots on unordered pairs
($r=1$, $x_{ij}=x_{ji}$, $i\ne j$) or on an $a$ by $a$ array
($r=2$, with interchange by primitivity). Here $dt_1$ is too large.

We fix two columns $c,j$ and put $P_i=(x_{ic},x_{ij})$ on their
$\ell$ common rows. By conjugacy, whether these points lie on
a curve of degree $\le b_*=\lfloor\log a\rfloor$ is independent
of the columns and the same for rows. We treat the case of a
curve in Section~\ref{columns}. In the other case we can use
the relations among six roots to reach the hypothesis of
Lemma~\ref{prim:lines} at negligible cost.

\begin{lemma}\label{prim:six}
Suppose $m=2$ and no curve of degree at most $b_*$ contains
the points $P_i$. After the first prime, at further cost $o(1)$,
we can arrange that every line has rank less than $k$ on each
remaining $G$-stable component.
\end{lemma}
\begin{proof}
Three rows in our two columns form a {\it block}, as does
the transpose. Its six entries
involve only five letters, all distinct for pairs, and have
orbit of size $\le2a^5$. After the first prime we reach
$t_*=10a^{5/6}/n$ at cost $dt_*=o(1)$. By~\eqref{prim:threshold}
with $\nu=6/n$ the six are dependent. Any five recover the
sixth on a $G$-stable component $V$, since the setwise stabilizer
is transitive by correcting parity on spare letters. Thus
$\dim V=O(a)$. Starting with five letters per alphabet, each
new letter adds at most one parameter, since one new entry
and two old rows or columns recover the others by completing
blocks.

We project onto $u=\lfloor k/2\rfloor$ common rows of two columns
and let $W$ be the image closure. We adjoin the rows $P_i$ one
at a time. After the first two, each adds at most one to the
transcendence degree by the block relation. If any row adds
nothing, the preceding rows recover all remaining common rows
by symmetry. Otherwise $u\le b=\dim W\le u+2$.

In this case each row after the second has an irreducible
equation over the field of its predecessors, of degree $>b_*$.
To see this, even permutations fixing the preceding rows give the
same equation on all unused rows. An equation of degree $\le b_*$
would make every evaluation minor of size $\binom{b_*+2}2$ for
the monomials of degree $\le b_*$ on those rows vanish on $V$.
Yet some such minor is nonzero at our tuple by hypothesis and
can be moved to unused rows by conjugacy, since
$\ell-u\ge\binom{b_*+2}2$.

In each equation some variable has degree $>b_*/2$. We retain
the other variable as a new transcendence basis element.
By irreducibility, the omitted variable has degree $>b_*/2$
over the field generated by the preceding rows and the retained
variable. These degrees multiply, since adjoining later basis
elements is a purely transcendental extension. Together with a
basis chosen from the first two rows, the retained coordinates
therefore give a projection of $W$ of degree $l\ge(b_*/2)^{u-2}$.

The images of $u+2$ letters and the orientation determine the
reduction of the selected rows and hence that of all the
linear forms in Lemma~\ref{prim:projectlem}. Applying part (ii)
with $M=2a^{u+2}$ gives a proper section of $W$ at a fresh
prime of exponent
\[
 \frac3n(2a^{u+2}/l)^{1/b}\ll\frac a{nb_*}=o(1/a).
\]
Recording the class costs $o(1)$ since $\dim V=O(a)$. We pull
back to $V$ and take $G$-stable components. Each step lowers $b$.
Since $b$ starts at most $u+2$ and remains at least $u$
as long as every row contributes, after at most three steps
some row contributes nothing. Consequently at most $u-1$ rows recover all the others,
so the common rows have rank at most $2(u-1)<k$.
The same holds for every pair of rows or columns by $G$-stability.
Any $k$ entries of a line occur in one such configuration,
since for pairs we can choose the second column outside their
row labels.
\end{proof}

By Lemmas~\ref{prim:six} and~\ref{prim:lines} we can now reach
$t_2$ at further cost $o(1)$, as desired.

\subsection{The curve determined by two columns}\label{columns}\label{sec:remaining}\label{subdet}

Suppose now that the $\ell$ points $P_i$ lie on a curve of
degree $\le b_*$, where $\ell=a$ for arrays and $a-2$ for pairs.
We begin afresh, before imposing any congruences. We first
use the curve to bound the dimension of the whole family.
We shall then exploit its degree a second time to reduce the
size of the prime in the determinant estimate.

Some geometric component contains at least $\ell/b_*$ of the $P_i$.
Each three-cycle on the common rows fixes at least $\ell/b_*-3>b_*^2$
of these points and hence preserves the component by B\'ezout.
Hence the component contains every $P_i$, all smooth by transitivity and the bound
$O(b_*^2)$ on singular points. Exchanging columns gives the
transpose by conjugation, so the bidegree is $(d,d)$ with $d$
independent of the rows or columns chosen.

Any $h=2b_*^2+1$ of these points determine its equation up to
scalar even among forms of bidegree $(d,d)$, since two such
curves without a common component meet in $2d^2<h$ points
counted with multiplicity on $\PP^1\times\PP^1$.
We deduce that the array has dimension at most $ra+O(h^2)$.
For this, we retain a square on $h+2$ letters in each alphabet, omitting
the diagonal for pairs. Even for pairs, deleting the two column
labels leaves at least $h$ common rows. This determines the
curves for the retained rows and columns. One entry in a retained column for
each outside row now recovers that row on the retained columns
by finiteness of the projections. We do the same with rows and columns
interchanged, a step which is automatic for pairs. The retained rows now give the curves
for all columns, recovering the rest. Evaluation minors and
irreducibility define a constructible locus of bounded degree.

We leave $d=1$ to Section~\ref{frac}. For $d\ge2$ we take a prime
$p\asymp H^t$, $t=(1+\vartheta)a/(2n)$, preserving bidegree,
geometric irreducibility, smoothness at the points and
distinctness for all the curves and points above. This is
possible by the choice of primes in Section~\ref{prim:section}. The minors have heights
$H^{O_n(1)}$, and reducibility in fixed bidegree is closed over
$\Z$ by properness of multiplication, so the norms of the
nonvanishings exclude only divisors of a nonzero integer of
size $H^{O_n(1)}$. Recording the class costs at most
$(ra+O(h^2))t=1+\vartheta+o(1)$.

In this class we take the tuples $(P_i)$ in all $G$-orderings.
They lie on the closed locus where the points admit a common
equation of bidegree $(d,d)$, defined by evaluation minors.
We will cut this locus by successive hypersurfaces until its dimension
is below $k=\lceil a^{1/8}\rceil$. We use the same prime
throughout and must allow singular reductions. The point is
to recover the factor $2d\ge4$ coming from the degree of
the curve without assuming that the successive intersections
are smooth.

At each step, let $W$ be an irreducible component over $\Q$
of dimension $b\ge k$ and degree $L$ in the Segre embedding
of $(\PP^1)^{2\ell}$. Here we take the projective closure at
each step and retain only components containing one of our tuples.
Over a common unramified ring of integers $R$ we form the
algebra $A$ of polynomial evaluations on our tuples in $W$.
Its elements are columns with one entry in $R$ per tuple, and
$A$ is a finite free $R$-module. We distinguish reduction
modulo $pA$ from entrywise reduction modulo $p$. The kernel
$J$ of the latter map on $\bar A=A/pA$ is nilpotent. To see
this, each column in the kernel satisfies the monic polynomial
with its entries as roots, which reduces to a power of $X$.

We lift a basis of $\bar A$ adapted to the powers of $J$,
using sums of products of $i$ columns divisible entrywise
by $p$ for $J^i/J^{i+1}$ when $i>0$. These lifts have valuations
at least $i$ and together span $A$ by Nakayama's lemma.
We can thus repeat the determinant argument of
Lemma~\ref{prim:thresholdlem}, expanding columns in this basis
in place of expanding rows in Taylor series. The number of
basis columns of order below $j$ is at most
$\dim_{R/pR}(\bar A/J^j)$. The saving from the degree of the
curve enters through the factor $4^{-b}$ in the following
estimate.

\begin{lemma}\label{prim:jets}
For every integer $j\ge1$, we have
\begin{equation}\label{high:mu}
 N(j)=\dim_{R/pR}(\bar A/J^j)\le a^{O(h)}4^{-b}L\,j^b/b!+O_n(j^{b-1}),
\end{equation}
uniformly in the choice of the residue class.
\end{lemma}
\begin{proof}
We group the reductions by the images of the two columns and
the first $h$ common rows in a reference ordering, and by
orientation. Each of the $a^{O(h)}$ parts fixes the residues
of the first $h$ points and the unordered set $S$ of residues
of the others. The first $h$ determine the reduced curve
$\Gamma$ as before.

By the Chinese remainder theorem $\bar A/J^j$ has one local
factor per distinct reduction. For one part, let $B$ be the
product of its local factors and let $I=(\delta_1,\ldots,\delta_{2h})$
in $B$, where the $\delta_i$ are the first $2h$ coordinates
less their respective residues. In $B/I$ the first $h$ points
are fixed. Since an evaluation minor of full rank on these
points is a unit, the evaluation minors defining the locus
put all remaining points on $\Gamma$. Thus each local factor
of $B/I$ is a quotient of the local ring of $\Gamma^{\ell-h}$
at the corresponding ordering modulo the $j$th power of its
maximal ideal.

To interpolate jets of order $<j$ at all orderings of $S$ on
$\Gamma^{\ell-h}$, we put $T_0=\lceil j/4\rceil+n$. We fix an
ordering and a monomial in local parameters with exponents
$m_z$, $z\in S$, satisfying $\sum_z m_z<j$. We attach $m_z$
to the point $z$, independently of its position in an ordering.
In the factor assigned to $z$, we choose a form of bidegree
$(T_0,T_0)$ with leading term of order $m_z$ and coefficient
one at $z$, vanishing to order at least $m_{z'}+1$ at every
other $z'\in S$.
Such forms exist because $\Gamma$ is an integral Cartier divisor on $\PP^1\times\PP^1$
and $S$ consists of smooth points. Since
$2dT_0-\sum_z(m_z+1)>2p_a(\Gamma)-2$, where $p_a(\Gamma)=(d-1)^2$,
duality gives $H^1(\Gamma,\OO_\Gamma(T_0,T_0)(-\sum_z(m_z+1)z))=0$.
Thus we can prescribe the jets and lift the sections since
$H^1(\OO(T_0-d,T_0-d))=0$ on the surface. The product has the given
leading term at our ordering. At any other ordering the sum
of the prescribed orders is unchanged, but at least one factor
vanishes to an extra order. We can therefore interpolate
successively in increasing total degree.

We now allow the first $h$ points to vary again. If $E\subset B$
is the span over $R/pR$ of the interpolants in the remaining
coordinates, we have just proved that $B=E+I$. Substituting
this expression for $B$ in $I=\sum_i\delta_i B$ and iterating,
we obtain, since $I^j=0$,
\[
                  B=\sum_{|\nu|<j}\delta^\nu E.
\]
As $4T_0\ge j$, we may therefore use individual degrees at most
$4T_0$ in the first $2h$ coordinates and $T_0$ elsewhere.
Let $M$ be the free $R$-module spanned by the corresponding
evaluation columns in $A$. The map $M/pM\to B$ is surjective,
so $\dim_{R/pR}B$ is at most the characteristic-zero rank of
the columns. In this weighted Segre embedding $W$ has
degree $\le4^{2h}L$ since each coordinate class squares to zero.
By the Hilbert function bound of Chardin~\cite{Chardin},
the rank is at most $4^{2h}L\binom{T_0+b}b$. Summing over
the parts gives~\eqref{high:mu}.
\end{proof}

We now apply Lemma~\ref{prim:jets} to the determinant. We take
a basis of monomials of individual degrees at most $T$ on $W$,
numbering $LT^b/b!+O_n(T^{b-1})$ by the Segre Hilbert
polynomial, uniformly since the degree is bounded. Row heights are
$\ll_{n,T}H^{2\ell T/n}$. By~\eqref{high:mu} and $a^{O(h/b)}=1+o(1)$, the
valuation per row is at least
\[
 \frac{b}{b+1}\,4a^{-O(h/b)}T-O_n(1)
                         =(4-o(1))T-O_n(1).
\]
Since $t(4-o(1))>2\ell/n$ for $a$ sufficiently large, we obtain
a proper section over $\Q$. We need at most $2\ell$ such steps,
so all degrees remain bounded.

We pull back to the full array and take $G$-stable components.
The rank bound holds for every two rows or columns in the same
class, since we used all $G$-orderings throughout. As at the end of
Lemma~\ref{prim:six}, every line has rank less than $k$. Thus
Lemma~\ref{prim:lines} gives dimension $O(k^2)$ and we reach
$t_2$ at further cost $o(1)$.

\subsection{The case of fractional linear transformations}\label{frac}

For $d=1$ the degree $2d$ in the interpolation argument is too
small to give the required saving. However, a curve of bidegree
$(1,1)$ as above is a graph, so the columns are fractional linear
functions of one another on the common rows, and likewise for
rows. We first determine the form of all such arrays. This
will allow us to estimate ramification in terms of the action
on the letters, and so apply Proposition~\ref{countprop} directly.

We put $L_0=(\log H)/n$.

\begin{lemma}\label{frac:lists}
For $d=1$, there is a fractional linear map $M$ defined over
a field $K_0$ of degree at most two such that
\begin{equation}\label{frac:normal}
 x_{ij}=M(q_{ij}),\qquad q_{ij}=u_i+v_j\quad\hbox{or}\quad q_{ij}=u_iv_j,
\end{equation}
with distinct entries in each list and $u=v$ for pairs.
The logarithmic heights of $M$ and the list entries are
$O(L_0)+O_a(1)$, with absolute first constant.
\end{lemma}
\begin{proof}
Since $h(x_{ij})\le L_0+O_a(1)$, fixed rational expressions
of bounded degree in boundedly many entries have the required
height bound. We use one column as row parameters $z_i\in\PP^1$. For pairs we
supply its missing diagonal by mapping a second column to the
first and using the image in the missing row. This is independent
of the column since the maps compose by agreement on three
common rows. Comparison in a common column gives distinctness.
We similarly take column parameters $w_j$, with $w_j=z_j$ for pairs.

We write three rows as fractional linear functions of $w$ and
interpolate through their values a fractional linear map of $z$.
Minors give a quotient $\Phi$ of bidegree at most $(1,3)$ agreeing
with every column containing the three entries. After cancelling common
factors, on each row $\Phi$ agrees with the row map at all but
boundedly many parameters, hence identically. By the resultant
only boundedly many rows admit further cancellation, so
$\deg_w\Phi=1$. A base point on any prescribed row would make
it constant. Thus $x_{ij}=\Phi(z_i,w_j)$ with $\Phi=F_0/F_1$
a quotient of relatively prime bilinear forms.

For pairs $\Phi$ is symmetric. After cross-multiplication the
identity has bidegree at most $(2,2)$ and holds off the diagonal
of the grid, so it follows by interpolation in each variable. The determinant of $F_0-XF_1$ is
a nonzero binary quadratic in projective $X$, since two rank-one
forms spanning a singular pencil share a factor. We call its
zeros the singular values.

If they are distinct, we send them to $0,\infty$
by $M^{-1}$. Then $M^{-1}\circ\Phi$ is a quotient of rank-one
forms, hence a product. For a double zero we send it to $\infty$.
Taking the denominator factors as homogenizing variables, the
double root condition kills the $zw$ term of the numerator,
giving a sum. A pole or, for products, a zero at a prescribed
entry would force a constant row or column.

Thus the singular values are precisely the fixed points
of the map taking any row to another, or any column to another.
Indeed, after applying $M^{-1}$ these maps are nonidentity
dilations or translations. Since Galois conjugation permutes
the maps, their common fixed points generate a field $K_0$ of
degree at most two. Three pairs of corresponding entries
determine one such map by minors. Its fixed points, and hence a choice of
$M$ over $K_0$ normalized at a nonzero entry, have the stated
height bound.

For arrays we take $u_i=q_{i1}$ and $v_j=q_{1j}-q_{11}$ or
$q_{1j}/q_{11}$. For pairs symmetry gives equal lists after
translation or scaling, with $2u_i=q_{ij}+q_{ik}-q_{jk}$ or
$u_i^2=q_{ij}q_{ik}/q_{jk}$ for distinct indices. For product
arrays we scale reciprocally to make $\prod u_i=1$, preserving the
height bound since an $a$th root divides logarithmic height by $a$.
\end{proof}

Conjugation over $K_0$ permutes the row and column labels
and may interchange the two alphabets. Once we account for
these permutations, the only ambiguities in~\eqref{frac:normal}
are opposite translations or reciprocal scalings. For pairs this leaves only a common sign
for products. For product arrays without interchange the scalar
is an $a$th root of unity.

\subsubsection{The action of inertia on the two lists}\label{sss:inertia}

We adjoin to the splitting field the field $K_0$ and the
radicals in the proof of Lemma~\ref{frac:lists}, together
with their conjugates and the $a$th roots of unity. The
resulting Galois extension $\Omega$ is tame at $p>n$ since
the radical orders are $2$ or $a$.
We give $w\mid v$ weight $m_w=[\Omega_w:\Q_v]/[\Omega:\Q]$, with
$v_w(p)=1$, $|p|_w=p^{-1}$ at $p=p_w$. We measure discarded finite
places by the sum of $m_w\log p_w$. By the product formula
\begin{equation}\label{frac:val}
 \sum_{w\ {\rm finite}}m_w|v_w(y)|\log p_w\le2h(y)
                 \qquad(y\in\Omega^\times).
\end{equation}
For $y$ of degree $\le4$ the nonunit places thus weigh at most
$8h(y)$. We discard places over $p\le n$ and those where
$\det M$ or any nonzero entry of $M$ fails to be a unit. For distinct finite
singular values we require both integral with unit difference, so
inertia fixes $K_0$. Otherwise $K_0=\Q$. This costs
$O(L_0)+O_a(1)$ in weight.

To exclude interchange of array alphabets by inertia, when
interchange occurs over $K_0$ we seek a nonzero $y$ fixed by
the subgroup over $K_0$ preserving alphabets and negated by
interchange. It has degree $\le4$, and inertia cannot negate
a unit for $p>2$.

For sums we write $e_j(u)$ for the elementary symmetric functions,
$e_0=1$. We put $U(t)=\sum_{j=0}^a\frac{(a-j)!}{a!}e_j(u)t^j$
and define $V(t)$ similarly for $v$. By expansion, translation
of $u$ by $c$ multiplies $U$ by $\exp(ct)\bmod t^{a+1}$.
Thus, for $b=U'(0)-V'(0)$, the expression
\[
              U'V-UV'-bUV\bmod t^a
\]
is invariant under opposite translations and negated by
interchange. Its vanishing would imply
$U/V=\exp(bt)\bmod t^{a+1}$, making the lists translates and
forcing repeated entries. Any nonzero coefficient supplies $y$
of height $O(aL_0)+O_a(1)$ by bounded degree in the joint coefficients.

For products we put $S=\{1\le j\le a:e_j(u)\ne0\}$, containing $a$.
The set for $v$ has equal size. Interchange may exchange the
singular values, reciprocating the lists up to scaling and
reversing supports with index zero included. If $|S|\le a/2$,
at most $ra/2$ symmetric functions determine the lists up to
order. Allowing for $M$ gives dimension $\le ra/2+3$.
Our first prime $p\asymp H^{t_1}$ costs $(ra/2+3)t_1=1+o(1)$.
As in Section~\ref{actions}, the coefficients of the polynomial
on each line now have rank less than $k$. Lemma~\ref{prim:lines}
gives dimension $O(k^2)$, so we reach $t_2$ at cost $o(1)$,
giving curves as required.

Otherwise $|S|>a/2$, so $S$ meets every translate modulo $a$. We put
$r_m(u)=e_m(u)$ for $m\in S$. For missing $1\le m\le a$ we write
$m=i-j+ka$ with $i,j\in S$, $k=0,1$, and set
$r_m(u)=e_i(u)e_a(u)^k/e_j(u)$. These are nonzero of height
$O(aL_0)+O_a(1)$ and scale by $\xi^m$ under scaling by $\xi$.

If interchange occurs over $K_0$, the supports coincide. We make
identical choices for $v$. Some invariant $r_1r_m/r_{m+1}$,
$m<a$, differs on the lists. Otherwise induction gives
$r_m(u)/r_m(v)=(r_1(u)/r_1(v))^m$ for all $m$, making the
lists proportional up to order and forcing repeated entries.
The difference supplies $y$ of height $O(aL_0)+O_a(1)$.

We discard the nonunit places of $y$ when needed. An inertia
generator $\sigma$ at $w$ now preserves the alphabets. For
products we have $\sigma(r_m)=\xi^m r_m$, where $\xi^a=1$
for arrays and $\xi^2=1$ for pairs. Suppose that $\xi\ne1$.
Then $t=v_w(r_1)$ is not integral, since otherwise $r_1$
times a power of $p$ would be a unit and $\xi$ would reduce
to $1$, impossible for $p>a$. Inertia fixes $r_m/r_1^m$
and also $r_1^a$ or $r_1^2$, respectively. Thus
$v_w(r_m)\equiv mt\bmod 1$, and $t$ has denominator $b$
with $2\le b\le a$. In each block of $b$ consecutive indices,
the distances of $mt$ from $\Z$ sum to $\lfloor b^2/4\rfloor/b
\ge b/6$. Complete blocks cover at least half the indices, so
$\sum_{m=1}^a |v_w(r_m)|\ge a/12$. Applying
\eqref{frac:val} bounds the weight of these places by
$O(aL_0)+O_a(1)$.

We may now assume that $\sigma$ acts on the lists by permutations
$\pi,\pi'$ up to opposite translations, zero except for additive
arrays. If the total pole order of the entries is $<1/2$, then
$u_i-u_{\pi i}$ and $v_j-v_{\pi' j}$ are all integral.
To see this, we observe that $\sigma$ permutes these differences. On a cycle of
length $b$ they have equal valuation in $b^{-1}\Z$, since
$\sigma^b$ fixes them. A pole would therefore contribute at
least one, whereas their total pole order is at most twice
that of the two lists. Thus the translations too are integral
since $v_1=0$ for additive arrays. Each entry agrees modulo
integral elements with its inertia average by tameness, so any
pole has integral order. Hence there are none. Discarding the
places of total pole order $\ge1/2$ costs $O(aL_0)+O_a(1)$
by~\eqref{frac:val}. For differences we may center the additive
lists to remove the translations.

We call the remaining places good. Since $aL_0=O((\log H)/a)$,
\begin{equation}\label{frac:bad}
 \sum_{w\ {\rm discarded}}m_w\log p_w\le O(1/a)\log H+O_a(1).
\end{equation}

\subsection{Completion of the proof of Theorem~\ref{main}(b)}\label{energy}

At a good place $w$ let $I_w$ be the index of an inertia
generator on letters for pairs, or the sum of its indices on
the two alphabets for arrays. We shall bound the contribution
of these places to the poles of the variations by estimating
the ramification on the letters.

\begin{lemma}\label{frac:ramification}
For the good places defined in Section~\ref{frac}, we have
\begin{equation}\label{frac:ram}
 \frac12\sum_{w\ {\rm good}}m_w I_w\log p_w
       \le (1+O(1/a))\log H+O_a(1).
\end{equation}
\end{lemma}
\begin{proof}
We exhibit a multilinear expression divisible by both
Vandermondes. For pairs we fill in the diagonal
by~\eqref{frac:normal}, allowing infinity. We write $x_{ij}=(A_{ij}:B_{ij})$ and put
$L_{ij}(T)=A_{ij}T_0+B_{ij}T_1$. We consider the polynomial
\[
 \prod_{i,j} L_{ij}(T)\cdot
 \det\left(\frac{L_{ij}(S)}{L_{ij}(T)}\right)_{1\le i,j\le a}.
\]
This is homogeneous of degree one in each $(A_{ij},B_{ij})$.
For the lifts $M(q_{ij},1)$, we specialize $S,T$ to give the matrix
$(1/(q_{ij}+t))$ for general $t$. This has nonzero determinant
by Cauchy's formula, using $t/u_i,v_j$ after multiplying row
$i$ by $u_i$ in the product case.

With these lifts any nonzero coefficient is an integral polynomial
in $M,u,v$ and alternating in each list before identification
for pairs, hence divisible by both Vandermondes. At good places
all parameters are integral and each lift has maximum norm one.
For the purpose of estimating the differences alone, we may
center each additive list by subtracting its mean. Inertia then
acts by permutations. On a cycle of length $b$ of an inertia
generator $\sigma$ the entries agree on reduction
and are fixed by $\sigma^b$. The $\binom b2$ differences each
have valuation at least $1/b$, giving at least $(b-1)/2$ in all.

We put $c=1$ for arrays and $c=2$ for pairs, where both the list
and each root occur twice. By multilinearity and the product
formula applied to this coefficient,
\[
 \frac c2\sum_{w\ {\rm good}}m_w I_w\log p_w
 \le\sum_{i,j}h(x_{ij})+O_a(1)
 \le c\log H+O(aL_0)+O_a(1),
\]
by Mahler's inequality and the height bound for the added
diagonal entries. This proves~\eqref{frac:ram}.
\end{proof}

We now combine Lemma~\ref{frac:ramification} with the counting
principle of Section~\ref{count}. By~\eqref{frac:normal} our
polynomials lie on a fixed locus over $\Q$ of dimension at most
$2a+3$, given by the two lists and $M$. We stratify it into smooth
locally closed sets and require $C_f(u)$ to be tangent to the
stratum of $f$. We take columns attaining the successive minima
$\lambda_1,\ldots,\lambda_b\le1$ of this restricted lattice in
the weaker norm $\max_i|\dot x_i|/B_i$. Since $C_f$ is invertible
and the coefficient variations are independent over $\Q$, some
$b$-row minor $\Delta$ is nonzero.

Let $e_p$ be the inertia order on roots. For $p>n$,
$v_w(\Delta)\ge-(1-1/e_p)$. In expanding the minor, terms using the same extra
generator twice vanish, and before division by $p$ its nonzero
Fourier terms have valuation at least $1/e_p$ by Section~\ref{lat}.
At $p\le n$ we have integrality. At good places
$1-1/e_p\le I_w/2$ since $I_w=0,1$ gives $e_p=1,2$ respectively.
Elsewhere we use $1-1/e_p\le1$. Thus~\eqref{frac:bad},
\eqref{frac:ram} and the product formula give
\[
 -(1+O(1/a))\log H-O_a(1)
 \le \sum_{w\mid\infty}m_w\log|\Delta|_w
 \le\sum_{j=1}^b\log\lambda_j+\frac bn\log H+O_a(1).
\]
The upper bound uses that conjugation permutes rows by rationality
of coefficient variations, so each occurs with frequency $b/n$,
and $\prod_i B_i\ll_n H$. Since $b\le2a+3$, the number of short
vectors is $\ll_n\prod_j\lambda_j^{-1}\ll_n H^{1+O(1/a)}$.
Proposition~\ref{countprop} with $\eps=\vartheta$ costs $1+\vartheta+O(1/a)$.

In all cases the cost is at most $1+3\vartheta+o(1)$. Taking
$3\vartheta<\eps$ and then $n$ sufficiently large proves
Theorem~\ref{main}(b).

\pdfbookmark[3]{Non-monic polynomials with other primitive groups}{rem3}
\begin{remark}\label{rm:othernon}\normalfont
We sketch the changes for non-monic polynomials. We fix
$a_0\ne0$ and take $f$ primitive. In Section~\ref{prim:section},
we pack in cosets of $I$ as in Remark~\ref{rm:squarenon}. We still have
$[L(f):I]\le D_K^{1/\ind(G)}$, with the same separation since
$|\N_{K/\Q}u|\ge1/|a_0|$ for $0\ne u\in I$ and $\prod_i B_i\ll_n H/|a_0|$.

We write $J$ for the set of positions in Lemma~\ref{firsteq}. We impose its linear
conditions also on
$\prod_{i\in J}Z_i^L\,P((u+1/Z_i)_{i\in J})$ for $u=0,\ldots,n$.
These invertible substitutions multiply the codimension bound
by at most $n+2$, harmless in the exponential estimate.
At each $p>n$ we choose $u$ with $p\nmid f(u)$. Then
$|\alpha_i-u|_p=\max(1,|\alpha_i|_p)$, so $1/(\alpha_i-u)$ is
integral. Applying the argument to these roots gives the same
valuation gain relative to $\prod_{i\in J}\max(1,|\alpha_i|_p)^L$.
Over all places the resulting height cost is still
$L\sum_{i\in J} h(\alpha_i)\le L\log H+O_n(1)$.

We take the congruence primes coprime to $a_0$. In Section~\ref{terminal},
the coefficients of $f$ and the invariants of the $a_0\alpha_i$
give integral lifts of size $H^{O_n(1)}$.
The projective heights in~\eqref{frac:ram} already include
$p\mid a_0$. There we use $I\otimes\Z_p$ as in Remark~\ref{rm:squarenon},
so a minor $\Delta$ on rows $J$ has
$v_w(\Delta)\ge\sum_{i\in J}\min(0,v_w(x_i))$. By transitivity
and Gauss's lemma the mean loss is at most $(b/n)\log|a_0|$,
offset by $\prod_i B_i\ll_n H/|a_0|$ at infinity. Summing over
$a_0$ and then the content gives $O_{n,\eps}(H^{2+\eps})$.
\end{remark}

\section{Lower bounds}\label{lowsec}

By Hilbert irreducibility, almost all integral specializations of
a separable polynomial over $\Q(t_1,\ldots,t_k)$ in a box have
the generic Galois group as the shortest side tends to infinity.
This uniformity follows from the proof of Landesman, Lemke Oliver,
and Thorne~\cite[Theorem~A.2]{LLT}. The exceptions lie in a finite
union of sets each missing a fixed proportion of the classes
modulo infinitely many primes. For each set, we use equidistribution
in the box modulo the product of any fixed number of these primes,
then let that number tend to infinity.

\subsection{Proof of Theorem~\ref{lowerother}}\label{otherproof}

For part (a), let $K$ be the fixed field of a point stabilizer
in a Galois extension of $\Q$ with group $G$. By primitivity
every $\alpha\in\OO_K\setminus\Z$ generates $K$, and its minimal
polynomial has group $G$ in the given action. If $K$ has $r$
infinite places, Widmer~\cite[Theorem~1.1]{WidmerInt}, with
relative degree one and one coordinate, gives
$\gg_K T^n(\log T)^{r-1}$ integers of $K$ of absolute multiplicative Weil
height at most $T=H^{1/n}/2$. Only $O(T)$ are rational. Each
remaining minimal polynomial has height at most $2^nT^n=H$
and occurs at most $n$ times. Since $r\ge\lceil n/2\rceil$ and
we need only one field per group, part (a) follows.

For part (b), let $a\ge5$ and $n=\binom a2$. The action of
$S_a$ on pairs is primitive. An invariant equivalence relation
identifying two distinct pairs identifies all intersecting or
all disjoint pairs, and hence all pairs, since two disjoint
pairs meet a third and two intersecting pairs are disjoint
from a third.

We take $T=cH^{1/n}$ with $c$ sufficiently small. By Hilbert
irreducibility, $\gg_a T^{a(a+1)/2}$ monic integral polynomials
of degree $a$ with $i$th coefficient bounded by $T^i$ have the
generic group $S_a$. Their roots $x_i$ are $O_a(T)$ by rescaling.
The pairwise sums are distinct by primitivity, since they cannot
all be equal, and give a monic integral polynomial of height
at most $H$. Since $2x_i=(x_i+x_j)+(x_i+x_k)-(x_j+x_k)$ for
distinct $i,j,k$, the labeled sums recover the roots. Thus the
splitting field is unchanged and the multiplicity is at most
$n!$, giving $\gg_a H^{1+2/(a-1)}$ polynomials.

\subsection{The alternating group}\label{altlower}

We now give an independent proof of the lower bound
of Bary-Soroker, Ben-Porath, and Matei~\cite[Theorem~1.2]{BBM}
in odd degree, and improve their bound in three infinite
families of degrees.

\begin{theorem}\label{altfamilies}
For every odd integer $n\ge5$, we have
$N_n(A_n,H)\gg_n H^{(n+1)/4}$. Moreover, for $s$ a positive
odd integer, we have
\[
 N_n(A_n,H)\gg_n
 \begin{cases}
 H^{n/4+3/4}&\text{if $n=s^2$ and $s\ge3$,}\\
 H^{n/4+1/2}&\text{if $n=s^2+1$ and $s\ge3$,}\\
 H^{n/4}\log H&\text{if $n=3(s^2+1)$.}
 \end{cases}
\]
\end{theorem}

We construct $f$ by prescribing the derivative of $f/q$, leaving
us free to add $tq$ to $f$. In each case $q$ is fixed and $f-tq$
is quadratic in the coefficients of an auxiliary polynomial $g$.
Thus we may take $|t|\le B^2$ and the coefficients of $g$ of
size $O_n(B)$, where $B=c_n\sqrt H$. The denominators are bounded
in terms of $n$, so for a fixed integer $D$ clearing them and
$c_n$ sufficiently small, the polynomials $D^nf(X/D)$ are integral
of height at most $H$ and have the same Galois groups as $f$.

\subsubsection{Obtaining the full alternating group}\label{altforce}

In each family the discriminant is a square. We specialize all
parameters but $t$ over $\C$ so that $X\mapsto -(f-tq)/q$ has
degree $n$ and hence transitive monodromy. A branch value with
just one ramified point of index $e$ gives an $e$-cycle. We
obtain in this way a $3$-cycle and a cycle fixing just one or
two letters.

We join letters lying in the support of a common conjugate of
the $3$-cycle. By transitivity the components have equal size
at least three. The component containing a fixed letter of the
long cycle is invariant under it, so contains its entire support.
It thus contains more than half the letters, and the graph is
connected.

These $3$-cycles generate $A_n$. Indeed, once we have the
alternating group on a set of at least three letters, a triple
meeting it in two adds the third by conjugation and inversion.
If $(u\,y\,z)$ meets it only in $u$, we take another letter $v$
in the set and use $(u\,y\,z)(v\,y\,z)^{-1}=(u\,y\,v)$ to
add $y$ and then $z$.

The loops in the $t$-line avoiding the branch values are loops
in the separable locus of the full family. Hence the generic
group is $A_n$, and Hilbert irreducibility applies.

\subsubsection{Odd degrees}\label{altodd}

Let $n=2m+1$. For $n$ a square we take $q=1$, $f'=ng^2$ and
$f(0)=t$, with $g$ monic of degree $m$. Then
$\disc f=(-1)^mn^n\Res(f,g)^2$ is a square since $m$ is even.
Taking $g=X^{m-1}(X-1)$ gives indices $n-2,3$ at $0,1$ over
distinct values, since their sum exceeds $n$. Varying the $m$
free coefficients in $[-B,B]$ and including $t$ gives
$\gg_n B^{m+2}\gg_n H^{n/4+3/4}$ polynomials, since $f$ recovers
$g$ and $t$.

In the construction of~\cite[\S2]{BBM} for general odd $n$, we have
$f-Xf'=-(n-1)(X-1)h^2$, where $h$ is monic of degree $m$.
The linear coefficient on the left vanishes, imposing
$h(0)(h(0)-2h'(0))=0$. This costs one free coefficient of $h$,
and hence a factor of $\sqrt H$. Moreover, the condition
$(-1)^m f'(1)=t^2$ in~\cite[\S2]{BBM} allows only $O_n(\sqrt H)$
choices for their parameter $t$. We recover the lost factor
of $\sqrt H$ by using two simple poles, which allow our additive
parameter $t$ to vary over a range of order $H$.

We put $d=(-1)^m(n-2)$ and $q=X^2+d$. We choose a monic
polynomial $g$ of degree $m+1$ subject to $q\mid 2Xg'-g$.
As the operator $2X\,d/dX-1$ multiplies $X^i$ by $2i-1$,
this determines the constant and linear coefficients of $g$
uniquely in terms of the others. We set
\begin{equation}\label{altpair}
         \frac{f(X)}{q(X)}=t+(n-2)\int_0^X\frac{g(u)^2}{q(u)^2}\,du .
\end{equation}
At each root $z$ of $q$, the residue of $g^2/q^2$ is
$g(z)(2q'g'-q''g)(z)/q'(z)^3=0$. Thus by partial fractions the
integral is rational with at most simple poles at the roots of
$q$, and $f$ is monic of degree $n$. Evaluating $qf'-q'f=(n-2)g^2$ at the roots of $q$
and of $f$, respectively, gives
\[
 \Res(f,q)=\frac{(n-2)^2\Res(q,g)^2}{4d},\qquad
 \disc f=\frac{(-1)^m(n-2)^n\Res(f,g)^2}{\Res(f,q)} .
\]
Our choice of $d$ therefore makes the discriminant a square
whenever $\Res(q,g)\ne0$.

To obtain the required cycles we take $g=X^{m-1}(X^2+a)$,
where $a=nd/(n-4)\ne d$, so that $2Xg'-g=nX^{m-1}q$.
Then $R=f/q-t$ is odd by~\eqref{altpair}. Its poles have
orders $1,1,n-2$, and its finite critical points are $0$ and
the two roots of $X^2+a$, of indices $n-2,3,3$, respectively.
The last two critical values are opposite and nonzero, since
neither point can lie over $R(0)=0$ as $n-2+3>n$.

Taking the $m-1$ free coefficients of $g$ in $[-B,B]$
and including $t$ gives $\gg_n B^{m+1}\gg_n H^{(n+1)/4}$ distinct
polynomials, since~\eqref{altpair} recovers $t$ and the monic
$g$ from $f$.

\subsubsection{Two families of even degrees}\label{alteven}

We now take $q=X^j$ with $j=1$ or $3$ and $n=2m=j(s^2+1)$.
Since $s$ is odd, so is $m$. For $g=\sum_{i=0}^m g_i X^i$
monic with $g_0\ne0$, we seek $f$ satisfying
\begin{equation}\label{alteq}
         Xf'-jf=(n-j)g^2,\qquad [X^j]f=t .
\end{equation}
The operator on the left multiplies $X^i$ by $i-j$. Thus $f$
exists and is unique provided $[X^j]g^2=0$, i.e., $g_1=0$
for $j=1$ and $g_0g_3+g_1g_2=0$ for $j=3$. In either case
$f(0)=-s^2g_0^2$. Multiplying the first equation over the
roots of $f$ gives
\[
       \disc f=\left(\frac{(n-j)^m\Res(f,g)}{s g_0}\right)^2 .
\]

For $j=1$ the remaining coefficients of $g$ are free. For
$j=3$ and $m>3$ we write
\[
           (g_0,g_1)=a(u,v),\qquad (-g_2,g_3)=b(u,v).
\]
This parametrizes all solutions with $g_0\ne0$, as we see
by taking $a=1$, $(u,v)=(g_0,g_1)$, and $b=-g_2/g_0$.
For $j=m=3$ we write $g=X^3+aX^2+bX-ab$.

In each family we may specialize $g$ over $\C$ to
$(X-1)^{m-1}(X-r)$. For $j=1$ we take $r=-1/(m-1)$.
For $j=3$ the condition on $r$ is
\[
       \binom{n-2}{3}r^2+2\binom{n-2}{2}r+n-2=0,
\]
so again $r\ne0,1$. As $(f/X^j)'=(n-j)g^2/X^{j+1}$,
the only ramification points over finite values are $1,r$,
of indices $n-1,3$. Their images are distinct, since the
indices sum to more than $n$.

We take $|g_i|\le B$. Since $f$ determines $t$ and the monic
$g$ by~\eqref{alteq}, for $j=1$ we obtain
$\gg_n B^{m+1}\gg_n H^{n/4+1/2}$ polynomials.

For $j=3$ and $m>3$, let $T$ run over powers of two between
$B^{1/3}$ and $B^{2/3}$. We take coprime $u,v\in[T,2T)$
and $1\le a,b\le B/(2T)$. By M\"obius inversion, coprimality
retains a positive proportion of the $\asymp B^2$ quadruples
in each box. Hilbert irreducibility discards only a proportion
$o(1)$ of the full parameter box, uniformly in $T$, since all
side lengths tend to infinity. We recover $a=\gcd(g_0,g_1)$
and then $u,v,b$, so the ranges give disjoint sets. Including
$t$ and the remaining $m-4$ coefficients gives $\gg_n B^m$
polynomials per range. For $m=3$ we take $T\le a<2T$ and
$1\le b\le B/(2T)$, giving $\gg_n B$ pairs and hence $\gg_n B^3$
polynomials per range. Summing over $T$ gives
$\gg_n B^m\log B\gg_n H^{n/4}\log H$ in either case, completing
the proof of Theorem~\ref{altfamilies}.

\section*{Index of notation}
\pdfbookmark[1]{Index of notation}{notation}
\begingroup
\small
\renewcommand{\arraystretch}{1.03}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.235\linewidth}p{.61\linewidth}r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$E_n,E_n^{\rm irr}$ & All and irreducible polynomials with $G_f\ne S_n$ & 1\\
$N_n(G,H),N_n^\square(H)$ & Counts by group and by square discriminant & 1\\
$K,\alpha,D_K$ & Root algebra, class of $X$, absolute discriminant & \ref{lat}\\
$B_i,\|u\|$ & Least power of two $\ge\max(1,|\alpha_i|)$ and scaled norm & \ref{lat}\\
$C_f,L(f),\mathcal V(f)$ & Coefficient map, lattice of variations, short vectors & \ref{lat}\\
$P_0,R_0$ & Products over active and other ramified $p>n$ & \ref{lat}\\
$e,t,R,\lambda_p$ & Inertia order, $p^{1/e}$, unramified ring, multiplier & \ref{lat}\\
$\mathcal X,\mathcal T(x)$ & Points and short admissible tangents at $x$ & \ref{count}\\
$V,P,D_0$ & Plane, Pl\"ucker vector, and $H^r\lambda_1\cdots\lambda_r$ & \ref{odd}\\
$\omega_Q$ & Differential form associated to a trace dual vector & \ref{primproof}\\
$F,k,d$ & Minimal subfield of $K$ other than $\Q$, $[F:\Q]$, $[K:F]$ & \ref{imprproof}\\
$[p],d_p,d_K$ & $\log p/(n\log H)$, $\frac12\ord_p D_K$, and $\sum_{p>n}d_p[p]$ & \ref{reduction}\\
$\tau,D,[p]',\delta$ & Omitted cost, retained weight, $[p]/D$, $1/D-1$ & \ref{reduction}\\
$\chi,\chi_0$ & $\log|\mathcal S|/(n\log H)$ and $(\chi-\tau)/D$ & \ref{reduction}\\
$\auxp,\aux,U$ & Short solutions, test polynomial, and span of solutions & \ref{cover}\\
$F,\lambda,s,h,g$ & Equation on pairs and the four cycle weights & \ref{sec:pricing}\\
$l,m,u,v,\beta$ & Subdivisions of $\lambda$ and $s$, and weight of unlisted doublets & \ref{sec:pricing}\\
$P_{k,c},y_0$ & Determinant bound and lower endpoint in~\eqref{eq:priced} & \ref{sec:pricing}\\
$\ell,m_1,j$ & Number of blocks, length parameter, and $\lfloor m_1/2\rfloor$ & \ref{exterior}\\
$T(d),t$ & Subspace selected by $d$ and fraction of the output in $T(d)$ & \ref{exterior}\\
$\Pi(x),P$ & Earlier projection and array of multipliers at $p$ & \ref{sec:long}\\
$V_\gamma,V_P$ & Outputs on $d\gamma$ and on $P$, respectively & \ref{sec:long}\\
$j_\Delta,j_0$ & Contact order $\ord_\pi\Delta$ and initial pole bound $q-r$ & \ref{sec:long}\\
$b_j,v_j$ & Total and marked weights of the branches in group $j$ & \ref{sss:branches}\\
$\nu_q,Z$ & Cycle weight $(q-1)/2$ before scaling, and sign at $\alpha$ & \ref{sec:twobounds}\\
$B,B^\ast,w$ & Pole bounds and normalized rank & \ref{sec:twobounds}\\
$A,C,\kappa$ & Bounds from zeros and cost of fixing marks & \ref{sec:twobounds}\\
$W,R_3$ & $1-g$ and dispersion bound for three groups & \ref{finish}\\
$\vartheta$ & Error parameter for primitive groups other than $A_n$ & \ref{sec:determinants}\\
\bottomrule
\end{tabular*}\par
\endgroup

\subsection*{Acknowledgments}
\pdfbookmark[1]{Acknowledgments}{ack}

This work represents a human–AI collaboration between the author and Claude and GPT. The key ideas
were human, but the relevant computations were greatly aided by AI. I am indebted to Andrew Granville, Benedict Gross, Robert Guralnick, Aaron Landesman, Robert Lemke Oliver, Eilidh
McKemmie, Danny Neftin, Andrew O’Desky, Peter Sarnak, Jean-Pierre Serre, Arul Shankar, Artane Siad, Frank Thorne, Xiaoheng Wang, and Don Zagier for many helpful conversations. I am also very grateful to the National Science
Foundation for its kind support (Grant DMS-2302590).

\end{document}